\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[paperwidth=7.8in,paperheight=11in,inner=.9in,outer=.9in,top=.91in,bottom=.91in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype,enumitem,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{24,46,66}
\definecolor{sea}{RGB}{0,93,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The unique capacity-achieving stationary input of the binary deletion channel},pdfauthor={David Ganz},pdfsubject={Information theory and stationary processes},pdfkeywords={deletion channel, stationary sources, capacity, stability, word frequencies}}
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\def\@makechapterhead#1{\vspace*{7pt}{\parindent\z@\raggedright\normalfont
\ifnum\c@secnumdepth>\m@ne\if@mainmatter
{\sffamily\bfseries\color{sea}\large\@chapapp\ \thechapter\par}\vskip 10pt\fi\fi
{\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}}
\def\@makeschapterhead#1{{\parindent\z@\raggedright\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}

\usepackage{graphicx}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.24em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.24em #1}}
\newcommand{\headword}[1]{\par\medskip\noindent\textbf{\color{sea}#1}\enspace}

\newcommand{\statement}[1]{\par\medskip\noindent\refstepcounter{theorem}\textbf{\color{sea}#1 \thetheorem.}\enspace}
\pdftrailerid{}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}\begin{titlepage}
\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea} INFORMATION THEORY \quad / \quad STATIONARY PROCESSES}\par
\vspace{16pt}{\color{sea}\hrule height 1.1pt}\vspace{19pt}
{\fontsize{24}{29}\selectfont\bfseries\color{ink}
The unique capacity-achieving\\[1pt]
stationary input of the binary\\[1pt]
deletion channel\par}
\vspace{18pt}
{\large David Ganz}\hfill{\small 15 December 2026}\par
\vspace{3pt}{\small\color{sea}Contributor}\par
\vspace{19pt}{\sffamily\bfseries\color{sea}Abstract}\par\medskip
For every survival probability $0<p<1$, exactly one stationary binary input law attains the capacity of the independent deletion channel in mutual information per input bit. If two optimal laws differed, switching between them would convey more information about the lengths of the segments than could be lost through the hidden boundaries. A finite version gives an explicit stability bound for arbitrary stationary inputs. One sequence of finite calculations recovers both capacity and every word probability of the maximizing law.

\medskip
Uniqueness persists under a reward on any fixed input window and under any feasible prescription of all word frequencies of a fixed length. We characterize equality in the concavity inequality for constrained capacity, including at disconnected supports. Replacing selected blocks yields exponential concentration of empirical frequencies under the optimal input and a relative entropy bound for its competitors. We also treat prediction at distant survivors and codes with exact cyclic pattern counts.

\medskip
For each fixed error probability in $(0,1)$, the logarithm of the largest message count differs from $n$ times capacity by $O(\sqrt n\log(2n))$ uniformly in $p$. We give nested polynomial bounds on the capacity function with uniform gap $O(1/m)$ at degree $O(m)$.
\vfill
{\color{sea}\hrule height .5pt}\medskip
{\small\textbf{MSC 2020}\quad 94A24, 94A15, 60G10, 37A35\par
\smallskip\textbf{Keywords}\quad Deletion channel, stationary inputs, capacity, word frequencies.\par}
\end{titlepage}\hypersetup{pageanchor=true}
{\small\tableofcontents\clearpage}
\mainmatter
\chapter{The information carried by a change of source}

\section{A question about the sender}

Transmit a binary string, independently keeping each bit with probability $p$. Remove the spaces left by missing bits. If the transmitted string was $0101$ and the receiver sees $01$, there are three possible sets of surviving positions. If it sees $10$, there is just one. The receiver can read the length of the output but receives no further information about the positions. We call this output the \emph{trace}. The probability of the first observation is $3p^2(1-p)^2$, three times the probability of the second.

What local patterns should a sender use near the largest possible rate? Repetition can make a symbol easier to recognize, but at the cost of input positions. Runs of equal symbols interact. If an entire intervening run disappears, the two outside runs merge. Even the probability of one output transition generally involves arbitrarily long pieces of the input law.

One approach is to optimize over stationary inputs. A stationary optimizer need not arise by restricting any finite optimizer, and the rate criterion has no strict concavity on stationary laws. Indeed, draw a fair coin once to choose between two processes. Revealing this choice changes the information in a block by at most one bit. After division by length and passage to a limit, the mixed process has exactly the mean of the two rates. Thus, should two stationary optimizers exist, every mixture would also be optimal.

Take $\Omega=\{0,1\}^{\mathbb Z}$ with its product topology and left shift $\sigma$. Denote the stationary Borel probability measures by $\mathcal M$. Write $\mu_r$ for a consecutive $r$-bit marginal of $\mu\in\mathcal M$ and $[w]$ for the event that $w$ begins at zero. Let $W_{n,p}$ be the channel on length $n$. Write
\[
 J_p(\mu)=\lim_{n\to\infty}\frac1n I(X_1^n;W_{n,p}(X_1^n)),\qquad X\sim\mu.
\]
Let $C(p)$ denote the supremum of achievable rates with fixed length, uniform messages and vanishing average error. Rates are in bits per \emph{input} bit. Except for $\ln$, logarithms are binary. The usual function of deletion probability $d$ is $C_{\rm del}(d)=C(1-d)$.

\begin{theorem}[Stationary input]\label{main}
For $0<p<1$, the maximum of $J_p$ over $\mathcal M$ is $C(p)$ and its unique maximizer $\mu_p$ is ergodic. It is invariant under reversal and bit interchange. For each $r$ and $\epsilon>0$ one can give $\delta>0$ in terms of $p,r,\epsilon$ such that
\[
 J_p(\nu)\ge C(p)-\delta
 \quad\Longrightarrow\quad
 \max_{w\in\{0,1\}^r}|\nu([w])-\mu_p([w])|<\epsilon.
\]
All the coordinates $\mu_p([w])$ are uniformly computable from $p$ and $w$.
\end{theorem}

Chapters~\ref{Source} and~\ref{Uniform} prove this theorem. Computability means that one can request rational approximations to $p$ with any desired error and obtain an enclosure of any indicated probability to any prescribed positive rational tolerance. The block lengths in the uniform guarantee are extremely large. Section~\ref{Source5} gives a stopping rule that can exploit a small observed separation of upper and lower bounds.

At $p=0$ every input law is optimal. At $p=1$ the rate is input entropy rate, so the only optimizer is the fair independent process. Indeed $H(\mu_r)\ge rJ_1(\mu)$ for every $r$, and $H(\mu_r)=r$ forces the uniform distribution. The same inequalities imply convergence of $\mu_p$ to this fair process as $p\uparrow1$, since $C(p)\to1$. At any fixed $p>0$ the two symmetries force $\mu_p([1])=1/2$ and $\mu_p([01])=\mu_p([10])$. They leave the probability of a transition undetermined.

\section{Why three changes suffice}

For a contradiction suppose there are different optimal ergodic sources $U,V$. Use four independent samples in order $U,V,U,V$ with lengths
\[
 L_1,\quad L_2,\quad L_3,\quad 20n-L_1-L_2-L_3,
\]
where the first three are independently uniform integers from $4n$ through $5n$. There are three distinct information comparisons.

\headword{Length information.}
Write $K_i$ for the number of symbols surviving segment $i$. For $i\le3$, the spread in $K_i$ caused by changing $L_i$ has order $n$, whereas the noise at fixed $L_i$ has standard deviation of order $\sqrt n$. In entropy units this gives at least $\tfrac12\log n-O(1)$ bits per free length. The argument does not require exact reconstruction of $L_i$.

\headword{Concealed boundaries.}
The receiver sees one trace $Y$, with no separators. What matters is $H(K\mid Y)$, the remaining entropy of the \emph{output} lengths. We show it is $o(\log n)$. First, sampling at independent geometric gaps preserves enough information to distinguish stationary inputs by a finite output word. Second, a cut can be located by requiring the empirical frequencies immediately to its left and right to agree with the respective laws over a whole range of scales. Two widely separated passing cuts would force the same substring to have incompatible frequencies. This use of both endpoints avoids taking a union bound over potential cut positions.

\headword{Returning to a stationary law.}
Given the input lengths, the sum of the separated informations is at least $20n C(p)$. The randomness of the lengths contributes at least $\tfrac32\log n-O(1)$ further bits before the cuts are hidden. On the other hand, any input on $20n$ sites can have information at most
\[
 20n C(p)+H(\operatorname{Bin}(20n,p)).
\]
Even the bound $\log(20n+1)$ on this extra term is too small to pay for three changes. The count entropy itself is only $\tfrac12\log n+O(1)$. The margin left by the coarser calculation makes room for quantitative errors in the finite proof.

The change of source need not be identifiable in the original input string. The Markov chain from the lengths to the string to the trace handles this point exactly. Also, one can replace typicality at a random endpoint by a second moment bound on empirical scores at finitely many lengths. In Chapter~\ref{Uniform} we select a large word according to the \emph{expected} score of its trace given the word. This permits the use of a fresh mask on the selected input. Conditioning on a favorable realized trace would invalidate the comparison.

\section{Further conclusions}

For a bounded function $f$ of $s$ consecutive bits define
\[
 A_p(f)=\max_{\mu\in\mathcal M}\big\{J_p(\mu)+\mu(f)\big\}.
\]
This includes a cost per one, a cost per run, and arbitrary linear combinations of word frequencies. The full vector of derivatives of $A_p$ with respect to $f$ gives the $s$-word law of the maximizing source. Chapter~\ref{Inverse} extends uniqueness to some continuous functions of both infinite tails. In that extension it is the variation of a \emph{sum} across extensions of the same word that must be controlled.

The inverse problem of prescribing an entire word distribution has a different boundary behavior. Call $v$ feasible if it is the $k$-word law of a stationary process and put $V_p(v)=\max_{\mu_k=v}J_p(\mu)$. The directed graph of $v$ has an edge for every word with positive mass, joining its prefix to its suffix of length $k-1$. We omit isolated vertices.

\begin{theorem}[Constraints and observations]\label{summary}
For every feasible $v$ there is one maximizing stationary law at $v$. Its ergodicity is equivalent to strong connectivity of the graph of $v$. If two distinct feasible vectors have strongly connected union of supports, $V_p$ is strictly concave between them. The rate $V_p(v)$ can be attained with empirical frequencies approaching $v$ uniformly over the messages of the code.
\end{theorem}

Chapter~\ref{Constrained} proves these assertions and describes exactly the cases of equality in the concavity comparison. A stronger comparison for general sets of empirical laws appears in Chapter~\ref{oper}. At disconnected supports vanishingly few transitions between components may be essential to the operational interpretation.

There are also consequences for random words drawn directly from $\mu_p$. Writing $\widehat\nu_x$ for the uniform law on the translates of the periodic continuation of $x$, we obtain for every closed $K\subset\mathcal M$
\[
 \limsup_n n^{-1}\log\Pr_{\mu_p}(\widehat\nu_{X_1^n}\in K)
 \le \sup_{\nu\in K}J_p(\nu)-C(p).
\]
This is an upper bound on probabilities. The mechanism is a replacement argument, in which a rare set of input blocks is replaced by independent samples from a good finite law. The locations of those blocks need never be fully revealed. Section~\ref{RareBlocks1} charges for a list of lengths of selected traces and the gaps between them. In particular
\[
 \max_{|x|=n}\mu_p([x])\le \mathrm e(n+1)^2\,2^{-nC(p)} .
\]

Given all input symbols and the past of the mask, one can predict a block beginning at a far future survivor only slightly better in mean total variation than by using its marginal law. Chapter~\ref{Prediction} gives uniform bounds near the optimal input. The location of that survivor is random even given the whole input. The argument does not establish mixing of the input at fixed lags.

\section{Earlier work and scope}

\headword{Coding and stationarity.}
Dobrushin's synchronization-channel theorem \cite{Dobr} gives the starting capacity characterization. Ahlswede and Wolfowitz \cite{AW} treated finite approximation and the strong converse for channels without synchronization. Fertonani and Duman \cite[Section VIII]{FD} compare finite block information with capacity via output length entropy. See also the survey by Cheraghchi and Ribeiro \cite{CR}.

Kanoria and Montanari \cite[Lemma 2.2 and Section 6]{KM} study stationary ergodic inputs and derive detailed restrictions on almost optimal run distributions in the small-deletion regime. Pernice, Li and Wootters \cite[Theorem 2.7]{PLW} use stationary ergodic attainment in their work on efficient codes for repeat channels. In particular existence and the stationary characterization are established starting points. The passage from attainment to uniqueness is the focus here. Uniqueness leaves open a simpler description in terms of runs or a bound on the memory of the optimal law. In the model with input-correlated errors of Con and Ribeiro \cite{ConR}, independence features of the mask used below need separate justification.

\headword{Numerical bounds and explicit series.}
Work on capacity bounds includes the thinning comparison of Dalai \cite{Dalai}, the estimates of Rubinstein and Con \cite{RC}, the computational work of Pinto and Ribeiro \cite{PR}, the context method of Soysal \cite{Soy}, and the uniform numerical estimates of Papailiopoulos \cite{Pap}. Aghajan and Duman \cite{AD} study channel compositions at high deletion. Khodaiemehr, Feng and Duman \cite{KFD} optimize lower bounds based on run distributions. Their objectives differ from determining a stationary maximizer over all laws. Known boundaries between strands change the communication problem as well \cite{KF}.

Zhang and Yang \cite[Theorem 1]{ZY} give an explicit dyadic polynomial series for the whole capacity function. Their construction uses a rounded recurrence at each fixed survivor count and estimates the price of choosing an input without knowing the count. The distinction matters because an average of maxima over counts allows the sender extra information. They control the resulting error using nearby counts. We make no priority claim for determination of the value by an infinite series.

Our first series uses the last normalizer of a fixed number of Blahut--Arimoto updates \cite{BA,Bla} for the channel with \emph{random} count. The same calculation determines the stationary law through the internal frequencies of its final input. A second construction uses integer samples and a monotone polynomial approximation on the sphere. It borrows the one-survivor estimate of \cite[Lemma 3]{ZY}. The degree bound for a given uniform error improves on the $O(m^{-1/2})$ guaranteed remainder at degree $m$ of \cite[Theorem 1]{ZY}. The cost of generating the coefficients is substantial. No comparison of computation times follows from the degree bound.

\headword{Finite errors and dynamics.}
The use of an auxiliary output measure in a converse is classical \cite{PPV}. For finite insertion and deletion channels see Morozov and Duman \cite{MD}. Our estimate smooths both the row and the denominator in insertion and deletion distance. This controls their log ratio under one change of the random mask. The resulting order $\sqrt n\log(2n)$ is an upper bound on the deviation of log message size from $nC(p)$. We do not identify a dispersion constant.

There is a useful analogy with uniqueness of equilibrium states under restrictions on gluing words and on variation of a potential, as in Pavlov \cite{Pav}. At $p=1$, $J_p$ is the entropy term in this variational principle. With deletions one pays for hidden cuts in the \emph{output}, and a separating input function cannot be tested there directly. Our change-of-source argument incorporates both costs. For qualitative mixing of randomly sampled scenery there is classical work of Meilijson \cite{Meil,Aaronson}. The issue in Chapter~\ref{Prediction} is a bound expressed through the information deficit without any assumed rate of the input ergodic theorem.

\section{Conventions and proof dependencies}

We use $H$ for entropy, $I$ for mutual information and $D$ for relative entropy, with the probability measures in the order $D(P\Vert Q)$. We omit zero numerator terms and take a positive numerator over a zero denominator to give infinite divergence. The binary entropy function is $h_2$. Total variation for probability laws is half their $\ell^1$ distance. We use standard entropy identities and inequalities as in \cite{CT}, the pointwise ergodic theorem as in \cite{Wal}, and bounded differences as in \cite{McD}. Real exponentials denoted by $\exp$ have base $\mathrm e$.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Notation used in the proofs\\\midrule
Survival and deletion & $p$ and $d=1-p$\\
Information rate & $J=J_p$\\
Unrewarded capacity & $C=C(p)=C_{\rm del}(1-p)$\\
Stationary rewarded value & $A(f)$ or $A$\\
Unrewarded block maximum & $M_n(0)$, $A_n$ or $M_n$\\
Entropy of a survivor count & $H_n$ or $h_n$\\
Optimizing input & $\mu_p$, $\mu_f$ or $\mu^*$\\
Stationary survivor law & $T_p\mu$\\
\bottomrule
\end{tabular}
\end{center}

The notation for finite constructions is local to each chapter. In particular the inverse metric $d(\cdot,\cdot)$ is distinct from a deletion probability. Mutual information rates under constraints refer to true stationary laws. Traces have variable length, including zero.

Chapter~\ref{Source} gives a short proof of uniqueness with finite rewards. Chapter~\ref{Inverse} supplies a second separation argument and the long-range extension. Chapter~\ref{Uniform} proves quantitative uniqueness directly, with an optional shortening of the test through Chapter~\ref{Inverse}. The coding and value arguments of Sections~\ref{Capacity1}--\ref{Capacity4} and Chapter~\ref{Spherical} do not require uniqueness. The worked computations at the end illustrate finite identities only.

\headword{A useful precaution about limits.}
At finite length $n$ a trace of length $n$ has law $p^n P$ on the $n$-letter outputs under input law $P$. Thus the finite channel has an injective map from input to output laws. Strict concavity of entropy gives uniqueness in that finite problem, including after a linear reward is added. Nevertheless, the prefactor $p^n$ makes this observation unsuitable for proving a positive rate penalty. A single finite observation of the full word has exponentially small probability.

A different pitfall is that a sequence of input distributions can give the correct local statistics while carrying negligible information. For example, every stationary law can be approximated on any prescribed window by mixtures of periodic orbits. Each such mixture on finitely many orbits has zero rate. Chapter~\ref{ch:stability} gives this construction uniformly over the channel parameter and compares it with approximations that preserve information. The distinction separates the task of identifying an optimizer from that of producing an efficient code.

The empirical constraints of Chapter~\ref{oper} also clarify the sense in which good codes inherit the optimizing statistics. A high average success probability permits a fraction of messages to fail. A bound on the probability of deviation jointly with success is stronger for some purposes than a bound on the average word law and more realistic than requiring every message to be typical. To see where the decoder enters, the converse in \eqref{econv} uses its disjoint decision regions only after the class of input words has been specified.

We also consider the fixed-count experiment in Chapter~\ref{fixed}. There the channel output has a prescribed length. The uniform comparison with independent survival transfers the limiting stationary conclusions, whereas concentration at fixed count is proved by exposing a random permutation. This distinguishes two places where the independence of individual mask bits enters the proofs.

Chapters~\ref{exacttype} and~\ref{unknown} develop two consequences for coding. Exact cyclic counts of input patterns can be imposed at every length for which they are realizable. In particular nearly balanced weight can be required with no asymptotic loss. When the survival probability is unknown, subsampling and expurgation give one deterministic code for a whole range of parameters.

\chapter{Switching between stationary inputs}\label{Source}
Let each input bit survive independently with probability $p=1-d$, where $0<p<1$. The channel returns the surviving bits in order. Neither terminal sees the mask. Write $C(p)$ for average-error capacity in bits per input bit with equiprobable messages. All logarithms are to base two. We use two-sided stationary binary sources and measure their performance by mutual information per input bit.

\statement{Theorem} There is exactly one stationary law attaining capacity. It is ergodic, invariant under bit interchange and time reversal, and computable from $p$ in the sense of arbitrary-precision cylinder probabilities. Uniqueness and computability persist if one adds any real reward depending on a fixed finite input window, taking its coefficients as additional real data. The optimized value is continuously differentiable in those coefficients. Its gradient gives the window law.

In particular, let $b_p(t)$ be the probability of a one under the selected source when a one costs $t$ bits. Section~\ref{Source5} gives a finite recurrence and a stopping test for this function, using only subsequence counts and scalar arithmetic. Then

\[
 C(p)=\int_0^\infty b_p(t)\,dt,\qquad
 0\le\int_T^\infty b_p(t)\,dt\le\log(1+2^{-T})\quad(T\ge 0).
\]

This expresses the value through the response of a unique source to a price. The calculations can be large. We give no elementary closed form or efficient numerical algorithm. The uniqueness assertion concerns stationary laws, and places no uniqueness requirement on good codes.

\section{Finite windows}\label{Source1}

Write $W_n$ for the channel on words of length $n$. For a trace $y$ of length $k$, the transition probability is its number of subsequence embeddings in $x$ times $p^k(1-p)^{n-k}$. Put $I_n(P)=I(X;W_n(X))$ for $X$ of law $P$, and $H_n=H(\operatorname{Bin}(n,p))\le\log(n+1)$. For a stationary law $\mu$, write $\mu_n$ for its $n$-word law. Then

\[
 J(\mu)=\lim_n I_n(\mu_n)/n=\inf_n I_n(\mu_n)/n.
\]

Indeed, revealing the split between two block traces can only help, and the separated channel has independent outputs given the inputs. Subadditivity of output entropy gives subadditivity of information, so the limit follows. This infimum is upper semicontinuous in the topology of finite marginals. It is affine under finite mixtures, since revealing a mixture label changes the information by at most the entropy of that label.

Fix a function $f$ on $r$-bit words, put $B=(r-1)\|f\|_\infty$, and let $s_n(x)$ be the sum of rewards over windows fully contained in $x$. Define

\[
 A(f)=\max_{\mu\ {\rm stationary}}\{J(\mu)+\mu(f)\},\qquad
 M_n(f)=\max_P\{I_n(P)+\mathbb E_P s_n\}.
\]

The maxima exist by compactness and upper semicontinuity. For $n\ge r$,

\begin{equation}
 n A(f)-B\le M_n(f)\le n A(f)+H_n+B. \label{Sourceeq1}
\end{equation}

The left side follows by taking a maximizing stationary source. For the right side concatenate independent $n$-blocks of law $P$ and make their phase uniform to obtain a stationary source. Conditional on phase, a long interval contains $m$ full blocks and at most two edge fragments. Revealing the individual trace lengths costs at most $(m+2)H_n$ bits of entropy (binomial entropy increases with the number of trials by independence). The separated information is at least $m I_n(P)$. Removing the phase conditioning loses at most $\log n$ bits. Passing to rates gives at least $(I_n(P)-H_n)/n$. The reward per bit is at least $(\mathbb E_P s_n-B)/n$ because at most $r-1$ windows per block cross its right boundary. This proves \eqref{Sourceeq1}.

For completeness $A(0)=C(p)$. The converse follows from Fano's inequality and \eqref{Sourceeq1}. For achievability use independent $n$-blocks of law $P$ in each random codeword, with $m$ blocks. Try every division of the observed trace into $m$ pieces of lengths from zero to $n$. Accept a message if some division has summed information density above $m(I_n(P)-\epsilon)$, declaring an error in case of ambiguity. For the true division this succeeds with probability tending to one by the law of large numbers. For each false message and fixed division, the likelihood ratio against the product output law has mean one over the false codeword, conditional on the observed string (ignore divisions with zero product probability). A union bound over at most $(n+1)^m$ divisions gives every positive rate below $(I_n(P)-\log(n+1))/n$. For arbitrary total lengths a final shorter fixed fragment introduces at most another $n$ candidate cuts and no asymptotic rate cost. Let $n$ increase and use \eqref{Sourceeq1}.

\section{Distinct sources remain distinguishable}\label{Source2}

For stationary $\mu$, define its stationary survivor law by conditioning on a survivor at input coordinate zero and reading the retained symbols in both directions, indexed by survivor number with the origin at that symbol. Its forward sequence starts with an ordinary stationary input symbol followed by independent geometric spacings with parameter $p$, independent of the input. The same forward law results if we start at the first survivor in an infinite half-line, by stationarity. The backward version holds at the last survivor before a fixed endpoint.

If $\mu$ is ergodic, so is its survivor law. Indeed, adjoining the independent Bernoulli mask preserves ergodicity, since the Bernoulli shift is mixing. The return map to the event of a survivor at zero is ergodic under the conditioned law. An invariant subset for the return map saturates under shifts to an invariant set whose intersection with the event agrees with that subset modulo null sets, proving this claim. Reading symbols is a factor of the return map.

The survivor map is injective on stationary laws. Fix symbols at $a+1$ sites with successive positive gaps $j_1,\ldots,j_a$. For their probability $u(j)$ under the input, form

\[
 F(z)=\sum_{j_i\ge1}u(j)\prod_i z_i^{j_i-1}.
\]

This is analytic on the open unit polydisc. For positive survivor gaps $h_i$, the corresponding probability in the survivor law equals

\[
 \left(\prod_i\frac{p^{h_i}}{(h_i-1)!}\right)
 (\partial_1^{h_1-1}\cdots\partial_a^{h_a-1} F)(1-p,\ldots,1-p).
\]

Indeed the input gaps are independent sums of $h_i$ geometric variables. Thus all Taylor coefficients at an interior point are known. Analytic uniqueness recovers every $u(j)$, and one-site marginals are unchanged. No numerical stability of analytic continuation is needed.

\section{Recovering a boundary}\label{Source3}

Suppose two stationary ergodic input laws have distinct survivor laws $U,V$. Pick a finite word with different probabilities under them and disjoint open intervals around these probabilities. In a string use its empirical frequency among all internal windows of that word length.

Take independent input segments of the two types in order, with input lengths independent of their contents and masks, possibly correlated with one another. Suppose the first length lies in $[4n,5n]$ and the next in $[4n,8n]$. Denote their survivor counts by $K,K'$. We observe the concatenation $Y$ of their traces, possibly followed by more symbols. Then

\begin{equation}
 H(K\mid Y)=o(\log n). \label{Sourceeq2}
\end{equation}

Here and below constants may depend on the fixed sources and $p$. With probability tending to one $K$ is in $[3.5pn,5.5pn]$ and $K'\ge 3pn$ by binomial concentration. For any $\epsilon>0$ choose a fixed integer $T$ so that with probability at least $1-\epsilon$ all the following tests hold at the true cut, when the length bounds hold (that is, the probability of a test failure together with good lengths is at most $\epsilon$). Take $T$ at least the word length. For each integer $T\le t\le \lfloor 3pn\rfloor$ the preceding $t$ symbols have frequency in the interval for $U$, and the following $t$ symbols in that for $V$. To see this, extend each input to a two-sided sample with independent mask and start reading backwards from the end of the first segment and forwards from the start of the second. Frequencies on the left are counted in chronological order even when the window grows to the left. The ergodic theorem in both directions gives simultaneous typicality for \emph{all} $t\ge T$ with high probability. The random input endpoints are independent of those samples. We do not condition the ergodic theorem on survivor counts.

Choose the first integer cut in the stated range passing all tests with sufficient symbols on both sides, using a fixed default if none exists. Any two passing cuts are less than $T$ apart. Otherwise the interval between them has length at most $2pn$ and must pass two incompatible tests. Hence except with probability at most $\epsilon+o(1)$ the estimate is within $T$ of $K$. Encoding the exceptional flag and then either the discrepancy or the whole count gives

\[
 H(K\mid Y)\le 1+\log(2T+1)+(\epsilon+o(1))\log(5n+1).
\]

First let $n$ grow and then let $\epsilon$ decrease to zero. This proves \eqref{Sourceeq2} with no mixing-rate assumption.

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(366,120)
\put(0,102){\small Input sites\quad $L_1+L_2+L_3+L_4=20n$}
\put(0,79){\color{ink}\rule{79pt}{16pt}}
\put(80,79){\color{sea}\rule{85pt}{16pt}}
\put(166,79){\color{ink}\rule{81pt}{16pt}}
\put(248,79){\color{sea}\rule{118pt}{16pt}}
\put(36,83){\color{white}\small $U$}
\put(119,83){\color{white}\small $V$}
\put(203,83){\color{white}\small $U$}
\put(302,83){\color{white}\small $V$}
\put(0,75){\line(1,-1){34}}
\put(80,75){\line(1,-2){17}}
\put(166,75){\line(0,-1){34}}
\put(248,75){\line(-1,-2){17}}
\put(366,75){\line(-1,-1){34}}
\put(34,22){\color{ink!14}\rule{298pt}{16pt}}
\put(34,22){\makebox(63,16){\small $K_1$}}
\put(97,22){\makebox(69,16){\small $K_2$}}
\put(166,22){\makebox(65,16){\small $K_3$}}
\put(231,22){\makebox(101,16){\small $K_4$}}
\put(97,19){\color{sea}\line(0,1){21}}
\put(166,19){\color{sea}\line(0,1){21}}
\put(231,19){\color{sea}\line(0,1){21}}
\put(34,2){\small Trace $Y$\quad All three internal cuts are hidden.}
\end{picture}
\caption{An input of fixed length with three independent choices of segment length. The channel leaves a random number of symbols per segment. The last trace length is determined by the first three and the observed total.}
\end{figure}

\section{Switching forces uniqueness}\label{Source4}

The stationary maximizers form a compact face of the compact convex set of invariant laws, by affinity and upper semicontinuity. If this face is not a singleton it has at least two distinct extreme points by the Krein--Milman theorem (or the cylinder argument of Chapter~\ref{Inverse}). They are extreme in the ambient set, hence ergodic (an invariant event of intermediate probability would split the law). Call them $U_0,V_0$. Sections~\ref{Source2} and~\ref{Source3} show that \eqref{Sourceeq2} applies to them in either order.

Take three independent integers $L_i$ uniform on $[4n,5n]$ and a fourth $L_4=20n-L_1-L_2-L_3\in[5n,8n]$. Independently draw four source realizations of types $U_0,V_0,U_0,V_0$ and use their indicated lengths to form the input $X$ of length $N=20n$. Write $L$ for the length vector, $Z$ for the four separate traces, $K$ for their lengths and $Y$ for their concatenation. By the chain rule and \eqref{Sourceeq2},

\[
 H(K\mid Y)=o(\log n).
\]

Indeed, after preceding lengths are given, one can discard those prefixes and apply \eqref{Sourceeq2} to the suffix, dropping any further conditioning for the upper bound. The fourth count is determined by the total.

For $i=1,2,3$ each $K_i$ has maximum point probability at most $1/(p(n+1))$, since

\[
 \sum_{\ell=k}^\infty\binom{\ell}{k}p^k(1-p)^{\ell-k}=1/p.
\]

Consequently $H(K_i)\ge\log(p(n+1))$. Conditional on $L_i$, its entropy is at most $\frac12\log n+O(1)$ by adding independent uniform noise of width one and bounding differential entropy by that of a Gaussian with the resulting variance. The first three pairs are independent, so

\[
 I(L;K)\ge\sum_{i=1}^3 I(L_i;K_i)\ge\tfrac32\log n-O(1).
\]

The separate traces are determined by $(Y,K)$. Since $L,X,Y$ form a Markov chain,

\[
 \begin{aligned}
 I(X;Y)&=I(L,X;Y)\\
 &\ge I(L,X;Z)-H(K\mid Y)\\
 &\ge I(L;K)+I(X;Z\mid L)-H(K\mid Y).
 \end{aligned}
\]

Conditionally on $L$ the four experiments are independent. For each segment of length $\ell$ from law $\mu$, the information is at least $\ell J(\mu)$ and its internal expected reward is $(\ell-r+1)\mu(f)$ for sufficiently large $n$. The four internal rewards plus the crossing windows therefore give

\[
 I(X;Z\mid L)+\mathbb E s_N(X)\ge N A(f)-7B.
\]

Combining yields $M_N(f)\ge N A(f)+\tfrac32\log n-o(\log n)-O(1)$, contradicting \eqref{Sourceeq1}, since $H_N\le\log(20n+1)$. This proves uniqueness. At zero reward the two stated symmetries follow from channel symmetry and uniqueness.

\subsection{Exact accounting for hidden cuts}

One can check the sign of the information inequality without any bound on the quality of the cut estimates. Write $\Delta=I(X;Y)-I(L;K)-I(X;Z\mid L)+H(K\mid Y)$. The two descriptions $Z$ and $(Y,K)$ determine one another, so
\[
\begin{aligned}
 I(L,X;Z)&= I(L;K)+I(L;Z\mid K)+I(X;Z\mid L)\\
         &= I(X;Y)+H(K\mid Y)-H(K\mid L,X,Y).
\end{aligned}
\]
Consequently
\[
 \Delta=I(L;Z\mid K)+H(K\mid L,X,Y)\ge0.
\]
The first term measures how much information about lengths remains in the separated strings after their sizes have been disclosed. The second measures the remaining ambiguity about the trace cuts even after the experimenter knows the input lengths, the input and the unsplit output. Both terms can safely be discarded. This identity holds for each finite experiment, independently of stationarity and of any distinction between the sources.

If the two sources were both fair independent processes, their alternation would itself have the same law. In that case the separated strings conditional on $K$ are independent fair strings, so $I(L;Z\mid K)=0$. Given its total length the joined string is independent of $K$ as well. Then $H(K\mid Y)=H(K)-H(\sum_i K_i)$ can be large. This is where the proof needs distinguishable survivor laws.

\section{Recovering the source and the value}\label{Source5}

The following recurrence evaluates the theorem without solving an infinite optimization problem. Fix $n\ge r$, put $P_0(x)=2^{-n}$, and for $j=0,\ldots,n-1$ form

\[
\begin{aligned}
 Q_j&=P_jW_n, & a_j(x)&=D(W_n(\cdot\mid x)\Vert Q_j)+s_n(x),\\
 Z_j&=\sum_x P_j(x)2^{a_j(x)},& P_{j+1}(x)&=P_j(x)2^{a_j(x)}/Z_j.
 \end{aligned}
\]

Here $D$ is relative entropy in bits, with zero numerator terms omitted. This is the Blahut--Arimoto update \cite{BA,Bla} with a reward. Set $R_n(f)=n^{-2}\sum_{j=0}^{n-1}\log Z_j$. We claim

\begin{equation}
 R_n(f)-\frac{\log(n+1)+B}{n}
 \le A(f)\le R_n(f)+\frac{1+B}{n}. \label{Sourceeq3}
\end{equation}

For any input law $P$, the mean of $a_j$ under $P$ is its rewarded information plus $D(PW_n\Vert Q_j)$. Thus

\[
 \log Z_j=\mathbb E_{P_{j+1}}a_j-D(P_{j+1}\Vert P_j)\le M_n(f)
\]

by data processing. For a maximizing $P^*$ in the finite problem,

\[
 D(P^*\Vert P_j)-D(P^*\Vert P_{j+1})
 =\mathbb E_{P^*}a_j-\log Z_j\ge M_n(f)-\log Z_j.
\]

The initial divergence is at most $n$, so $M_n(f)-1\le nR_n(f)\le M_n(f)$. Now use \eqref{Sourceeq1}.

Write $\mu_f$ for the unique maximizing law. As $(p,f)$ varies with fixed window size, $A(f)$ is continuous jointly by the locally uniform estimate \eqref{Sourceeq3}. Each finite recurrence uses continuous operations for $0<p<1$. Joint upper semicontinuity of $J$ in source and parameter follows from its infimum representation. Hence every subsequential limit of maximizing sources maximizes at the limiting parameters, and uniqueness gives continuity of $\mu_f$.

For any other reward $g$ on the same window,

\[
 \mu_f(g)\le A(f+g)-A(f)\le\mu_{f+g}(g).
\]

Continuity of the finite window law now proves differentiability in the reward, with gradient $(\mu_f([w]))_{|w|=r}$, where $[w]$ is the event of reading $w$ at the origin. In particular for any indicator $g$ of a cylinder, enlarging the window as necessary,

\[
 \frac{A(f)-A(f-hg)}h\le\mu_f(g)\le
 \frac{A(f+hg)-A(f)}h\qquad(h>0).
\]

Use $h=2^{-j}$, $n=\max(r,2^{2j})$ and \eqref{Sourceeq3} with outward rounding of the value bounds to error at most $2^{-2j}$, for increasing positive $j$. Stop when the enclosing interval has the requested width, allowing extra precision in comparing widths. First compute rational lower and upper enclosures of the secant bounds from the enclosures of the values, then round those rational endpoints outward to multiples of $2^{-j}$ and use a strict rational width test. No comparison of an arbitrary real with a mesh point is required. The widths tend to zero, so this is a terminating rule from arbitrary-precision data. The same interval expanded by $\delta/h$ on both sides covers \emph{every} stationary law within $\delta$ of the optimal rewarded value, by the same variational inequalities. This is a finite certificate of stability, even if the approximating law is unspecified.

Finally put $f(x)=-t x$ for a single bit. Then $A(f)$ has derivative $-b_p(t)$ with respect to $t$. It is convex as a supremum of affine functions, so $b_p$ is decreasing in the weak sense. For a source of one-density $u$, information per bit is at most the binary entropy $h_2(u)$. The constant zero source and the entropy bound give

\[
 0\le A(f)\le\max_{0\le u\le1}(h_2(u)-tu)=\log(1+2^{-t}).
\]

Integrating the derivative proves the asserted formula. On $[0,T]$ left and right rectangle sums differ by at most the uniform mesh size, since $0\le b_p\le1$. Together with the tail estimate and the finite stopping rule, this furnishes certified upper and lower sums for every real survival parameter given by an approximation oracle.

\section{Random copies and noisy symbols}\label{Source6}

The same uniqueness, reward differentiability and evaluation results hold when each input bit independently contributes $D$ copies with a fixed law on $\{0,\ldots,m\}$ of mean $\lambda>0$, followed by independent substitutions on the copies through a fixed finite-output channel whose two rows are distinct. Symmetry assertions require corresponding channel symmetries. The entire block output is still concatenated without separators.

In \eqref{Sourceeq1} use the entropy of the sum of $n$ copy counts, at most $\log(mn+1)$. Replace $n+1$ by $mn+1$ in the division count and \eqref{Sourceeq3}. Formula \eqref{Sourceeq3} still uses the binary input alphabet. To evaluate the iteration from real data even if some output probabilities vanish, write each divergence term as $w\log(w/q)$ with $w=W_n(y\mid x)$ and $q=Q_j(y)\ge P_j(x)w$. Define the term as zero at $w=0$. Its absolute value is bounded by $-w\log w+w\log(1/P_j(x))$, so the zero extension is effectively continuous for positive $P_j(x)$. The finite channel probabilities are polynomials in the primitive probabilities.

Use $\lambda$ in place of $p$ in the boundary windows of Section~\ref{Source3}. Bounded independent counts give the same concentration, with at most $5mn+1$ possibilities for a first count. The variance bound remains $O(n)$. For a random input length uniform on $[4n,5n]$, the largest atom of its total count is at most $1/((n+1)\Pr(D>0))$. Indeed, an infinite walk with increments $D$ spends an expected at most $1/\Pr(D>0)$ steps at any given level, counting even the initial visit. This supplies all length estimates of Section~\ref{Source4}.

It remains to prove separation by output word frequencies. Under an ergodic source, adjoin independent counts and substitution randomness to get an ergodic input-indexed process. For a fixed output pattern count its occurrences starting at each copy of input site zero, using the infinite continuation. Its expected count divided by $\lambda$ gives its stationary output frequency. The ergodic theorem applied to these bounded counts and to the number of copies proves convergence of empirical frequencies, forwards and backwards from input endpoints. Incomplete final sites and windows affect only a bounded number of starts. Hence the tests of Section~\ref{Source3} apply if two input laws have different output frequencies.

The substitution matrix has a right inverse, so tensor powers recover every contiguous word frequency before substitution. These in turn give frequencies at arbitrary prescribed positive output gaps by summing over omitted symbols. We show that they recover the input law.

For a pattern of $a+1$ symbols, $a\ge1$, let $G(z)$ be the generating function of its pre-substitution output frequencies, formed exactly as $F$ in Section~\ref{Source2} by weighting gaps $k_i$ with $z_i^{k_i-1}$. Work at $0<z_i<1$. In counting ordered tuples starting in the copies of site zero, first separate those whose selected sites of origin are all distinct. Their contribution to $G$ is

\[
 \frac{1}{\lambda}\left(\prod_{i=0}^{a} B_i\right)
 F\bigl(\phi(z_1),\ldots,\phi(z_a)\bigr),\qquad
 \phi(z)=\mathbb E z^D,\qquad
 B_i=\mathbb E\sum_{b=1}^D z_i^{b-1}z_{i+1}^{D-b},
\]

where $z_0=z_{a+1}=1$. Indeed the $b$th selected copy leaves $b-1$ copies to its left and $D-b$ to its right. Each intervening unselected input site contributes a factor $\phi$ in its gap. Independence gives the product. The counting identity follows by summing nonnegative terms, with the first site's copies counted per input site and normalized by $\lambda$.

All remaining terms involve fewer distinct input sites. For each consecutive grouping of pattern symbols by common site of origin, their contribution is determined by the count law and the input probabilities at that smaller number of sites. Inconsistent repeated symbols contribute zero. Thus two sources agreeing on those lower order probabilities have identical remaining terms, by conditioning on the counts and summing over the same tuples. Single-site probabilities are unchanged before substitution. Induction now recovers $F$ at each order since all $B_i$ are positive and $\phi((0,1))$ is an open interval in $(0,1)$. Analytic uniqueness in one variable at a time recovers its coefficients. Distinct ergodic inputs consequently admit the required boundary test, completing the extension.

\section{Local statistics of every good code}\label{Source7}

Denote the maximizing stationary law at zero reward by $\mu$. Fix a window length $r$ and $\epsilon>0$. For an input word $x$ of length $N\ge r$, let $\widehat\mu_x(w)$ be the fraction of its $N-r+1$ windows equal to $w$. For some $a,b>0$ and every sufficiently large $N$, every deterministic code of rate at least $C(p)-a$ satisfies

\[
 \Pr\left\{\text{correct decoding and }
 \max_{|w|=r}|\widehat\mu_X(w)-\mu([w])|\ge\epsilon\right\}
 \le 2^{-bN}.
\]

Messages are uniform. In particular the fraction of atypical codewords is at most average error plus the displayed bound. This need not be exponentially small when the error decays slowly.

\headword{Proof.} Take $g$ to be a signed indicator of an $r$-word and $u=\mu(g)$. For sufficiently small $t>0$ differentiability gives $A(tg)\le C(p)+t(u+\epsilon/8)$. Fix a sufficiently large block length $n$ so that

\[
 M_n(tg)/n\le C(p)+t(u+\epsilon/4),
 \qquad (r-1)/n\le\epsilon/8.
\]

Let $Q$ be the output distribution from a maximizing $n$-block input law in this rewarded problem. For every $n$-word $v$,

\[
 D(W_n(\cdot\mid v)\Vert Q)+t s_n(v)\le M_n(tg),
\]

where $s_n$ sums $g$ over internal windows. Indeed, mixing a point mass at $v$ into the optimum would have infinite positive right derivative if its output charged a zero of $Q$. Otherwise the derivative equals the left side minus the right side, by differentiating output entropy minus conditional entropy plus the reward.

Give the receiver separate traces from successive full $n$-blocks and one possible remainder. Use the product reference law $Q$ on full-block outputs with the uniform-input output law on the remainder. For a fixed input $x$, the log likelihood ratio against this reference is a sum of independent bounded variables, since $n$ is fixed, the alphabets are finite and all relevant denominators are positive. The remainder contributes at most $n$ bits since its input has uniform probability at least $2^{-n}$ under that reference experiment.

If the empirical average of $g$ is at least $u+\epsilon$, the internal full-block reward sum is at least $N(u+\epsilon)-(r-1)N/n-O(n+r)$, allowing for omitted windows. The divergence inequality therefore bounds the mean log likelihood ratio by $N(C(p)-t\epsilon/2)$ for large $N$. By Hoeffding's inequality the probability it exceeds $N(C(p)-t\epsilon/4)$ is exponentially small uniformly over such words. Below that threshold, each correct-decoding probability restricted to this event is at most $2^{N(C(p)-t\epsilon/4)}$ times the reference probability of its decoding region. These regions are disjoint, since the original decoder can simply concatenate the traces. Sum over the indicated messages and divide by the number of messages. Taking $a\le t\epsilon/8$ gives exponential decay. Finally take the minimum rate margin and a union bound over the finitely many signed indicators.

\headword{A strict tradeoff.} Let $V(u)$ be the maximum of $J$ over stationary sources with one-density $u$, for $0\le u\le1$. It is continuous and strictly concave. Indeed the maximum exists by compactness and upper semicontinuity. Affinity under mixtures gives concavity, so continuity holds in the interior and the binary entropy bound gives it at the ends. If the graph contained a nontrivial straight segment, a supporting line at an interior point of that segment would touch both endpoints. Subtracting its slope times the one-density would make both endpoint sources optimal, contradicting uniqueness for that reward. The same supporting-line argument gives uniqueness at each prescribed density in the interior, and at the endpoints it is automatic.

\chapter{Inverse deletion and long-range rewards}\label{Inverse}
Use a finite input alphabet of size at least two and retain each symbol independently with probability $0<p\le1$. A receiver sees the retained string in order. Write $\mu_k$ for the $k$-symbol marginal of a two-sided stationary input law $\mu$. Write $T_p\mu$ for the law indexed by successive retained symbols, starting at a retained symbol at the origin. Thus $T_p\mu$ is defined using a mask conditioned to retain site zero. Its successive input gaps in both directions are independent geometric variables, independent of the input. Stationarity follows by moving to the next retained site, which reindexes these gaps and translates the independent stationary input.

The following two results concern the input itself. All logarithms except $\ln$ are base two.

\statement{Theorem}\label{invtheorem} In the metric

\[
 d(\mu,\nu)=\sup_{k\ge1}2^{1-k}\|\mu_k-\nu_k\|_{\rm TV}
\]

one has

\[
 d(\mu,\nu)\le d(T_p\mu,T_p\nu)^{\,p^{3/\ln 2}}.
\]

Here total variation of probability laws is half their $\ell^1$ distance. A finite amount of output information thus separates any two input laws at a prescribed positive distance, even without ergodicity.

\statement{Theorem} Let $\sigma$ be the shift, $f$ any continuous real function on the two-sided input space and $S_l f(x)=\sum_{i=0}^{l-1}f(\sigma^i x)$. Define

\[
 R(N)=\max_{1\le l\le N}\ \sup_{x_{[0,l)}=x'_{[0,l)}}
 |S_l f(x)-S_l f(x')|.
\]

For a stationary law let $J(\mu)$ denote its mutual information per input symbol through the deletion channel. If

\[
 \liminf_{N\to\infty} R(N)/\log N < 1/2,
\]

then exactly one stationary law maximizes $J(\mu)+\mu(f)$, and it is ergodic. In particular, this holds for zero reward and every finite-window reward. It also holds for any additional independent memoryless finite-output substitution at each retained site whose channel matrix has full row rank.

The proof below uses a finite inverse formula with a convergent tail and a grid of distinguishable switching times. It avoids estimating an unknown rate of convergence in an ergodic theorem.

\section{An inverse by small changes of scale}\label{Inverse1}

For $k\ge2$, index projections by $(k-1)$-tuples $g$ of nonnegative integers. Put $|g|=\sum g_i$ and let $\pi_g$ project a $(k+|g|)$-word onto the positions starting at its first symbol and having successive gaps $1+g_i$. Use the same symbol for projection of laws. With $q>1/2$, $\eta=T_q\mu$ satisfies

\begin{equation}
 \mu_k=q^{1-k}\sum_{g}(1-1/q)^{|g|}\pi_g\eta_{k+|g|}.
 \label{Inverseeq1}
\end{equation}

For $k=1$ simply use $\mu_1=\eta_1$. The absolute coefficient sum in \eqref{Inverseeq1} is $(2q-1)^{1-k}$. To verify \eqref{Inverseeq1}, start from one selected survivor. The input gap to the survivor $1+g_i$ steps ahead has probability

\[
 \binom{j-1}{g_i}q^{1+g_i}(1-q)^{j-1-g_i},\qquad j\ge1+g_i,
\]

at gap $j$. For each fixed $j$, summing against $q^{-1}(1-1/q)^{g_i}$ gives $(1-q+q-1)^{j-1}$, equal to one at $j=1$ and zero otherwise. Consecutive gaps use disjoint geometric spacings, so this cancellation holds in all coordinates at once. Absolute convergence permits the rearrangement.

For $q>2/3$ the absolute coefficient sum weighted by $2^{|g|}$ is $(3q-2)^{1-k}$. Hence cutting \eqref{Inverseeq1} after $|g|\le D$ gives $\ell^1$ error at most $2^{-D-1}(3q-2)^{1-k}$. Also, for $e=d(T_q\mu,T_q\nu)$, projection contracts total variation and

\[
 \|\mu_k-\nu_k\|_{\rm TV}\le
 \min\left(1,\left(\frac{2}{3q-2}\right)^{k-1}e\right).
\]

Take $\beta=1/(1-\log(3q-2))$. Using $\min(1,x)\le x^\beta$ and multiplying by $2^{1-k}$ gives $d(\mu,\nu)\le e^\beta$. Two independent stages of retention are a single stage at the product probability. This holds also with the origin retained in both stages. Set $q=p^{1/m}$ for large $m$ and apply the inequality $m$ times. Since $m(1-q)\to-\ln p$, the resulting exponent $\beta^m$ tends to $\exp(3\ln p/\ln 2)$, as claimed. The small steps matter because \eqref{Inverseeq1} need not converge absolutely at the original $p$.

With substitutions having full row rank, a right inverse of the row-stochastic matrix, applied in tensor powers, recovers the law before substitution at each word length. We use only injectivity for this extension.

\section{Maximizers and the cost of joining segments}\label{Inverse2}

Let $W_l$ denote the length-$l$ experiment, including any substitutions, and put $I_l(P)=I(X;W_l(X))$ for input law $P$. Given a split into two input pieces, revealing the output split can only increase information. Conditional independence of the two channel experiments and subadditivity of output entropy bound the revealed information by the sum of the two marginal informations. Thus

\[
 J(\mu)=\lim_l I_l(\mu_l)/l=\inf_l I_l(\mu_l)/l
\]

by subadditivity. It is upper semicontinuous on the compact convex set of stationary laws, since the finite expressions are continuous. If a finite mixture is generated by a label $A$ then the mixed information equals the conditional information plus $I(A;W_l(X))$ by the Markov chain through $X$. The extra term is at most $H(A)$, so $J$ is affine. The maximizers form a nonempty compact face. Denote the maximum by $V$.

If two maximizers differ, some finite cylinder separates them. Maximizing and minimizing its probability on that face gives two disjoint nonempty compact faces. In each, successively maximize the probabilities of all cylinders in a fixed enumeration. Compactness gives a nonempty nested intersection, and it is a singleton since all cylinder probabilities have been fixed. The result is an extreme stationary law. Each extreme stationary law is ergodic, since an invariant event of intermediate probability would split it into two distinct conditional stationary laws. Hence nonuniqueness supplies two distinct ergodic maximizers $U,V_0$.

We will form an $N$-word $X$ by choosing a random length vector $L$ of $b+1$ positive integers summing to $N$ and taking independent source samples of those lengths alternately from $U,V_0$. Lengths are independent of the underlying two-sided samples and channel randomness. Denote the segment laws by $\mu^{(i)}$. Let $Y$ be the entire trace, $K$ the vector of segment trace lengths and $Z$ the list of separated traces. Then

\begin{equation}
 I(X;Y)\ge I(L;K)+
 \mathbb E\sum_i L_i J(\mu^{(i)})-H(K\mid Y).
 \label{Inverseeq2}
\end{equation}

Indeed $I(X;Y)=I(L,X;Y)$ since the channel given $X$ ignores $L$. The pair $(Y,K)$ is equivalent to $Z$. The increase in information from providing $K$ is at most $H(K\mid Y)$. The separated experiment has information $I(L;Z)+I(X;Z\mid L)$ about $(L,X)$. The first term dominates $I(L;K)$ and the second is the mean sum of the segment informations by conditional independence.

Now concatenate independent copies of this entire random $N$-word, choosing the origin uniformly within one block. The resulting stationary input law $\rho$ satisfies

\[
 NJ(\rho)\ge I(X;Y)-\log(N+1).
\]

Indeed condition a long interval on the phase. It contains $m$ full independent blocks and at most two partial ones. Revealing each piece's output length costs at most $(m+2)\log(N+1)$ bits and gives information at least $m I(X;Y)$. Removing the phase conditioning costs at most $\log N$ bits. Divide by the interval length and pass to the limit. For rewards, the uniform phase means that $N\rho(f)$ equals the expected sum over a whole aligned block before phase randomization. Compare each segment to its original two-sided realization. Its symbols agree throughout the segment, so the sum there differs by at most $R(N)$. Hence

\[
 N\rho(f)\ge\mathbb E\sum_i L_i\mu^{(i)}(f)-(b+1)R(N).
\]

Combining with \eqref{Inverseeq2} and $J(\rho)+\rho(f)\le V$ gives the switching budget

\begin{equation}
 I(L;K)\le H(K\mid Y)+\log(N+1)+(b+1)R(N).
 \label{Inverseeq3}
\end{equation}

\section{Recovering the trace cuts without conditioning on their locations}\label{Inverse3}

By Theorem~\ref{invtheorem} and any substitution inversion, the two stationary output laws differ on a finite word $w$. Their frequencies of $w$ are distinct. We explain why these are also the limiting empirical frequencies reading into a segment from either endpoint. The words are always counted in chronological order, including on the left of a cut.

Adjoin a two-sided independent sequence of mask and substitution variables to an ergodic input. This is still ergodic. For example, correlations between products of bounded input functions and finite noise cylinder functions factor into the two correlations. For sufficiently large shift the noise factor equals the product of the means, so the Cesàro averages converge to the products of the joint means by input ergodicity. Extend by density in $L^2$ to all bounded functions and test invariant events.

At each input site record one if it survives and an output occurrence of $w$ starts there, using the whole infinite continuation. Its expectation is $p$ times the stationary output word probability. The two-sided ergodic theorem for this indicator and for survival says their empirical ratio tends almost surely to that word probability on intervals growing in either direction from a fixed endpoint. The end effect from occurrences crossing the right endpoint is at most $|w|-1$. Stopping these intervals at the $t$th surviving site gives the same limit as $t\to\infty$, since there are almost surely infinitely many survivors in either direction. In particular with arbitrarily high probability the word frequencies lie in prescribed neighborhoods for \emph{all} $t\ge T$ once $T$ is sufficiently large. Stationarity gives identical bounds at an independent random input endpoint by averaging over that endpoint.

Take a large integer $n$ and $N=5(b+1)n$. We will use lengths $4n\le L_i\le5n$ for $i\le b$, with the remainder $L_{b+1}\ge5n$. For $i\le b$ let $Y_i$ be the suffix obtained by deleting the first $K_1+\cdots+K_{i-1}$ output symbols from $Y$. We claim

\[
 H(K_i\mid Y_i)=o(\log n)
\]

for each fixed $b$. With probability tending to one, $K_i\in[3.5pn,5.5pn]$ and $K_{i+1}\ge3pn$ by binomial concentration. Choose disjoint neighborhoods of the two frequencies. For a candidate integer cut in this interval require at least $\lfloor3pn\rfloor$ symbols on both sides within $Y_i$. For each $t$ from $T$ to $\lfloor3pn\rfloor$, the $t$ symbols immediately before and immediately after the cut must have frequencies in the respective neighborhoods. Choose $T\ge |w|$ large enough that the two endpoint failures together have probability at most $\epsilon$ in the infinite extensions above. Intersect these events of successful testing with the good length event by a union bound. There is no conditioning of the endpoint tests on the survivor counts.

Two passing cuts cannot differ by $t\ge T$ because $t\le2pn$ and the string between them would have to pass incompatible tests. Choose any passing cut, using a default if none exists. The true cut is then within $T$ except with probability at most $\epsilon+o(1)$. Encoding an exceptional flag followed by either the offset or the entire count gives

\[
 H(K_i\mid Y_i)\le1+\log(2T+1)+(\epsilon+o(1))\log(5n+1).
\]

Take $n$ large and then $\epsilon$ small. Since $Y_i$ is a function of $Y,K_1,\dots,K_{i-1}$, the entropy chain rule bounds $H(K\mid Y)$ by the sum of these $b$ estimates. The final count is determined by total length and earlier counts.

\section{A grid of input cuts}\label{Inverse4}

Choose $0<\gamma<1/2$ and take the first $b$ lengths independently uniform on the integer grid beginning at $4n$ with spacing $\lceil n^{1/2+\gamma}\rceil$ and ending at or below $5n$. The final compensating length makes the total $N$. Then $H(L)=b(1/2-\gamma)\log n+O_b(1)$. Nearest-grid rounding of $K_i/p$ recovers each of the first $b$ lengths with error probability $O_p(n^{-2\gamma})$ by Chebyshev's inequality, since the binomial variance is at most $5n$. The last length then follows by subtraction. Encoding the error flag and, on failure, the grid choices gives $H(L\mid K)=o(\log n)$. Thus \eqref{Inverseeq3} would imply

\[
 b(1/2-\gamma)\log n\le\log(N+1)+(b+1)R(N)+o(\log n).
\]

Fix $c<1/2$ strictly above the stated liminf. Choose $\gamma$ small and then $b$ large enough that $b(1/2-\gamma)>1+(b+1)c$. Along arbitrarily large $M$ with $R(M)<c\log M$ take $n=\lfloor M/[5(b+1)]\rfloor$. Then $N\le M$, $R(N)\le R(M)$ and $\log M=\log n+O_b(1)$. This contradicts the displayed inequality. The maximizing law is unique and, as an extreme law, ergodic.

For example, with bounded $|g|\le1$ and $f(x)=\sum_{j\ge1}a_jg(x_0,x_j)$, $|a_j|\le A/j^2$, one has $R(N)\le2A\sum_{j\ge1}\min(j,N)/j^2\le2A\ln N+O(A)$. Thus every $A<1/(4\ln2)$ works, even with any additional finite-window reward. This example has no finite range requirement.

\section{Choosing a scale for the inverse metric}\label{optweight}

The metric in Theorem~\ref{invtheorem} weights a cylinder of length $k$ by $2^{1-k}$. The base two is convenient when extracting the probability of one separating word from a total variation comparison. For small survival probabilities it is useful to allow a different base. We give the resulting quantitative tradeoff, keeping the alphabet size explicit.

\begin{proposition}
Let $b>1$, let the alphabet size be $d\ge2$ and set
\[
 d_b(\mu,\nu)=\sup_{k\ge1} b^{1-k}\|\mu_k-\nu_k\|_{\rm TV},
 \qquad \alpha_b=\frac{1+b}{\ln b}.
\]
Then
\[
 d_b(\mu,\nu)\le d_b(T_p\mu,T_p\nu)^{p^{\alpha_b}}.
\]
Suppose that two input probabilities for a word of length $r$ differ by at least $\epsilon>0$. Put
\[
 D=(b^{1-r}\epsilon)^{p^{-\alpha_b}},\qquad
 L=1+\left\lfloor\frac{\ln(1/D)}{\ln b}\right\rfloor.
\]
There is a survivor word of some length $k\le L$ with probability difference at least
\[
 \frac{2D}{d}(b/d)^{k-1}.
\]
\end{proposition}

\begin{proof}
Let $q>b/(1+b)$. Weighting the absolute coefficients of \eqref{Inverseeq1} by $b^{|g|}$ gives
\[
 q^{1-k}\prod_{i=1}^{k-1}
 \left(\sum_{j\ge0}[b(1/q-1)]^j\right)
 =((1+b)q-b)^{1-k}.
\]
Thus if $e=d_b(T_q\mu,T_q\nu)$, the variation distance of the $k$-word inputs is at most
\[
 \min\left(1,e\left(\frac{b}{(1+b)q-b}\right)^{k-1}\right).
\]
With $\gamma=\ln b/\ln(b/((1+b)q-b))$, raising the second argument of this minimum to the power $\gamma$ bounds the minimum from above. Multiplying by $b^{1-k}$ and taking the supremum gives the estimate with exponent $\gamma$ for this single stage. Set $q=p^{1/m}$. Then
\[
 \lim_{m\to\infty}m\ln\gamma
 =\frac{1+b}{\ln b}\ln p
\]
by differentiability at $q=1$. Iteration proves the first assertion.

The given input word implies $d_b(\mu,\nu)\ge b^{1-r}\epsilon$, so the distance of the survivor laws is at least $D$. The supremum defining a positive distance is attained because its tail tends uniformly to zero. At a maximizing length $k$ one has $1\ge b^{k-1}D$, which implies $k\le L$. The sum of the absolute coordinate differences is at least $2b^{k-1}D$, so division by $d^k$ proves the last assertion.
\end{proof}

The minimum of $\alpha_b$ on $(1,\infty)$ occurs at the unique solution $b_*$ of
\[
 \ln b_*=1+1/b_*.
\]
Indeed the derivative has the sign of $\ln b-1-1/b$, which increases strictly from a negative value to infinity. At the solution $\alpha_{b_*}=b_*$. The interval $(3,4)$ contains the root. This optimization is specific to the preceding weighted argument. It supplies no lower bound on how well any inverse could perform.

For binary inputs a convenient integer choice is $b=4$. Since $b/d\ge1$ and $2/d=1$, the word discrepancy is at least $D$ without any further loss. Given $0<\epsilon<1$, put
\[
 K_4=\left\lceil p^{-5/\ln4}\log(4^{r-1}/\epsilon)\right\rceil .
\]
The output word can be taken of length at most $1+\lfloor K_4/2\rfloor$ and discrepancy at least $2^{-K_4}$. Thus in Chapter~\ref{Uniform} one may replace $K$ by the smaller of its displayed bound and $K_4$, retaining the same rule $R=r+K$ and recomputing all later constants. This gives an improvement in the power of $1/p$ over the base-two estimate in Section~\ref{Capacity6}. At moderate $p$ the factor multiplying $r-1$ in the logarithm can offset that improvement.

\begin{example}
Take $p=1/2$, $r=3$ and $\epsilon=1/8$. Since $(1/2)^{-5/\ln4}=\mathrm e^{5/2}$, the last formula gives $K_4=\lceil 7\mathrm e^{5/2}\rceil=86$. One can test words of length at most 44 with discrepancy threshold $2^{-86}$. The base-two test of Section~\ref{Capacity6} uses $\lceil 2+5\mathrm e^3\rceil=103$. These are worst-case tests. For a change in the one-symbol law, the discrepancy passes through deletion unchanged and one should simply test that symbol.
\end{example}

\chapter{A finite stability estimate}\label{Uniform}
Let each input bit survive independently with probability $0<p<1$. Write $W_j$ for the channel on $j$ bits with output the ordered surviving string. For a stationary two-sided binary input law $\mu$ put

\[
 J(\mu)=\lim_{j\to\infty}j^{-1}I(X_1^j;W_j(X_1^j)),\qquad
 A=\sup_\mu\{J(\mu)+\mu(f)\},
\]

where $f$ is any real function on $s$ consecutive bits. All logarithms are binary. For the identification of the zero-reward supremum with capacity see Chapter~\ref{Source} and \cite{KM}. The result below concerns the maximizing source. It gives a second proof of uniqueness using finite scales in place of convergence of ergodic averages.

\statement{Theorem} Fix $r\ge1$ and $0<\epsilon<1$. Choose the following bounds, with every integer rounded upwards as needed,

\[
 \begin{aligned}
 F&=\|f\|_\infty,\quad B=(s-1)F,\quad M=(2/p)^{r-1},\\
 b&=\lceil8/p\rceil,\quad K=\lceil 2+2^b\log(M/\epsilon)\rceil,\quad
 R=r+K,\quad a=p\,2^{-K}/8,\\
 m_0&=2^{16}\lceil 1+R+s+F+B+1/a\rceil,\quad
 H=\lceil 2^{24}a^{-3}\rceil,\qquad L_* = 2^{4m_0\,128^H}.
 \end{aligned}
\]

Any two stationary sources with rewarded values at least $A-1/L_*$ differ in the probability of each $r$-bit word by less than $\epsilon$. The sources need not be ergodic. The bound is intentionally very large. All the parameters can use conservative estimates from a positive lower bound on $p$ and upper bounds on norms. Keep $m_0$ a multiple of 32.

The idea is to test two possible maximizers using a change of source at an unknown location. A finite extension of each test source is selected by its \emph{expected} output statistic, so the channel still uses fresh randomness. We select at a much larger scale than the eventual test. This separation makes the cost of selecting favorable inputs small enough to pay for the boundary uncertainty.

\section{From messages to a finite output test}\label{Uniform1}

For each stationary source, read its survivor sequence beginning at a retained bit at zero, conditional on retaining it. The successive input gaps are independent geometric variables of parameter $p$, independent of the input. This gives a stationary law in survivor index by translation invariance.

If the two input laws differ by at least $\epsilon$ on some specified $r$-word, the survivor laws differ by at least $2^{-K}$ on some word of length at most $R$. For $r=1$ this is immediate. Otherwise set $d=r-1$. Let $u(j)$ be the difference of input probabilities of seeing the specified symbols at successive gaps $j_1,\ldots,j_d\ge1$, and set

\[
 P(z)=\sum_j u(j)z^{\sum_i(j_i-1)}.
\]

Then $|P|\le M$ on $|z|\le1-p/2$ and $|P(0)|\ge\epsilon$. Let $v(h)$ be the analogous difference at survivor gaps $h_i\ge1$. For $c=1-p$,

\[
 P(c+w)=p^{-d}\sum_h v(h)(w/p)^{\sum_i(h_i-1)}.
\]

Indeed, expanding each factor $(c+w)^{j_i-1}$ gives the coefficients $\binom{j_i-1}{h_i-1}c^{j_i-h_i}$, which after multiplication by $p^{h_i}$ are the probabilities of sums of $h_i$ geometric gaps. The expansions converge absolutely for $|w|<p$.

If every indicated contiguous survivor word difference has magnitude at most $2^{-K}$, terms with total excess gap $k=\sum_i(h_i-1)<K$ have $|v(h)|\le2^{k-K}$ by summing over intervening bits. This bound continues to hold trivially for $k\ge K$. Thus for $|w|\le p/8$,

\[
 |P(c+w)|\le p^{-d}2^{-K}(1-1/4)^{-d}\le M2^{-K}.
\]

Move the center from $c$ to zero in $b$ equal steps of length at most $p/8$. At each center the disk of radius $p/2$ has bound $M$. Hadamard's three-circle theorem for radii $p/8,p/4,p/2$ takes the geometric mean of the small and large bounds on the middle disk, which contains the next small disk. Hence $|P(0)|\le M2^{-K/2^b}<\epsilon$, a contradiction.

\section{A favorable window with a small information cost}\label{Uniform2}

For a distribution $P_j$ of input words of length $j$ let $Q_j(P_j)$ be the block mutual information plus the expected sum of $f$ over its internal windows. It is concave in the input law. The information for adjacent blocks is at most the sum of their informations, by revealing the output cut and using conditional independence of the channels. Thus the stationary information limit exists and is the infimum of the normalized terms. This gives upper semicontinuity and hence existence of a maximizing stationary source by compactness of consistent marginals. For $j\ge s$ we have

\[
 Q_j(P_j)\le jA+\log(j+1)+B.
\]

Indeed concatenate independent $j$-blocks and randomize the phase. Given phase, separating their outputs improves information by at most $\log(j+1)$ per block, the cost of their survivor counts. Two end fragments cost a bounded amount at fixed $j$. Removing the phase information costs at most $\log j$ in total. At most $s-1$ reward windows per block cross seams. Passing to rates proves the bound.

Suppose two near-maximizers as in the theorem violate its conclusion. Fix the separating survivor word $v$ of length $l\le R$ from Section~\ref{Uniform1} and let $q$ be the midpoint of its two survivor frequencies. In each stationary experiment, write

\[
 U_i=\mathbf{1}_{\{i\text{ survives}\}}\left(
 \mathbf{1}_{\{\text{the survivor word beginning at }i\text{ is }v\}}-q\right).
\]

Its mean is at least $4a$ in the first source and at most $-4a$ in the second, ordering them appropriately. Let $V_t$ be the second moment of the average of $U_1,\ldots,U_t$, separately for each source. For multiples $t'$ of $t$, the expected mean squared difference between the aligned $t$-block averages and the full $t'$-average equals $V_t-V_{t'}$ by stationarity.

Take $m=m_0\,128^i$ with $0\le i<H$, and put

\[
 n=2^m,\qquad h=2^{m/32},\qquad T=h^2,\qquad L=n^4.
\]

The next $h$ equals the current $L$. The sum of both sources' drops telescopes to at most two. Choose one index where each drop $V_h-V_L\le 2^{-22}a^3$. In the following estimates $L\le L_*$, and $h\ge 2^{20}(1+R+s+F+B+1/a)^4$ by the choice of $m_0$.

For an input window of length $L$ let $Z$ be the count of internal occurrences of $v$ in its trace minus $q$ times the trace length. The difference from $\sum_{i=1}^L U_i$ is bounded by $l$, allowing for unfinished words. Set $G=\mathbb E[Z\mid X_1^L]/L$. Select the event $G\ge2a$ in the first source, $G\le-2a$ in the second. Each event has probability $w\ge a$ by $|G|\le1$ and the mean estimates. Importantly the event uses only input symbols.

Under this conditioning the $L$-block law has score at least

\[
 LA-E,\qquad E=(2+2B+\log(L+1))/a.
\]

In fact the original law has score at least $LA-B-1$ by the infimum formula. Revealing the event indicator loses at most one bit in average conditional information, and the complementary law has score at most $LA+B+\log(L+1)$. These bounds give the assertion.

For $4n\le k\le8n$ take a uniformly located contiguous $k$-block of the selected input window. Its marginal law $P_k$ satisfies

\[
 Q_k(P_k)\ge kA-B-1.
\]

To see this, partition into full $k$-blocks for each of the $k$ offsets, leaving two short ends. Information is subadditive and the ends contribute at most $2k(1+F)$ together. The missing reward across cuts costs at most $(L/k+1)B$. Every possible full-block start appears exactly once over these partitions. Concavity therefore gives

\[
 Q_k(P_k)\ge \frac{k}{L-k+1}
 [LA-E-2k(1+F)-(L/k+1)B].
\]

Using $|A|\le1+F$, the loss beyond $B$ is at most
$k[E+3k(1+F)+2B]/(L-k+1)<1$ by the size choices.

\section{Simultaneous tests at a random endpoint}\label{Uniform3}

In either selected window the average $\overline U$ of all $L$ scores has the desired sign and magnitude at least $a$ except with conditional probability below $1/1024$. Indeed changing one survival bit changes $Z$ by at most $2(l+1)$ since only windows straddling the edit can change. The conditional variance of $Z$ given the input is at most $4L(l+1)^2$ by the martingale of successively revealed mask bits. The selection leaves this bound unchanged. Use Chebyshev at deviation $aL/2$ and $l/L\le a/2$.

Replace $U_i$ by the average on its aligned $h$-block and let $d_i$ be the square of the difference of this replacement from $\overline U$. By the drop estimate,

\[
 \mathbb E\left[L^{-1}\sum_i d_i\mid\text{selection}\right]\le 2^{-22}a^2.
\]

For a deterministic nonnegative list the number of starting indices having some forward interval of average above $a^2/16$ is at most $16\sum_i d_i/a^2$. Indeed take the leftmost offending start, select a witnessing interval, and repeat after that interval. The disjoint intervals cover all offending starts. The same applies backwards. For a uniformly chosen $k$-block the starting index and final index are each uniform on $L-k+1\ge L/2$ possibilities. Thus with conditional failure probability at most $64\cdot 2^{-22}$, every prefix and suffix has replacement average within $a/4$ of $\overline U$ by Cauchy--Schwarz.

Undoing the replacement in an interval of length $j\ge T$ costs at most $4h/j\le a/4$ in average, since only two partial blocks contribute. For any prefix or suffix of the trace of length $t\ge T$ take the corresponding input prefix or suffix, of length $j\ge t$, cutting at the appropriate survivor. Its score sum differs from the trace statistic (internal count minus $qt$) by at most $l$. Since $l/T<a/4$, all these trace statistics have the desired strict sign simultaneously, except with probability below $1/256$. The auxiliary infinite continuation was used only for the estimates. The tests themselves use just the trace.

\section{A finite contradiction}\label{Uniform4}

Choose independent lengths $L_1,L_2,L_3$ uniform on the integers from $4n$ to $5n$, and $L_4=20n-L_1-L_2-L_3$. Given these lengths draw independent input segments with the corresponding $P_k$ laws, alternating the two types. Let $X$ be the joined input, $Y$ its joined trace, $Z'$ the four separate traces, $K_i$ their lengths, and $\mathbf L,\mathbf K$ the length vectors.

For each of the first three cuts, discard earlier traces using their revealed lengths. In the remaining trace search for a cut between $3.5pn$ and $5.5pn$, with at least $\lfloor3pn\rfloor$ symbols on either side, satisfying the correct opposing sign tests for every integer length $T\le t\le\lfloor3pn\rfloor$ immediately before and after it. Take the first such cut or a default if none exists. The true cut passes except with probability below $1/16$. Indeed use Section~\ref{Uniform3} on the adjacent segments, and binomial concentration to place the first length in that range and the next at least $3pn$. Chebyshev gives failure at most $40/(p^2n)$ for the lengths. Any two passing cuts are less than $T$ apart, since the intervening substring otherwise has to pass opposing tests. These failure probabilities are unconditional, even though the estimator uses preceding counts. Encoding a failure flag and then the true count or its offset from the estimate gives

\[
 H(\mathbf K\mid Y)
 \le 3[1+\log(2T+1)+\tfrac1{16}\log(5n+1)]
 \le 3(4+m/8).
\]

Here the chain rule gives the earlier counts for each estimate, and the last count is determined.

For $i\le3$, the maximum mass of $K_i$ is at most $1/(p(n+1))$ since $\sum_{j=t}^\infty\binom jt p^t(1-p)^{j-t}=1/p$. Its conditional entropy given $L_i$ is at most $m/2+3$ by adding independent uniform noise of width one and applying the Gaussian entropy bound at variance at most $5n/4+1/12$. Independence of the first three pairs gives

\[
 I(\mathbf L;\mathbf K)\ge3(m/2-\log(1/p)-3).
\]

The joined trace depends on the lengths only through $X$. The separate traces can be recovered from $Y,\mathbf K$. Hence

\[
 I(X;Y)\ge I(\mathbf L;\mathbf K)+I(X;Z'\mid\mathbf L)-H(\mathbf K\mid Y).
\]

By the $k$-block bound and conditional independence, the middle term plus expected joined reward is at least $20n A-7B-4$, including the three seams. Thus the joined score is at least
$20n A+9m/8-3\log(1/p)-7B-25$.
This exceeds $20n A+\log(20n+1)+B$ since $m/8>3\log(1/p)+8B+30$, contradicting Section~\ref{Uniform2}. The theorem follows.

\subsection{Checking the scale choices}

We give details of the coarse inequalities, since one can lose the surplus by spending the entropy of a count twice. Put $u=1+R+s+F+B+1/a$. The choice $m\ge2^{16}u$ gives $h=2^{m/32}\ge 2^{20}u^4$ since $\log u\le 2u$ for $u\ge1$. Also $1/p\le1/a$ and $m\le h$ at these scales. Thus $E\le(3+2u+4h)u\le9h^2$. For $k\le8n$ and $n=h^{32}$,
\[
 \frac{k[E+3k(1+F)+2B]}{L-k+1}
 \le\frac{16}{n^3}(9h^2+24nh+2h)<1 .
\]
The Chebyshev bound for the selected $L$-window is $16(l+1)^2/(a^2 L)$, since its conditional expectation given the input is used in the test. It is below $1/1024$ even at the smallest allowed $h$. The two errors in undoing the replacement are at most $4/h$ and $l/h^2$, each less than $a/4$. There is no need to sum failure probabilities over trace lengths once the maximal estimate has been applied.

Finally $T=2^{m/16}$, so the cost of describing a single cut is at most
\[
 1+\log 3 + m/16 + (m+\log 6)/16 \le 4+m/8.
\]
Subtracting three such costs from the lower bound for the length information leaves $9m/8-3\log(1/p)-21$. The four score losses of one bit each explain the constant $25$ above. Even after charging $\log(20n+1)\le m+5$ once for the full experiment, the remaining $m/8$ dominates all the constant errors.

\section{A fixed block size for recovery}\label{Uniform5}

Let $P$ be any input law of length $N\ge s$ whose score is within one bit of the maximum at that length. The stationary process of independently concatenated blocks with uniform phase has rewarded value at least
$A-[\log(N+1)+2B+1]/N$
by the proof in Section~\ref{Uniform2}, applying the stationary maximizer for the finite lower bound. Compute $L_*$ for tolerance $\epsilon/2$. Choose $N\ge\max(r,s)$ with

\[
 [\log(N+1)+2B+1]/N\le1/L_*,\qquad (r-1)/N\le\epsilon/2.
\]

Then the expected internal frequency of \emph{every} $r$-word in $P$ differs from the stationary maximizing probability by less than $\epsilon$. Indeed only a fraction $(r-1)/N$ of windows cross a seam. One may take $N$ by doubling with an integer upper bound for the logarithm. A one-bit approximate finite optimizer is obtainable by enumerating rational input laws and bounding the finite objective by continuity of entropy. For example, on an alphabet of size $m'$ the entropy change at total variation distance $\delta\le1/2$ is at most $h_2(\delta)+\delta\log m'$ by coupling and revealing the mismatch indicator. The output alphabet size is below $2^{N+1}$ and both conditional entropy and reward are linear in the input law. This supplies a mesh size before optimization. The block length bound is independent of any observed convergence or optimizer gap.

For the same $s$, a perturbation of the reward by at most $1/(2L_*)$ in sup norm changes the maximizing $r$-word probabilities by less than $\epsilon$, by evaluating the new optimum under the old objective. This is an explicit modulus for every bounded family of finite-window rewards.

\chapter{Finite coding and recovery of the input}\label{Capacity}
Let $p=1-d$ be the survival probability. All logs use bits, except $\ln$ and natural exponentials. Each of $n$ input bits survives independently with probability $p$. Neither terminal sees the mask. The output is the concatenation of surviving symbols. Messages are equiprobable. The capacity below is for vanishing average error.

\section{A dyadic series and coding bounds}\label{Capacity1}

For a word $x$ of length $n$ and any word $y$ of length $k\le n$ let $e(x,y)$ count increasing embeddings of $y$ into $x$, with $e(x,\varnothing)=1$. Put $b_k=p^k(1-p)^{n-k}$. Starting with $u_0(x)=1$ for every word, make exactly $n$ passes, with $j=0,\ldots,n-1$,

\[
 r_j(y)=\sum_{|x|=n}e(x,y)u_j(x),\qquad
 u_{j+1}(x)=u_j(x)\prod_{y:e(x,y)>0}
 \left(\frac{e(x,y)}{r_j(y)}\right)^{b_{|y|}e(x,y)}.
\]

Use fresh initial data at each size. Define the elementary function

\[
 L_n(p)=\log\sum_{|x|=n}u_n(x).
\]

\statement{Theorem} For every $0<d<1$ the exact answer in series form is

\begin{equation}
 \boxed{\displaystyle C_{\rm del}(d)
 =p+\sum_{j=1}^\infty
 \frac{L_{2^j}(p)-2L_{2^{j-1}}(p)}{2^j}.}
 \label{Capacityeq1}
\end{equation}

The sum is absolutely and uniformly convergent. At \emph{every} positive integer $n$, with $H_n$ the entropy of $\operatorname{Bin}(n,p)$,

\begin{equation}
 L_n-H_n\le n C_{\rm del}(d)\le L_n+1. \label{Capacityeq2}
\end{equation}

Thus the signed remainder after size $n=2^J$ belongs to $[-H_n/n,1/n]$. All terms use finite sums, products, quotients, powers and logarithms of explicit data. There is no maximization, equation to solve, derivative to evaluate, or unspecified choice of source in \eqref{Capacityeq1}. The endpoints by continuity are $0$ at $p=0$ and $1$ at $p=1$.

The second result is a direct operational test of the same functions. It uses edit-distance smoothing on actual output strings, without segmenting the received word.

\statement{Finite-length theorem} Choose $\lambda\ge1$, $t>0$, $s>0$ and set

\[
 a=n\log\big((1+2^{-\lambda})(1+2^{1-\lambda})\big),\quad
 B=2n\lambda+n,\qquad
 \beta=\exp(-t^2/(2n\lambda^2))+2^{-s}.
\]

For any positive integer $M$ the following statements hold.

\begin{itemize}
\item If $\log M\le L_n-a-1-t-s-\log(B+1)$, there exists a length-$n$ code with $M$ messages and average error at most $\beta$.
\item If $\log M\ge L_n+1+2a+t+s$, every length-$n$ code with $M$ messages has average success probability at most $\beta$.
\end{itemize}

Taking $\lambda=\log(2n)$, $s$ fixed and $t$ a fixed multiple of $\lambda\sqrt n$ gives

\[
 \log M^*(n,\varepsilon)=n C_{\rm del}(d)+O_\varepsilon(\sqrt n\log(2n))
\]

uniformly over the channel parameter for every fixed $0<\varepsilon<1$. Here $M^*$ is the largest message count at average error at most $\varepsilon$. Choose $\beta<\min(\varepsilon,1-\varepsilon)$, round the lower count down and use one message if the lower exponent is negative. For a fixed rate gap $\delta>0$ on either side of capacity, choose $\lambda$ constant large enough that $2a/n<\delta/4$ and $s=t=n\delta/4$. Equation \eqref{Capacityeq2} gives exponential error below capacity and exponential decay of success above it for all sufficiently large $n$. This includes a strong converse.

\section{An input distribution and a converse bound}\label{Capacity2}

Write $W_x(y)=e(x,y)b_{|y|}$ and let $I(P)$ be the mutual information for an input of law $P$. Normalize $u_j$ to $P_j$ and put $Q_j=P_j W$, $D_j(x)=D(W_x\Vert Q_j)$ where $D$ is relative entropy. Then

\[
 u_{j+1}(x)=P_j(x)2^{D_j(x)},\qquad Z_j=\sum_x u_{j+1}(x).
\]

Indeed $b_k$ cancels inside each ratio, and the exponents sum to one. Jensen and data processing give

\[
 I(P_j)\le\log Z_j
 = I(P_{j+1})+D(Q_{j+1}\Vert Q_j)-D(P_{j+1}\Vert P_j)
 \le I(P_{j+1}).
\]

The middle identity follows by taking the $P_{j+1}$ expectation of $\log(P_{j+1}/P_j)=D_j-\log Z_j$. In particular the normalizers increase weakly and $I(P_n)\ge\log Z_{n-1}=L_n$. Also $0\le L_n\le n$.

Let $Q$ be the normalized geometric mean of $Q_0,\ldots,Q_{n-1}$. The unnormalized mass is at most one by the arithmetic-geometric mean inequality. Thus for every $x$,

\[
 D(W_x\Vert Q)\le \frac1n\sum_{j<n}D_j(x)
 =\frac{\log(P_n(x)/P_0(x))+\sum_{j<n}\log Z_j}{n}\le 1+L_n.
\]

Averaging this over an arbitrary input law $P$ gives $I(P)+D(PW\Vert Q)\le L_n+1$.

\section{Why these numbers give the operational value}\label{Capacity3}

Let $A_n$ denote the maximum mutual information for the length-$n$ experiment, attained by compactness. For any split into two input blocks, revealing the output split can only help. The two outputs are independent conditional on the input, so entropy subadditivity gives $A_{n+m}\le A_n+A_m$. Conversely, concatenating $k$ independent maximizing $n$-blocks and forgetting their output lengths loses at most $kH_n$ bits. Hence $A_{kn}\ge k(A_n-H_n)$. Writing $c=\inf_n A_n/n$, subadditivity gives $A_m/m\to c$ by division into full blocks and a bounded remainder. Sending $k$ to infinity gives

\[
 L_n-H_n\le A_n-H_n\le nc\le A_n\le L_n+1.
\]

The finite-length theorem proved next uses no identification of $c$ with capacity. Taking $\lambda=\log(2n)$ and $s=t=n^{2/3}$ gives $\beta\to0$ and both rate thresholds converge to $c$. This proves achievability at every rate below $c$ and the converse at every rate above $c$. One may also expurgate the worst half of the messages to obtain vanishing maximal error. Finally $L_1=p$, and the partial sums in \eqref{Capacityeq1} telescope to $L_n/n$ at dyadic $n$. The deviation from $c$ is at most $(1+\log(n+1))/n$. Summing the bounds at consecutive dyadic scales proves absolute uniform convergence. Each term extends continuously to the endpoints, since $p$ enters the recurrence through continuous exponents and all recursively computed bases stay positive. At $p=0,1$ direct substitution gives $L_n=0,n$ respectively.

\section{Smoothing on the space of traces}\label{Capacity4}

Work on all words of lengths zero through $n$. Use insertion and deletion distance $\ell$, with each operation costing one. For any probability vector $R$ on those words put

\[
 R^+(y)=\max_z R(z)2^{-\lambda\ell(y,z)}.
\]

This is positive everywhere and dominates $R$. Its log changes by at most $\lambda$ per edit by the triangle inequality. Its total mass is at most $2^a$. Indeed, replace the maximum by a sum. For fixed $z$ every shortest edit can be performed by deleting $i$ symbols and inserting $j$ symbols, by preserving a longest common subsequence. There are at most $\binom ni$ deletion choices and $\binom nj 2^j$ choices for the inserted symbols and their positions in the final word. Summing these bounds against $2^{-\lambda(i+j)}$ gives $2^a$. The same log regularity and mass bound hold for convex combinations of such smoothed vectors, by summing their multiplicative inequalities.

Set $U_x=W_x^+$. For any positive denominator $V$ with this log regularity, changing a single mask bit changes the score $\log(U_x(Y)/V(Y))$ by at most $2\lambda$, for fixed $x$. The independent bounded differences inequality therefore bounds each one-sided deviation of size $t$ from its conditional mean by $\exp(-t^2/(2n\lambda^2))$. This follows also by exposing the mask successively. The conditional mean increments have conditional range of length at most $2\lambda$ by coupling the same remaining bits, so Hoeffding's lemma and exponential Markov give the bound.

\subsection{Converse}

Take $V=Q^+$. Under $W_x$, the mean score is at most

\[
 D(W_x\Vert Q)+\mathbb E_{W_x}\log(U_x/W_x)
 \le L_n+1+a,
\]

using Jensen on the support of $W_x$. For a decoding region where the score is at most $L_n+1+a+t$, the true output probabilities are bounded by $2^{L_n+1+a+t}V(y)$. Summing over disjoint regions costs a further factor $2^a$. Therefore the average success probability is at most

\[
 \exp(-t^2/(2n\lambda^2))+2^{L_n+1+2a+t}/M.
\]

This proves the converse assertion. A randomized decoder obeys the same bound by weighting each output by its decoding probabilities. Randomized encoding cannot beat the best word for each message.

\subsection{Achievability}

Use $P=P_n$ and $V=\sum_x P(x)U_x$. Write $S_x(y)=\log(U_x(y)/V(y))$ and $g(x)=\mathbb E_{W_x} S_x$. Then

\[
 \mathbb E_P g\ge I(P)-\mathbb E_{PW}\log(V/(PW))\ge L_n-a
\]

by $U_x\ge W_x$ and Jensen. Each $W_x$ puts at least $2^{-n}$ on some word, since there are only $2^n$ masks. Every pair of possible outputs is at edit distance at most $2n$. Hence every $U_x$ is at least $2^{-B}$ everywhere and at most one, so $g(x)\le B$.

Put $T=L_n-a-1$. Under the hypothesis for achievability $T>0$. The mass $\gamma$ of $G=\{x:g(x)\ge T\}$ is at least $1/(B+1)$ since $\mathbb E_P g\ge T+1$ and $\mathbb E_P g\le T+\gamma B$. Draw the codewords independently from $P$ conditioned on $G$. Accept a unique message scoring at least $T-t$ and declare error on ambiguity. The true score fails the test with probability at most the bounded differences tail. For each fixed received word $y$, the unconditioned expectation of $2^{S_x(y)}$ under $P$ equals one. A wrong codeword, independent of $y$, thus passes with probability at most $(B+1)2^{-T+t}$. The union bound proves the assertion for some deterministic code. For repeated words, keep one representative per distinct word, directing all previous decisions for the group to that representative. This preserves total success. Give all remaining messages unused input words without changing those decisions, possible since $M\le2^n$.

This proves the finite-length theorem. The edit envelope costs at most $a$ bits of log mass, which is bounded independently of $n$ when $\lambda=\log(2n)$. A raw likelihood ratio can have arbitrary jumps near an impossible trace. Smoothing both numerator and denominator is what allows the same bounded differences estimate in both directions.

\section{The same iteration gives the optimizing source}\label{Capacity5}

For a stationary binary law $\mu$ let $J(\mu)$ be the limit of length-$k$ mutual information divided by $k$. The limit exists by subadditivity and is at most $c$. Concatenating independent $n$-blocks of law $P_n$ with a uniform random phase gives a stationary law of rate at least $(L_n-H_n)/n$. Indeed after conditioning on phase, the cost of revealing the lengths of the separated full blocks is at most $H_n$ each. The two partial ends and the phase cost a bounded number of bits at fixed $n$. This proves that the stationary supremum is $c$. It is attained by compactness and upper semicontinuity, since $J$ is the infimum of the normalized continuous finite information functions.

Chapters~\ref{Inverse} and~\ref{Uniform} each imply a unique maximizing stationary law $\mu^*$. For a binary word $v$ of length $r$ define

\[
 h_n(v)=\frac{\sum_x u_n(x)\,\#\{i:x_{i+1}\cdots x_{i+r}=v,\ 0\le i\le n-r\}}
 {(n-r+1)\sum_xu_n(x)} .
\]

Then $\mu^*([v])=\lim_{n\to\infty}h_n(v)$. Indeed every subsequential limit of the stationary laws above attains $c$, and windows crossing a seam account for at most $(r-1)/n$. The convergence even has an explicit, though extremely large, modulus. Use the zero reward, $s=1$ and tolerance $\epsilon/2$ in Chapter~\ref{Uniform}, obtaining $L_*$. For all $n\ge r$ with

\[
 (1+\log(n+1))/n\le1/L_*,\qquad (r-1)/n\le\epsilon/2,
\]

the error is below $\epsilon$ on every $r$-word. This follows directly from \eqref{Capacityeq2} and the lower rate of the stationary laws. The same elementary terms therefore determine the operational value and every finite-dimensional distribution of its unique stationary input. Only the second conclusion depends on uniqueness.

\section{An explicit penalty for atypical words in good codes}\label{Capacity6}

Here is a uniform version of the earlier local-statistics result. Two improvements follow by combining the proofs.

\headword{Shorter tests.} In the finite-scale theorem of Chapter~\ref{Uniform} for binary inputs one may use the smaller of the stated $K$ and

\[
 K'=\left\lceil 2+p^{-3/\ln 2}\log(2^{r-1}/\epsilon)\right\rceil
\]

and then recompute the subsequent parameters. Indeed if two $r$-word probabilities differ by at least $\epsilon$, the metric of the inverse theorem of Chapter~\ref{Inverse} is at least $2^{1-r}\epsilon$. Their survivor distance is thus at least $2^{2-K'}$. The supremum in that metric is attained when positive since the length weights tend to zero. At an attaining length $k$ we have $k\le K'$ and some word probability differs by at least $2^{1-k}$ times total variation, by summing the absolute differences. This supplies exactly the test required in Section~\ref{Capacity1} of the finite-scale proof.

\headword{An operational bound.} Fix $r$ and $0<\epsilon<1$, and take $L_*$ at tolerance $\epsilon/2$ and zero reward, with the optional improvement above. Let $n\ge r$ satisfy $(r-1)/n\le\epsilon/2$. For any deterministic code of size $M$, let $E$ be the event that some internal $r$-word frequency differs from its probability under $\mu^*$ by at least $\epsilon$. For every $\lambda\ge1$ and $t>0$, with $a$ from Section~\ref{Capacity1},

\begin{equation}
 \Pr(E\ \text{and correct decoding})
 \le \exp(-t^2/(2n\lambda^2))
 +\frac{2^{r+1}}{M}2^{nc-n/L_*+H_n+2a+t}. \label{Capacityeq3}
\end{equation}

To prove this, partition atypical messages according to the first witnessing word and sign in a fixed enumeration. For any input law supported on one such class, join independent blocks and take a uniform phase. The stationary law has the same signed discrepancy of at least $\epsilon/2$, because at most $(r-1)/n$ of the windows cross block boundaries. Its rate is below $c-1/L_*$ by the quantitative theorem and is at least $(I(P)-H_n)/n$. Thus even the maximum block information within that class is at most $nc-n/L_*+H_n$.

Take as reference the output law of a maximizing input restricted to the nonempty class. Every row in the class has divergence to that reference at most the class maximum. Indeed mixing in a new row of weight $h$ would give positive infinite right derivative of output entropy at zero if that row used a missing output. Otherwise the derivative of information is the row divergence minus current information, by direct differentiation. It cannot be positive. Apply Section~\ref{Capacity4} with this reference separately to each class. The exceptional tail is paid once per transmitted word. The low-score success mass sums to at most $2^{nc-n/L_*+H_n+2a+t}$ per class before division by $M$. There are at most $2^{r+1}$ classes. This proves \eqref{Capacityeq3}.

In particular choose $\lambda$ so $2a/n\le1/(8L_*)$, take $t=n/(8L_*)$ and require $\log M\ge nc-n/(4L_*)$. Then the second term is at most $2^{r+1}(n+1)2^{-n/(2L_*)}$. The first term also decays exponentially at fixed $r,p,\epsilon$. The message fraction with atypical words is bounded by \eqref{Capacityeq3} plus the code's average error. These exponents are explicit and extremely small.

\chapter{Prescribed word frequencies}\label{Constrained}
Let $p\in(0,1]$ be the survival probability for independent binary deletions. For a stationary input law $\mu$ write $J(\mu)$ for mutual information per input bit. Use base-two logs. Fix $k\ge1$. A feasible law $v$ on binary $k$-words is a nonnegative vector of sum one such that at each $(k-1)$-word the incoming and outgoing masses agree. Edges of the graph go from prefix to suffix of length $k-1$ and carry their $k$-word as name. At $k=1$ there is one vertex with two loops. Ignore zero-weight edges and isolated vertices when taking the support.

\statement{Theorem} For every feasible $v$ there is a unique stationary binary law attaining

\[
 V(v)=\max_{\mu : \mu_k=v} J(\mu).
\]

It is ergodic precisely when the support graph is strongly connected. Given distinct feasible $v_0,v_1$ and $0<t<1$, put $v=(1-t)v_0+tv_1$. Then

\[
 V(v)\ge(1-t)V(v_0)+tV(v_1).
\]

Equality holds precisely when the two endpoint vectors agree after normalization on each component of the support of $v$ to which they both give positive mass. In particular the inequality is strict whenever the union of their supports is strongly connected.

Here $V(v)$ also equals the largest asymptotic rate achievable with vanishing average error when every codeword must have internal $k$-word frequencies tending uniformly to $v$. This last constraint allows deviations tending to zero. At a disconnected support the theorem allows a vanishing fraction of connecting words between components.

\section{Why a restricted alphabet of words needs a new argument}\label{Constrained1}

Prescribing a vector in the interior can be handled by pricing word frequencies and using uniqueness for finite-window rewards. At boundary points a price might have to be infinite to suppress a forbidden word. Instead impose the support first. The issue is that an unrestricted switch between two stationary inputs might cross a forbidden transition.

We use the two switching ingredients in Chapter~\ref{Inverse}, Sections~\ref{Inverse1} and~\ref{Inverse3}. For clarity, those facts are as follows. Distinct stationary input laws have different distributions of some finite survivor word, with the survivor sequence indexed starting at a retained site. This follows by inverting short stages of thinning. For an ergodic input, reading into a segment from either end, the empirical frequency of that word lies in an arbitrarily small neighborhood of its survivor probability, simultaneously for all sufficiently large trace windows, with arbitrarily high probability. Indeed count starts at retained sites in the two-sided input with its independent mask, apply the ergodic theorem to both starts and retentions and divide. Each endpoint can depend on the prescribed input length, independently of the source sample and mask.

\section{Uniqueness with forbidden words}\label{Constrained2}

Fix any strongly connected support graph $G$ containing a cycle and any real function $f$ on its edges. Maximize $J(\mu)+\mu(f)$ among stationary laws on paths in $G$, with an edge labeled by its first bit. A two-sided path and its first-bit sequence determine each other. Let the maximum be $A$.

Revealing the output split between two blocks proves subadditivity of block information by conditional independence and entropy subadditivity. Thus $J$ is the infimum of continuous normalized finite-block informations and is upper semicontinuous. It is affine since revealing a finite mixture label changes the information by at most the label entropy. The maximizers form a nonempty compact face of the stationary path laws. If it has two different members then it has two different ergodic members by the extreme point argument of Section~\ref{Inverse2}. Call them $U,V$.

Fix a vertex $o$. Any path of length $l$ can be wrapped to a loop at $o$ of a \emph{fixed} length $l+D_l$, where $0\le D_l\le D$ for a constant independent of $l$. First add fixed routes from $o$ to the initial vertex and from the terminal vertex back to $o$, costing at most $D_0'$ edges in total. Let $g$ be the gcd of positive return lengths at $o$. All sufficiently large multiples of $g$ are return lengths. Indeed choose finitely many return lengths with the same gcd, divide by $g$ and generate residues modulo the first scaled length by nonnegative combinations of the others. They generate the whole finite cyclic group since their gcd together with the modulus is one. Add copies of the first length to reach any sufficiently large number in each residue. Consequently we may round $l+D_0'$ plus a fixed sufficiently large allowance up to a multiple of $g$ and pad by a return at $o$. This length depends only on $l$.

For a large integer $n$ put $N=20n$. Choose $L_1,L_2,L_3$ independently uniform on $[4n,5n]\cap\mathbb Z$ and $L_4=N-L_1-L_2-L_3$. Independently sample paths of lengths $L_i$ from alternate laws $U,V,U,V$, beginning at a deterministic origin in independent two-sided samples. Wrap each to a loop as above and add an extra return at $o$ to the last loop so the total length $N'$ depends only on $N$. This uses the same padding argument with initial overhead at most $4D$. All added edge counts are bounded independently of $n$.

Let $X$ be the resulting input, $Y$ its trace, $Z$ the four separate traces and $K$ their lengths. Write $L$ for the input length vector before wrapping. Then

\[
 I(X;Y)\ge I(L;K)+I(X;Z\mid L)-H(K\mid Y).
\]

Indeed $I(L,X;Y)=I(X;Y)$, revealing $K$ recovers $Z$, and $K$ is a function of $Z$.

For each of the first three segments the wrapped length is a function of $L_i$ with at most $D+1$ preimages. Thus by summing binomial masses over possible lengths the largest atom of $K_i$ is at most $(D+1)/(p(n+1))$, using $\sum_{j\ge h}\binom jh p^h(1-p)^{j-h}=1/p$. The conditional entropy given $L_i$ is at most $\frac12\log n+O(1)$ by the variance bound $O(n)$ and adding independent uniform noise of width one. The first three pairs remain independent. Hence $I(L;K)\ge\frac32\log n-O(1)$.

For the separated information, condition on $L$. Each original core is recovered from the wrapped input given its prefix and suffix lengths. Its trace is recovered from the corresponding member of $Z$ given the two added pieces' survivor counts. Together these integer labels have bounded entropy. The information inequality $I(A,C;B,D)\le I(A;B)+H(C)+H(D)$ thus gives

\[
 I(X;Z\mid L)\ge\mathbb E\sum_i L_iJ(\mu^{(i)})-O(1)
\]

where $\mu^{(i)}$ are the four core laws. Here we used independence of the original cores and masks conditional on $L$ and the infimum formula for $J$. This comparison is made after separating the traces. The locations of insertions in the joined trace have not been supplied for free.

We check $H(K\mid Y)=o(\log n)$ directly. The first three wrapped counts each lie between $3.5pn$ and $5.5pn$ and the fourth exceeds $3pn$ with probability tending to one. For a cut in the remaining trace after removing prior true segments, test frequencies in every adjacent window on both sides of sizes $T$ through $\lfloor3pn\rfloor$, requiring sufficient symbols on both sides. Use disjoint neighborhoods of the two survivor word probabilities. The true cut passes with probability at least $1-\epsilon-o(1)$ for suitably large fixed $T$. In fact first test the original core endpoints using smaller neighborhoods, simultaneously from $T/2$ onward. The number of surviving symbols outside each core is bounded by a fixed constant. For each $t\ge T$ these extras change the relevant frequency from that on the corresponding core prefix or suffix by at most $O(1/t)$, including occurrences crossing the join. The constants depend on the graph and the tested word. The argument is an intersection of high-probability events, with no conditioning on wrap choices or survivor counts.

Any two passing cuts in the indicated range are less than $T$ apart since otherwise the intervening substring would pass incompatible tests. Encode each true count by a failure flag followed by either its bounded offset from the first passing cut or the count in full. Given earlier counts the appropriate suffix is available. Summing these entropy bounds and taking $n$ large and then $\epsilon$ small proves the assertion since the final count follows from the total.

Finally concatenate independent copies of the entire wrapped input with uniform phase. This is a legal stationary path because all blocks begin and end at $o$. Its per-block information is at least $I(X;Y)-\log(N'+1)$ by revealing the lengths for each whole block, losing bounded endpoint and phase costs on a long interval at fixed $N'$. Its expected reward per block is $\mathbb E\sum_i L_i\mu^{(i)}(f)+O(1)$ since only boundedly many edges are added. The resulting score times $N'$ is at least

\[
 NA+\tfrac32\log n-o(\log n)-\log(N'+1)-O(1)>N'A,
\]

a contradiction. This proves uniqueness for every finite edge price on the restricted graph.

\section{From prices to prescribed marginals}\label{Constrained3}

A feasible vector is realized by the stationary path with vertex masses equal to outgoing totals and transitions proportional to edge weights. The equal-flow condition gives invariance. Thus $V$ is well-defined, upper semicontinuous by compactness, and concave by affinity of $J$. A feasible flow decomposes into cycles by subtracting the smallest edge mass on a directed cycle repeatedly. Hence every positive edge lies within a strongly connected component.

When the support $G$ of $v$ is strongly connected, restrict to flows supported on $G$. The vector $v$ is in the relative interior because every allowed edge has positive weight. A finite concave function has a supporting affine majorant there, by finite-dimensional separation of its hypograph in the relative affine hull. Write its slope as $-f$. Every optimizer at $v$ then maximizes $J(\mu)+\mu(f)$ among all stationary path laws on $G$, so Section~\ref{Constrained2} proves uniqueness and ergodicity.

For multiple components every feasible stationary source is a mixture of sources on those components with the weights prescribed by $v$. Affinity and the preceding argument determine each conditional source uniquely. Ergodicity fails because the component is an invariant label. If equality in the asserted concavity bound holds, mixing the two endpoint optimizers gives an optimizer at $v$. Within any component receiving both endpoint weights the conditional optimizer is ergodic and hence extreme, forcing both conditional laws and their normalized marginals to coincide. Conversely if the normalized marginals agree wherever both have mass, the component formula for $V$ gives equality.

\section{Operational meaning}\label{Constrained4}

For codes whose empirical $k$-word frequencies converge uniformly to $v$, take uniform messages. Concatenate independent codewords and randomize phase. The resulting stationary laws have marginals tending to $v$ and information rates at least the block mutual information per bit minus $\log(n+1)/n$. Compactness, upper semicontinuity and Fano's inequality give the converse.

For achievability use i.i.d. blocks of length $l\ge k$ drawn from the marginal of the constrained optimizer. At fixed $l$, as the number of blocks grows, frequencies among windows entirely inside the individual length-$l$ blocks converge in probability to $v$ by the ordinary law of large numbers. Including cross-block windows and a final partial block changes these frequencies by at most $(k-1)/l+o(1)$ per word. The independent-block random coding proof in Section~\ref{Source1} gives all positive rates below $V(v)-\log(l+1)/l$, since the length-$l$ information is at least $lV(v)$. It tries all possible trace divisions, using one information-density test per division. Averaged over random codebooks, both decoding error and the fraction violating tolerance $k/l$ tend to zero. Select a codebook with their sum tending to zero and discard the exceptions. Repetitions can be removed too, since the excess multiplicity divided by the original message count is at most the error. Let $l$ grow by diagonal selection. When $V(v)=0$ a single typical word suffices.

\section{A uniform computation even at the boundary}\label{Constrained5}

The coding argument allows small frequency errors in a finite codebook. The following approximation to $V$ preserves the prescribed stationary marginal \emph{exactly}, including its zeros. It also leads to an algorithm for the optimizing law that does not require knowing which coordinates of $v$ vanish.

Use the full binary word graph including all edges. For each $n\ge k$, let $\mathcal P_n(v)$ consist of distributions $P$ on paths of $n$ edges, equivalently words of $n+k-1$ bits. Require

\begin{itemize}
\item equal distributions of the initial and terminal vertices,
\item expected edge counts equal to $nv$.
\end{itemize}

Let $P^0$ be the law of the first $n$ bits and $B_n(v)=\max_{P\in\mathcal P_n(v)} I_n(P^0)$, using the length-$n$ channel. For every feasible $v$,

\begin{equation}
 0\le B_n(v)/n-V(v)\le
 \frac{k-1+H(\operatorname{Bin}(n,p))}{n}. \label{Constrainedeq1}
\end{equation}

Indeed a stationary constrained maximizer provides a feasible path law and its information is at least $nV(v)$. Conversely, start with any feasible $P$. Concatenate paths as a stationary Markov chain at the block scale. At each step draw the next path with law $P$ conditional on starting at the current vertex, independently of the past given this vertex. The equality of endpoint laws makes their common distribution invariant. Zero-mass vertices are never needed. On choosing a uniform shift inside a block the process is stationary in input time. The overlapping bits agree at each join, so the $k$-word marginal is exactly $v$.

For consecutive full blocks label their separated traces $Z_i$. Given the starting vertex, $Z_i$ is independent of all preceding traces. Hence $I(Z_i;Z_{<i})\le k-1$. The conditional noise entropies add given the inputs. Therefore the separated information over $b$ full blocks is at least $b I_n(P^0)-(b-1)(k-1)$. Hiding their lengths costs at most $bH(\operatorname{Bin}(n,p))$. To apply this to the stationary process, condition on phase, split off the two end fragments and reveal their trace lengths too. These fragments and removing the conditioning cost only a bounded number of bits at fixed $n$ as $b$ grows. Dividing by total input length proves \eqref{Constrainedeq1}. This reasoning also covers the case of several closed components.

\headword{Effective evaluation.} All linear constraints on $(v,P)$ have rational coefficients. For fixed $n,k$ there is a computable constant $L$ such that any $P\in\mathcal P_n(v)$ can be moved into $\mathcal P_n(w)$ with $\ell^1$ cost at most $L\|v-w\|_1$ for any feasible $w$. To see this, minimize $\|P-Q\|_1$ over $Q\in\mathcal P_n(w)$ using linear inequalities for absolute values. Project out $Q$ and auxiliary variables in the epigraph by rational elimination, retaining $(P,w,t)$ with distance at most $t$. On the feasible domain the resulting inequalities either concern the domain alone or give lower bounds for $t$, since $t$ can be increased arbitrarily. Thus the distance is the maximum of finitely many rational affine functions there. Take $L$ to be the largest absolute coefficient on a coordinate of $w$ and use distance zero at $(P,v)$.

The finite information objective is effectively uniformly continuous in $P,p$. For instance couple inputs with mismatch equal to total variation and couple masks by common uniforms, giving joint mismatch at most $\|P-Q\|_1/2+n|p-p'|$. For any marginal on $d$ outcomes an upper bound $\eta\le 1/2$ on mismatch implies an entropy change of at most $h_2(\eta)+\eta\log d$ by revealing the mismatch indicator. Apply this to the input, trace and joint entropies. For rational $v$ enumerate the rational vertices of the fiber and approximate all their convex combinations by a finite mesh. Use rational enclosures for logarithms with the continuous convention at zero. For arbitrary real feasible $v$ first approximate it by a feasible rational vector using the same vertex method on the flow polytope, using strict tolerance and sufficiently accurate input intervals. The bound $L$ controls the error in both directions. This proves uniform computability of $B_n(v)/n$ and hence, by \eqref{Constrainedeq1}, of $V(v)$, jointly with $p$.

\headword{Recovery of the actual optimizer.} Fix a word length $r$ and tolerance $\epsilon>0$. At each successive $m\ge\max(k,r)$ consider all distributions $R$ on $m$ bits with equal prefix and suffix marginals of length $m-1$. Require $R_k=v$ and
\[
 I_j(R_j)/j\ge V(v),\qquad 1\le j\le m,
\]
where subscripts denote first-word marginals. These nested finite tests retain the true optimizer. Relax each equality and inequality by a tolerance tending to zero and enclose the retained marginals by finite meshes. Concretely, take a simplex net fine enough that all tested coordinates, the desired $r$-word probabilities and normalized information functions vary by at most $1/m$ inside a mesh cell. Include the balance tests in this requirement. Compute tested quantities and right sides to error at most $1/m$ each, accept a grid center if no test is violated by more than $4/m$ on those rational values, and enlarge its reported word probabilities by $1/m$. The union covers the true answer.

Stop when all resulting coordinate ranges have width below $\epsilon$. If this were impossible, a subsequence of pairs of accepted centers would have $r$-word probabilities separated by a fixed positive amount. Pass to diagonal limits of all fixed-length marginals. For balance here use total variation or $\ell^1$ distance of the two $(m-1)$-marginals as a single test, so approximation errors remain small under projection. The two limits then define stationary laws, both with the prescribed $v$ and rate at least $V(v)$. This contradicts uniqueness from Section~\ref{Constrained3}. Thus recovery terminates also at disconnected support. The proof gives no practical bound on running time.

The same compactness argument gives continuity of every optimizing word probability on the entire feasible polytope, jointly with $p>0$. The identity of the support need never be determined by an exact comparison of real numbers.

\section{What happens when the support changes}

The continuity conclusion can be illustrated by a two-letter example. For $0<t<1/2$ assign edge masses $v(00)=v(11)=1/2-t$ and $v(01)=v(10)=t$. At each such $t$ the unique constrained optimizer is ergodic. Its one-site law is fair and the probability of a transition at one step is $2t$. The chance of seeing any transition in a fixed $j$-word is at most $2(j-1)t$, by the union bound. Thus, as $t\downarrow0$, the laws converge on every fixed window to the half mixture of the two constant sequences. At zero the optimizer is no longer ergodic, even though all word probabilities are continuous through the transition.

The rate of every stationary input with those edges is at most $h_2(2t)$. Indeed its entropy rate is bounded by $H(X_1\mid X_0)$, and the row probabilities of a transition, given either bit, are both $2t$. At the limit one can realize the two-word target by transmitting a long constant zero block followed by a long constant one block of almost equal size. If instead one imposed exact absence of all transitions at every finite length, no single word could even approximate both positive diagonal frequencies. This explains the role of vanishing tolerance in the coding theorem.

More generally the algorithm for $V$ relies only on the geometry of the full feasible flow polytope. In this example it cannot require a test distinguishing $t=0$ from arbitrary positive computable $t$. It estimates each coordinate of the optimizer to specified error without deciding whether the transition probability vanishes.

\chapter{Rare blocks and relative entropy}\label{RareBlocks}
Fix survival probability $0<p<1$. Each input bit survives independently. The output consists of the survivors in order. All logarithms use base two, $e$ denotes the base of natural logarithms, and entropies are in bits. Let $W_n$ be this channel on $n$ bits, $I_n(P)$ its mutual information for input distribution $P$, and

\[
 A_n=\max_P I_n(P),\qquad h_n=H(\operatorname{Bin}(n,p)),\qquad
 J(\nu)=\lim_n I_n(\nu_n)/n.
\]

Here $\nu_n$ is the $n$-bit marginal of a stationary two-sided source. Write $C$ for the operational average-error capacity per input bit. The following identities will be used
\[
 J(\nu)=\inf_n I_n(\nu_n)/n,\qquad nC\le A_n\le nC+h_n.
\]
These comparisons follow from Section~\ref{Source1}.

Take a stationary law $\mu$ with $J(\mu)=C$. Such a law exists by compactness, upper semicontinuity and randomizing the phase of independent blocks. We distinguish facts valid for \emph{any} maximizing law from those that use uniqueness.

\section{Conditioning on rare words costs at most their surprise, up to logarithms}\label{RareBlocks1}

\statement{Theorem} Select an input block $x$ of length $n$ with probability $b(x)\in[0,1]$. Put $\alpha=\mathbb E_{\mu_n} b>0$ and $P(x)=\mu_n(x)b(x)/\alpha$. Then

\begin{equation}
 A_n-I_n(P)\le h_n+\log(e(n+1)/\alpha). \label{RareBlockseq1}
\end{equation}

In particular, writing $B_n=h_n+\log(e(n+1))$, every set $E$ of positive $\mu_n$ probability satisfies

\[
 \mu_n(E)\le 2^{B_n+\sup_{P : P(E)=1}I_n(P)-A_n}.
\]

Choosing just one word gives
\[
 \max_x\mu_n(x)\le e(n+1)2^{h_n-nC}\le e(n+1)^2\,2^{-nC}.
\]

Thus min-entropy per bit has lower limit at least $C$. In particular monochromatic runs have an exponential tail. This does not use uniqueness. The prefactor is polynomial even though the synchronization information extends across arbitrarily many blocks.

\headword{Proof.} Draw $X$ of length $mn$ from $\mu$ and divide into $m$ blocks. Perform the selection at each block using independent auxiliary coins, conditionally on $X$. Replace every selected block by a fresh independent sample from a maximizing law for $A_n$. Call the resulting input $X'$. Use the same independent mask for $X$ and $X'$ and denote the traces by $Y,Y'$.

Let $S$ be the number of selected blocks. In order of appearance record in $D$ the $S$ selected trace lengths and the $S+1$ lengths of the intervening strings of unselected output, including both ends. Empty gaps and zero selected lengths are recorded. Include $S$ itself. In particular $D$ does \emph{not} specify which input blocks were selected. Write $V$ for the separated unselected strings, identical in both experiments. Let $Z,Z'$ be the respective lists of selected traces. Given $D$, these lists and $V$ can be read off from the relevant joined trace.

Let $F$ contain $X$, the selection indicators and the fresh replacement words, all chosen before the mask. The two channel laws conditional on $F$ depend only on their respective inputs. Thus $I(F;Y)=I_{mn}(X)$ and $I(F;Y')=I_{mn}(X')$, where writing a random word as argument denotes use of its law. By the chain rule,

\begin{equation}
 I_{mn}(X')-I_{mn}(X)
 \ge I(F;Z'\mid D,V)-I(F;Z\mid D,V)-H(D).
 \label{RareBlockseq2}
\end{equation}

Indeed the information in $(D,V)$ cancels. We pay for revealing $D$ in the new experiment, and upper-bound the old information by giving $D$ away for free.

Write $W_{n,k}$ for uniform sampling of $k$ positions without replacement in order. For the new experiment, conditional on $D,V$ the selected traces are independent with respective laws obtained by passing fresh maximizing words through $W_{n,k}$ at the listed lengths $k$. Indeed the fresh inputs are independent of the selection and the mask. Conditional on the selected input indices and listed lengths, the within-block masks are independent uniform subsets even after observing the unselected pieces. This product law for the fresh traces depends only on the listed lengths, so mixing over the hidden indices preserves it. The same factorization of conditional noise holds given $F,D,V$. Averaging over lengths gives

\[
 I(F;Z'\mid D,V)=m\alpha A_n,
\]

because the count is independent of the input at any selected block.

For the old experiment we need an upper bound. For every listed length $k$ use as reference the law $P W_{n,k}$, and take their product given $D$. For each $D,V$, the expected divergence of the actual conditional rows given $F,D,V$ to that reference dominates the conditional mutual information. The excess is the divergence of the conditional mixture to the reference. Given $F,D,V$ the rows are a product since $F$ specifies the selected indices and inputs. Divergence to the reference therefore adds. Averaging this sum over the original input indices gives

\[
 I(F;Z\mid D,V)\le
 m\alpha\sum_{k=0}^n\Pr(\operatorname{Bin}(n,p)=k) I(P,W_{n,k})
 =m\alpha I_n(P).
\]

Every selected input at a fixed index has law $P$ conditional on its own selection, by stationarity. Its count is binomial independently of those inputs and selections. We never assume independence between different old selected inputs.

For the entropy cost, $\mathbb E S=m\alpha$. Given $S=s$, the selected lengths cost $s h_n$ bits. The gaps form a nonnegative vector of length $s+1$ with sum at most $mn$, so there are at most $\binom{mn+s+1}{s+1}$ possibilities. Using the binomial coefficient bound and concavity of $u\log(e(1+mn/u))$ for $u>0$ gives

\[
 H(D)\le \log(m+1)+m\alpha h_n+
 (m\alpha+1)\log\left(e\left(1+\frac{mn}{m\alpha+1}\right)\right).
\]

On the other hand $I_{mn}(X')\le mnC+h_{mn}$ and $I_{mn}(X)\ge mnC$. Insert the estimates in \eqref{RareBlockseq2}, divide by $m\alpha$ and send $m$ to infinity at fixed $n,\alpha$. Use $1+n/\alpha\le(n+1)/\alpha$ to obtain \eqref{RareBlockseq1}. The same proof works for randomized selectors. In particular
\[
 A_n-I_n(P)\le B_n+\log\left(\max_{x:P(x)>0}\frac{P(x)}{\mu_n(x)}\right)
\]
for any law supported on the support of $\mu_n$, by scaling its likelihood ratio into $[0,1]$. The logarithm here is of the maximum ratio.

\section{An upper bound for deviations of the input}\label{RareBlocks2}

Use the empirical process $\widehat\nu_x$ of a word $x$, that is, the uniform measure on the shifts of its periodic continuation. Give stationary binary laws the topology of convergence of finite marginals.

\statement{Theorem} For every closed set $K$ of stationary laws,
\begin{equation}
 \limsup_{n\to\infty} \frac1n\log\Pr_{\mu_n}(\widehat\nu_X\in K)
 \le \sup_{\nu\in K}J(\nu)-C. \label{RareBlockseq3}
\end{equation}
We use $-\infty$ for the empty case. This is an upper bound only. No matching lower bound for open sets is asserted.

Fix $\delta>0$. For each $\nu$ in the nonempty compact set $K$ choose $k$ with $I_k(\nu_k)/k<J(\nu)+\delta$. By uniform continuity on the finite simplex, a sufficiently small open ball about $\nu_k$ in total variation, expanded to twice its radius, has normalized information below $J(\nu)+2\delta$. Take a finite subcover by the original balls pulled back to stationary laws.

For one ball consider any law $P$ supported on words whose periodic empirical marginal falls in that ball. The average $\bar P$ of all internal $k$-block marginals lies within the doubled radius for all sufficiently large $n$, since averaging preserves the ball and wraparound windows have fraction $(k-1)/n$. For each of the $k$ starting offsets, split into full $k$-blocks with two fragments. Information is subadditive under this split. Summing over offsets counts each full internal start exactly once. Concavity of $I_k$ gives

\[
 I_n(P)\le (n-k+1)I_k(\bar P)/k+2k.
\]

Apply \eqref{RareBlockseq1} to each ball, use $A_n\ge nC$ and sum the finitely many bounds. Take the upper limit and then $\delta\downarrow0$. This proves \eqref{RareBlockseq3}.

\headword{Where uniqueness matters.} If the maximizing law is unique, upper semicontinuity and compactness make the right side strictly negative on every closed set excluding it. Thus every fixed finite list of word frequencies concentrates exponentially under the maximizing source itself, without any assumption on mixing. The same is true for ordinary internal frequencies since the wraparound error tends to zero. Conversely, if two different stationary maximizers existed, their half mixture would maximize by affinity. It could not have this concentration about its own frequencies, since the mean of a separating frequency under one component stays different. The proof in Chapter~\ref{Uniform} supplies the needed uniqueness.

More explicitly take a length $r$, a tolerance $\epsilon\in(0,1)$ and $L_*$ from that proof at zero reward and tolerance $\epsilon/2$. For $n\ge r$ and $(r-1)/n\le\epsilon/2$ the probability under $\mu_n$ that \emph{some} internal $r$-word frequency differs from its stationary value by at least $\epsilon$ is at most

\[
 2^{r+1+B_n+h_n-n/L_*}.
\]

Indeed split by the word and sign. For any law supported in one class, the uniformly phased concatenation of independent $n$-blocks has the corresponding discrepancy at least $\epsilon/2$. Its rate is therefore below $C-1/L_*$, while at least $(I_n(P)-h_n)/n$ by revealing lengths. Apply \eqref{RareBlockseq1} and sum. The resulting explicit constants are enormous. This conclusion concerns the source itself, whereas a bound on atypical messages decoded correctly concerns a code and a decoder.

\section{Relative entropy controls the deficit}\label{RareBlocks3}

For any input law $P$ on $n$ bits,

\begin{equation}
 A_n-I_n(P)\le D(P\Vert\mu_n)+B_n+2+\log(e(n+2)).
 \label{RareBlockseq4}
\end{equation}

The case $D(P\Vert\mu_n)\ge n-1$ is automatic. Otherwise put $Z=\log(P(X)/\mu_n(X))$ under $P$ and partition by the integer $T=\lceil\max(Z,0)\rceil$. If $w_j=\Pr(T=j)>0$, the conditional law has likelihood ratio to $\mu_n$ at most $2^j/w_j$. By \eqref{RareBlockseq1} and concavity of mutual information the gap in \eqref{RareBlockseq4} is at most $B_n+\mathbb ET+H(T)$. The negative part of $Z$ has expectation at most $1/(e\ln2)$ by maximizing $u\log(1/u)$ against $\mu_n$. Therefore $\mathbb ET\le D(P\Vert\mu_n)+2$. Comparison with the geometric distribution of the same mean gives $H(T)\le\log(e(1+\mathbb ET))$. In the remaining case $\mathbb ET\le n+1$, as needed.

Consequently every stationary binary law $\nu$ satisfies
\[
 \liminf_n \frac1n D(\nu_n\Vert\mu_n)\ge C-J(\nu).
\]
By uniqueness the lower bound is strictly positive for every other stationary law. In particular agreement in relative entropy rate with the optimum forces equality of stationary input laws.

\section{Information density for the maximizing source}\label{RareBlocks4}

Let $Q=\mu_n W_n$, $W_x=W_n(\cdot\mid x)$ and $d_x=D(W_x\Vert Q)$ on the support of $\mu_n$. For $s>0$,

\[
 \Pr_{\mu_n}(|d_X-nC|>B_n+s)\le 2^{1-s}.
\]

Indeed condition $\mu_n$ on a tail event of probability $\alpha>0$, obtaining $P$. Then $\mathbb E_P d_X= I_n(P)+D(PW_n\Vert Q)$. For the lower tail use \eqref{RareBlockseq1}. For the upper tail use $I_n(P)\le nC+h_n$ and $D(PW_n\Vert Q)\le\log(1/\alpha)$ since $Q\ge\alpha PW_n$.

This bound also gives \emph{exponential information stability} for the true maximizing input, without any regularity assumption on the probabilities of very unlikely output words. Draw $X\sim\mu_n$, $Y\sim W_X$. Put $i=\log(W_X(Y)/Q(Y))$. For $\lambda\ge1$, $a=n\log((1+2^{-\lambda})(1+2^{1-\lambda}))$ and $s,t>0$,

\begin{equation}
 \Pr(|i-nC|>B_n+2a+3s+t)
 \le 5\,2^{-s}+2\exp(-t^2/(2n\lambda^2)).
 \label{RareBlockseq5}
\end{equation}

Use the edit envelope $R^+(y)=\max_z R(z)2^{-\lambda\ell(y,z)}$ where $\ell$ counts single insertions and deletions on strings of length at most $n$. As shown in Section~\ref{Capacity4}, $R^+\ge R$, its total mass is at most $2^a$, and its log changes by at most $\lambda$ per edit. Indeed summing over $i$ deletes and $j$ insertions from a fixed $z$ gives at most $\binom ni\binom nj 2^j$ possibilities before weighting.

Let $U=\log(W_X^+(Y)/W_X(Y))$ and $V=\log(Q^+(Y)/Q(Y))$. Both are nonnegative, with $\mathbb E[2^U\mid X]\le2^a$ and $\mathbb E2^V\le2^a$. Except on a set of probability at most $3\cdot2^{-s}$, the quantities $U,V,\mathbb E[V\mid X]$ are all at most $a+s$, by Markov and conditional Jensen. Also $\mathbb E[U\mid X]\le a$. Thus $i$ differs from the smoothed score $i+U-V$ by at most $a+s$, and $d_X$ differs from the conditional mean of the smoothed score by at most $a+s$, off that exceptional set. For fixed $X$, changing one survival bit changes the smoothed score by at most $2\lambda$. Independent bounded differences around its conditional mean and the preceding two tails give \eqref{RareBlockseq5}.

For any fixed $\delta>0$ choose $\lambda$ constant with $2a/n<\delta/4$ and take $s=n\delta/16$, $t=n\delta/4$. Then $\Pr(|i/n-C|>\delta)$ decays exponentially. At fixed confidence, $\lambda=\log(2n)$ gives a window of order $\sqrt n\log(2n)$ bits. In particular one can draw the random codewords directly from the \emph{same stationary law} at every length. For rate below $C$, test whether $i$ exceeds a threshold strictly between the log code size and $nC$, separated linearly from both. A false independent codeword has mean likelihood ratio one for each received string in the support of $Q$. A union bound and \eqref{RareBlockseq5} give exponentially small expected error. The coding conclusion here needs no uniqueness, whereas identifying this as the unique stationary maximizing source does.

No independence of source blocks, finite memory of the input, or mixing rate for the maximizing source has been assumed.

\section{A robustness estimate for suboptimal sources}\label{RareBlocks5}

There is also a version for any stationary source $\rho$ of deficit $\delta=C-J(\rho)$. If a set of $n$-words $E$ has $\alpha=\rho_n(E)>0$, put $G=A_n-\sup_{P : P(E)=1} I_n(P)$. Then

\[
 \alpha\big(G-B_n-\log(1/\alpha)\big)\le n\delta.
\]

Indeed in Section~\ref{RareBlocks1} replace $\mu$ by $\rho$. The only altered bound in the comparison is $I_{mn}(X)\ge mn(C-\delta)$. After division by $m$ this costs $n\delta$. Thus for every $t>0$,

\[
 \rho_n(E)\le 2^{B_n+t-G} + n\delta/t.
\]

Either the mass is at most the first summand, or the parenthesis in the preceding inequality exceeds $t$. If $G\ge n\gamma$ for a fixed $\gamma>0$, take $t=n\gamma/2$. This gives exponential suppression plus an error linear in the deficit.

For example fix a word $w$ of length $r$ and any $\epsilon>0$. Let $E_n$ denote the upper deviation of its internal frequency from the maximizing probability by at least $\epsilon$. If the family is nonempty at arbitrarily large lengths then $G_n/n$ has positive lower limit along those lengths. Indeed any law on $E_n$ has the same signed deviation in expectation. Uniform-phase concatenation preserves at least half of it for large $n$. The resulting stationary laws lie in a compact set excluding the unique maximizer, so their rates stay below $C$ by a fixed positive amount. Revealing the block lengths loses only $h_n/n$ in rate. This proves the claim, and the same proof applies to the lower deviation. In particular \emph{any sequence} of stationary inputs with $\delta_n\to0$ has empirical frequencies in a single length-$n$ sample converging in probability to the optimizing probabilities.

The linear dependence on the deficit cannot in general be replaced by $o(\delta)$ in a bound uniform over stationary laws together with an exponentially decaying error. Mix the maximizing source with the all-zero source at weight $\theta$. The deficit is exactly $\theta C$ by affinity. By bit symmetry and uniqueness, the optimal one-density is $1/2$. The lower deviation by $1/4$ has probability at least $\theta$ at every length. This example concerns arbitrary stationary laws, including nonergodic mixtures.

\section{A version with local rewards}\label{RareBlocks6}

The same argument strengthens the empirical estimate used for survivor prediction in Chapter~\ref{Prediction}. Fix a bounded reward $f$ on $s$ successive bits and put $b=(s-1)\|f\|_\infty$. For $n\ge s$ let $S_n f$ sum the $n-s+1$ internal rewards. Write

\[
 F_n(P)=I_n(P)+\mathbb E_P S_n f,\qquad
 A^f_n=\max_P F_n(P),\qquad A=\max_\nu[J(\nu)+\nu(f)].
\]

For every stationary $\rho$ with deficit $\delta=A-J(\rho)-\rho(f)$ and every selector as in Section~\ref{RareBlocks1} applied to $\rho_n$,

\begin{equation}
 \alpha\big(A_n^f-F_n(P)-B_n-4b-\log(1/\alpha)\big)\le n\delta. \label{RareBlockseq6}
\end{equation}

Indeed for every $j\ge s$, $F_j(\rho_j)\ge j(A-\delta)-b$ by stationarity and subadditivity. In the other direction the uniformly phased independent concatenation from any law $Q$ gives score at least $(F_j(Q)-h_j-b)/j$. Thus $A_j^f\le jA+h_j+b$. Use the replacement proof with fresh words maximizing $F_n$. The expected change of the rewards internal to selected blocks is exactly the expected number selected times the difference of the two internal reward means. A window crossing a block seam can change only at a seam incident to a selected block, since $n\ge s$. At most $2(s-1)$ such windows per selection change by at most $2\|f\|_\infty$ each. The price is at most $4bm\alpha$ in expectation. Comparing the two $mn$-word scores and taking the same limit proves \eqref{RareBlockseq6}.

Take $L_*$ as in Section~\ref{RareBlocks2}, now computed for $f$, and let $\mu^*$ be the unique rewarded optimizer. For each signed deviation class of one $r$-word and $(r-1)/n\le\epsilon/2$, any law $P$ on the class has
\[
 F_n(P)\le n(A-1/L_*)+h_n+b
\]
by phase randomization and the estimate in Chapter~\ref{Uniform}. The optimizer gives $A_n^f\ge nA-b$. Using \eqref{RareBlockseq6} and the split in Section~\ref{RareBlocks5} with $t=n/(2L_*)$, the probability under $\rho_n$ of \emph{any} internal $r$-word deviation at least $\epsilon$ from $\mu^*$ is therefore bounded by
\[
 2^{r+1}\left(2^{B_n+h_n+6b-n/(2L_*)}+2L_*\delta\right),
 \qquad n\ge\max(r,s).
\]
This yields exponential concentration at the optimizer for every fixed local reward, without requiring a mixing assumption on the input.

\chapter{Prediction at a distant survivor}\label{Prediction}
Assume independent binary deletions with survival probability $0<p<1$. Let $J$ be mutual information per input bit on stationary two-sided inputs. Fix a bounded reward $f$ on $s$ successive bits, with $B=(s-1)\|f\|_\infty$. Write $A=\max_\nu[J(\nu)+\nu(f)]$ and $\mu^*$ for the maximizing law. In particular $f=0$ is the ordinary channel. Sections~\ref{Prediction1}--\ref{Prediction5} use the finite-scale uniqueness estimate in Chapter~\ref{Uniform}. We restate the estimate in Section~\ref{Prediction1}. Section~\ref{Prediction6} proves a separate prediction bound from optimality alone.

Suppose a predictor knows the \emph{entire} input, including all its future symbols, along with all retention decisions up to and including time zero. Site zero is retained. Can the predictor tell what word will appear at the $n$th subsequent survivor? For a fixed word length the answer becomes independent of this information in mean total variation, with an explicit convergence bound. The bound extends to near-maximizers without assuming that they are ergodic. It also allows a different retention probability $q$ at prediction time.

Qualitative mixing of an ergodic scenery read along an aperiodic random walk is classical. See Meilijson's 1974 result as summarized in Aaronson \cite[Section~\ref{Prediction1}, reference 23]{Aaronson}. The quantitative issue here is uniform control by the channel parameters and the information deficit. No effective mixing assumption is made on the input.

\section{A usable stability parameter}\label{Prediction1}

Let $m\ge1$ and $0<e<1$. We use a number $D(m,e)$ such that for every stationary binary law $\rho$,

\[
 A-J(\rho)-\rho(f)\le1/D(m,e)
 \quad\Longrightarrow\quad
 \max_{v\in\{0,1\}^m}|\rho([v])-\mu^*([v])|<e.
\]

The finite-scale theorem permits the following choice. Logs are binary.

\[
 \begin{aligned}
 b&=\lceil8/p\rceil,\quad K=\lceil2+2^b\log((2/p)^{m-1}/e)\rceil,\quad a=p2^{-K}/8,\\
 u&=2^{16}\lceil1+m+K+s+\|f\|_\infty+B+1/a\rceil,\quad v=\lceil2^{24}a^{-3}\rceil,\\
 D(m,e)&=2^{4u\,128^v}.
 \end{aligned}
\]

One can use certified lower bounds on $p,e$ and upper bounds on the reward size to avoid exact equality testing. The formula is far too large for practical estimates.

\section{Conditioning on frequencies}\label{Prediction2}

Let the stationary input $X$ have law $\mu$ with $A-J(\mu)-\mu(f)\le\delta$. For $h\ge1$ put $l=h+m-1\ge s$. Write $U$ for the empirical probability vector of the $h$ overlapping $m$-words in $X_1^l$. Define

\[
 E(h,m,e,\delta)=
 2^{m-1}e+\frac{m-1}{l}+
 D(m,e)\left(\delta+\frac{2^m\log(h+1)+\log(l+1)+2B}{l}\right).
\]

Then

\begin{equation}
 \mathbb E\|U-\mu^*_m\|_{\rm TV}\le E(h,m,e,\delta).
 \label{Predictioneq1}
\end{equation}

Here subscripts denote word marginals, and total variation is half the sum of absolute differences. The probability that the total variation exceeds the sum of the first two terms is at most the last term.

Indeed $H(U)\le2^m\log(h+1)$ by encoding the counts. For each positive-probability value $w$ of $U$, independently concatenate blocks distributed as $X_1^l$ given $U=w$ and choose the phase uniformly. Write $\rho_w$ for the resulting stationary law. Its $m$-marginal is within $(m-1)/l$ of $w$, since only starts crossing a seam are missing. Let $Y$ denote the trace from the original input block under retention $p$. The conditional block experiment has exactly the ordinary channel because selection uses the input alone.

Given phase, revealing the trace lengths of separate blocks costs at most $\log(l+1)$ per block. The two partial end blocks and the phase have a bounded total cost at fixed $l$ as interval length increases. Consequently

\[
 l\mathbb E J(\rho_U)\ge I(X_1^l;Y\mid U)-\log(l+1)
 \ge l J(\mu)-H(U)-\log(l+1).
\]

The second inequality follows by the chain rule and subadditivity of finite block information at a stationary law. The expected internal reward is $(l-s+1)\mu(f)$, and at most $s-1$ other reward windows occur per block. Hence $l\mathbb E\rho_U(f)\ge l\mu(f)-2B$. Apply Markov's inequality to the nonnegative deficit of $\rho_U$ at threshold $1/D(m,e)$. Outside that exceptional event the stability parameter bounds the total variation of the $m$-marginals by $2^{m-1}e$. This proves the assertions. For the exact optimizer, the probability of exceeding any fixed positive tolerance in empirical word frequencies is thus $O(\log(h+1)/h)$ with effective constants. A sharper exponential bound for these frequencies follows from Section~\ref{RareBlocks6}.

\section{Hiding a random location}\label{Prediction3}

For a probability vector $\pi$ on the integers write $\Delta(\pi)$ for its total variation distance to its translate by one. Let $R$ be independent of $X$ with law $\pi$. Given the entire input but not $R$, the conditional law of $X_R^{R+m-1}$ satisfies

\begin{equation}
 \mathbb E\left\|\mathcal L(X_R^{R+m-1}\mid X)-\mu^*_m\right\|_{\rm TV}
 \le E(h,m,e,\delta)+\tfrac12(h-1)\Delta(\pi).
 \label{Predictioneq2}
\end{equation}

To prove this, add an independent uniform integer in $\{0,\ldots,h-1\}$ to $R$. Telescoping translations and averaging show that the location law changes by at most the last term. Conditional on $X$, the word is a deterministic map of location, so the change cannot increase. The modified conditional word law averages empirical distributions of the kind in Section~\ref{Prediction2}. Convexity and stationarity give \eqref{Predictioneq2}.

\section{Prediction at a survivor}\label{Prediction4}

Use independent retention with probability $0<q<1$, conditioning on retention at zero. Index the output $Y_j$ by survivor number so $Y_0=X_0$. Write $T_q\mu^*$ for this stationary output law at the optimizing input. Let $\mathcal I$ contain the whole input and the retention variables at nonpositive sites, with no extra information. For $k\ge1$ and $n\ge1$ put

\[
 \beta_{n,k}=\mathbb E\left\|
 \mathcal L(Y_n^{n+k-1}\mid\mathcal I)-(T_q\mu^*)_k\right\|_{\rm TV}.
\]

Then for any $m\ge k$,

\begin{equation}
 \boxed{\displaystyle
 \beta_{n,k}\le E(h,m,e,\delta)
 +\frac{h-1}{2}\sqrt{\frac{\pi}{8n(1-q)}}
 +\Pr\{\operatorname{Bin}(m-1,q)<k-1\}.}
 \label{Predictioneq3}
\end{equation}

The location $R$ of survivor $n$ is a sum of $n$ independent geometric gaps. Its negative binomial mass $\pi_n(j)=\binom{j-1}{n-1}q^n(1-q)^{j-n}$ for $j\ge n$ is unimodal by the consecutive ratio. Hence $\Delta(\pi_n)=\max_j\pi_n(j)$ by summing the increases. The characteristic function of a gap has modulus squared

\[
 \frac{q^2}{q^2+2(1-q)(1-\cos t)}
 \le \exp[-2(1-q)(1-\cos t)].
\]

Indeed put $d=1-q$. Concavity of $\ln(1+2du/q^2)$ on $0\le u\le2$ gives a lower bound using the chord with endpoint value $2\ln((1+d)/(1-d))\ge4d$ at $u=2$. The latter follows by differentiation. Fourier inversion, $1-\cos t\ge2t^2/\pi^2$ on $[-\pi,\pi]$ and the Gaussian integral give

\[
 \max_j\pi_n(j)\le\frac1{2\pi}\int_{-\pi}^{\pi}
 \exp[-n(1-q)(1-\cos t)]\,dt
 \le \sqrt{\frac{\pi}{8n(1-q)}} .
\]

Now apply \eqref{Predictioneq2} and use fresh independent gaps after survivor $n$. If at least $k-1$ further survivors lie within the next $m-1$ input sites, the desired word depends only on that $m$-block and the fresh randomness. Otherwise pay the failure probability once. Formally one may maximally couple the two $m$-block laws conditional on the information, extend each block according to its associated input law, and use common gaps. This proves \eqref{Predictioneq3}. The argument is unchanged for a backward block ending at survivor $-n$, given all input and nonnegative retention variables, by using leftward windows in \eqref{Predictioneq2}. Word frequencies may be recorded chronologically throughout.

Given $k$ and a desired tolerance, first take $m$ large to control the binomial term. Then take $e$ small to control $2^{m-1}e$, then $h$ large to control the terms with denominator $l$, and finally $n$ large and $\delta$ small. Each step can use conservative rational bounds. Thus convergence is uniform over sufficiently near-optimal sources at a prescribed tolerance. It is also uniform over $p$ bounded away from zero, $q$ bounded away from zero and one, and rewards of bounded size and window length.

\section{Tails and the distinction between input and output}\label{Prediction5}

For $\mu=\mu^*$, \eqref{Predictioneq3} bounds the total variation distance from independence between a distant $k$-word and the entire observed past. It even allows the predictor the complete scenery $X$. To check the assertion for the past alone, take conditional expectations and use convexity. For any finite list of fixed word lengths, conditioning on preceding words and telescoping the joint law gives the sum of the corresponding bounds as an error for replacing the separated words by independent ones.

In particular every event in the remote past of the stationary output is independent of every finite cylinder. Indeed put the end of the observed past arbitrarily far before the cylinder and use stationarity in survivor index. A monotone class argument gives independence of the whole process and hence probability zero or one. The backward estimate gives the same conclusion for the remote future. Thus the output has trivial one-sided tails and mixes to all orders. The extra information in \eqref{Predictioneq3} is rooted at survivor zero. It would be invalid to shift the rooting and retain knowledge of both roots' absolute input locations.

This does not give ordinary mixing of the input at deterministic times. Even an ergodic random-phase alternating binary input, with a nontrivial eigenvalue $-1$, has a mixing survivor process. Its parity correlation after $n$ gaps is $(-q/(2-q))^n$. This example is not asserted to maximize information. It illustrates the importance of the hidden timing randomness in the argument. No claim of Bernoulli isomorphism or of mixing uniformly over lengths of both compared blocks is needed.

\section{A logarithmic bound on entropy above the asymptotic rate}\label{Prediction6}

There is a more moderate bound at the actual channel parameter $q=p$. It needs optimality but neither uniqueness nor the very large parameter $D$. For $Y$ from $\mu^*$ put $h_Y=\lim_k H(Y_1^k)/k$. Then for $k\ge1$ and $n=\lceil 2k/p\rceil\ge s$,

\begin{equation}
 0\le H(Y_1^k)-kh_Y
 \le \tfrac12\log(2\pi \mathrm e(2k+13/12))+2B+\log 3+2.
 \label{Predictioneq4}
\end{equation}

Hence for the unpenalized optimizer, the output entropy per survivor is determined by a finite marginal up to error $O(\log(k+1)/k)$. If $n<s$ take $n=s$ and replace $2k+13/12$ in \eqref{Predictioneq4} by $np+1/12$. Here $\mathrm e$ is the base of natural logarithms. For zero reward the bound is uniform in $p$ even as survival tends to zero.

For the proof, use an unconditioned mask initially. Let $A_m$ be the trace from input sites $-m+1,\ldots,0$ and $B_n$ the trace from sites $1,\ldots,n$. Put $I_j=I(X_1^j;W_j(X_1^j))$, where $W_j$ is ordinary deletion, and $e_j=I_j-jJ(\mu^*)$. Subadditivity gives $e_j\ge0$. Uniform-phase concatenation of the $j$-word law of $\mu^*$, as in Section~\ref{Prediction2} without conditioning, yields

\[
 0\le e_j\le H(\operatorname{Bin}(j,p))+2B\le \tfrac12\log(2\pi \mathrm e(jp+1/12))+2B,\qquad j\ge s.
\]

The resulting stationary law cannot have a larger rewarded value. Here we charge the entropy of each trace length instead of its maximum encoding cost. Adding independent uniform noise of width one to this integer length preserves entropy as differential entropy, so the Gaussian entropy bound applies at variance at most $jp+1/12$. For the chosen $n$ we have $np<2k+1$ unless we increased $n$ to $s$. The separated traces are independent given the input, and their concatenation gives the ordinary trace. Thus

\[
 I(A_m;B_n)\le I_m+I_n-I_{m+n}=e_m+e_n-e_{m+n}.
\]

For fixed $n$ there are arbitrarily large $m$ with $e_m-e_{m+n}\le\eta$ for any $\eta>0$. Otherwise iteration along an arithmetic progression would force the nonnegative sequence below zero.

Force retention at site zero, without resampling any other randomness. Let $A_m^+$ be the new left trace. Its joint law with $B_n$ is the desired conditional law given survival at zero by independence, and $B_n$ is unchanged. The new left trace equals $A_m$ or appends a zero or one to it. Consequently $H(A_m^+\mid A_m)\le\log 3$, and

\[
 I(A_m^+;B_n)\le I(A_m;B_n)+\log 3\le e_n+\eta+\log 3
\]

along the chosen subsequence. For fixed $b$ the last $b$ symbols of $A_m^+$ converge almost surely to $Y_{1-b}^0$, using padding when necessary. Data processing and finite-alphabet continuity, followed by $\eta\downarrow0$, give $I(Y_{1-b}^0;B_n)\le e_n+\log 3$.

The remaining unknown entropy of $Y_1^k$ given $B_n$ is at most $k\Pr(\operatorname{Bin}(n,p)<k)$. In fact the length of $B_n$ is known and it supplies the whole prefix whenever long enough. The binomial probability is bounded by $np(1-p)/(np-k)^2\le 2/k$ by Chebyshev and $np\ge2k$. The chain rule proves \eqref{Predictioneq4} on sending $b$ to infinity. Here $H(Y_1^k\mid Y_{1-b}^0)\to k h_Y$ by stationarity and convergence of the one-symbol conditional entropies to their Cesàro limit.

The same proof bounds the conditional prediction error in log loss. For $j\ge0$ put $d_j=H(Y_{j+1}\mid Y_1^j)-h_Y$. These numbers decrease to zero, and their first $k$ terms sum to the left side of \eqref{Predictioneq4}. Thus the excess expected log loss for predicting one more survivor from the preceding $k$ survivors is at most the right side of \eqref{Predictioneq4} divided by $k$. The estimate concerns log loss, without any regularity assumption on the conditional probabilities.

\chapter{Integer coefficients and nested polynomials}\label{Spherical}
Let $p=1-d$ denote the survival probability. Each bit of a binary string survives independently with this probability. The receiver gets the ordered subsequence and neither terminal knows the mask. Write $C(p)$ for the Shannon capacity in bits per input bit with average error tending to zero. Logarithms are binary. The notation $L_m$ here denotes a lower polynomial and is local to this chapter. The log total weight in Chapter~\ref{Capacity} is a different function.

We give two series representing the capacity function uniformly on $[0,1]$. The only input to coefficient generation is an integer. It uses binary word counts, integer arithmetic and comparisons, with no extrema over codes or input laws left to evaluate, no real logarithms, and no calls to an oracle for the capacity. The coefficients can be reused at every deletion probability.

For $m=2^j$, $j\ge1$, form the rational polynomial $A_m$ of Sections~\ref{Spherical2} and~\ref{Spherical3}. Define

\[
 L_m=A_m-156/m,\qquad U_m=A_m+156/m.
\]

\statement{Theorem} The two exact formulas are

\[
\begin{aligned}
 C(p)&=L_2(p)+\sum_{j\ge1}(L_{2^{j+1}}(p)-L_{2^j}(p)),\\
 C(p)&=U_2(p)-\sum_{j\ge1}(U_{2^j}(p)-U_{2^{j+1}}(p)).
\end{aligned}
\]

All the summands in parentheses are nonnegative on $[0,1]$. At cutoff $m$ both bounding polynomials are nondecreasing in $p$, have degree at most $4m-3$, and enclose capacity with gap $312/m$. Their midpoint obeys $|A_m-C|\le52/m$. The coefficients through cutoff $m$ take $2^{O(m\log m)}$ bit operations. The constants are conservative. These are large finite constructions even at modest precision.

In addition, $C(p)$ has an absolutely convergent Chebyshev expansion in $1-2p$. Its coefficients have absolutely convergent rational series given below, with absolute convergence even when the two summation indices are combined. We obtain a derivative estimate

\[
 2^{-16}\le C(p)/p\le C'(p)\le 1+\log(1+1/(1-p))
\]

almost everywhere on $(0,1)$. The capacity is absolutely continuous on the closed interval.

Zhang and Yang \cite{ZY} already give a dyadic series of polynomials with an explicit $O(m^{-1/2})$ uniform error bound at degree $m$ and positive dyadic coefficients for their loss terms in a different basis. We use their one-survivor bound and change the construction to obtain $O(1/m)$ by degree, without claiming the same coefficient signs in their basis. Papailiopoulos \cite{Pap} gives a practical uniform numerical enclosure. Here the objective is a function identity and convergence rate. An elementary closed form and practical evaluation are separate questions.

\section{Information estimates}\label{Spherical1}

Write $W_n$ for the channel on $n$ bits and $M_n$ for the largest mutual information $I(P,W_n)$ over input laws $P$. Then

\begin{equation}
 M_n-H(\mathrm{Bin}(n,p))\le n C(p)\le M_n. \label{Sphericaleq1}
\end{equation}

This follows from the phase randomization and coding argument of Section~\ref{Source1}, independently of uniqueness.

For $0<q<p$, first thin at rate $q/p$ of survival. Reveal the first mask to the receiver. The remaining channel conditional on the mask is the $p$-channel on a word of random length $K$ of mean $nq/p$. By \eqref{Sphericaleq1}, $M_n(q)\le\mathbb E M_K(p)\le n(q/p)C(p)+\log(n+1)$, interpreting $M_0=0$. Thus $C(q)/q\le C(p)/p$, the usual thinning inequality as in Dalai \cite{Dalai}.

For an elementary uniform positive bound use $k=256$ independent fair bits repeated in consecutive blocks of length $l=\lceil 2^{15}/p\rceil$, so the input length is $n=kl$. The maximum absolute deviation of cumulative survivor counts at block ends from their means is less than $pl/2$ except with probability at most $4k/(pl)\le1/32$ by Kolmogorov's maximal inequality. On the good event reading the trace at ranks $\lceil(i-1/2)pl\rceil$ recovers all bits $1\le i\le k$. The information is at least $k-1-k/32=247$ by Fano's inequality. A nonnegative integer variable of mean $a$ has entropy at most $\log(e(1+a))$ by comparing with the geometric law of that mean. Thus the count entropy here is at most 25 bits. Equation \eqref{Sphericaleq1} gives $C(p)\ge222/n\ge 2^{-16}p$.

To bound variations from above, fix an arbitrary input law and let $I_k$ be the information when exactly $k$ uniformly chosen input positions survive. The estimate of Zhang and Yang \cite[Lemma 3]{ZY}, is

\[
 0\le I_k-I_{k-1}\le1+\log(1+n/(n-k+1)).
\]

Indeed delete a random rank $J$ of the $k$ survivors. The missing symbol adds at most one bit and the rank adds at most $I(J;S)$, where $S$ is the remaining position set. For the latter, the rank is uniform independently of the original $k$-trace, and giving $S$ and the input determines the shorter trace while the input is independent of $(J,S)$. In detail, if $X$ is the input and $V$ the shortened trace, then $I(X;J\mid V)\le I(X,V;J)\le I(X,S;J)=I(S;J)$. Given $S$, the rank probabilities are $G_i/r$ for gap lengths forming a uniform weak composition of $r=n-k+1$ into $k$ parts. Consequently $I(J;S)\le\log(k\mathbb E\sum G_i^2/r^2)$ by Jensen. Summing the factorial moments by extracting degree $r$ from $2kz^2(1-z)^{-k-2}$ and dividing by the number of compositions gives $\mathbb E\sum G_i(G_i-1)=2r(r-1)/(k+1)$, proving the estimate.

For this input the information per bit is the Bernstein polynomial with coefficients $I_k/n$, since the count is independent of the input. Differentiation gives derivative $\mathbb E(I_{K+1}-I_K)$ with $K\sim\mathrm{Bin}(n-1,p)$. As $\mathbb E[n/(n-K)]=(1-p^n)/(1-p)$, Jensen bounds the derivative above by $1+\log(1+1/(1-p))$. Its integral bounds every increment even after maximizing and taking the limit in \eqref{Sphericaleq1}. This proves absolute continuity and the asserted derivative estimates, using monotonicity of $C(p)/p$ for the lower bound.

In particular $F(\theta)=C((1-\cos\theta)/2)$ is 3-Lipschitz. On $[0,\pi]$ multiply the upper estimate by $\sqrt{p(1-p)}$ and use $2\sqrt{p(1-p)}\le1$ and $\sqrt{1-p}\log(1/(1-p))\le 2/(e\ln 2)$. Extend by reflection and periodicity.

\section{Integer samples}\label{Spherical2}

Set $n=m(j+1)$ and $M=m^2$. For each $i=0,\ldots,M$ use the following rule at $s=i/M$. Set the endpoint samples to zero and one respectively. For other $s$, put

\[
 b_{xy}=e(x,y)i^{|y|}(M-i)^{n-|y|},\qquad D=M^n,
\]

where $x$ runs over binary words of length $n$, $y$ over binary words of length at most $n$, and $e(x,y)$ counts increasing embeddings of $y$ as a subsequence of $x$. Thus $W_n(y\mid x)=b_{xy}/D$ at survival $s$.

Start with all $u_x=0$. Repeat the following simultaneous update exactly $n$ times. Write $\ell(a/b)$ for the greatest integer $h$ with $2^h b\le a$ for positive integers $a,b$, determined by binary lengths and comparison.

\[
\begin{aligned}
 S&=\sum_x 2^{u_x},\qquad B_y=\sum_x 2^{u_x} b_{xy},\\
 g_x&=\max\left(0,\left\lceil D^{-1}\sum_{y:b_{xy}>0} b_{xy}\,\ell(S b_{xy}/B_y)\right\rceil\right),\\
 u_x&\gets u_x+g_x.
\end{aligned}
\]

After the updates recompute $S$ and output $a_i=(\ell(S)-n)/n^2$. Set $v_i=\max_{0\le h\le i} a_h$, clamped into $[0,1]$.

\headword{Error estimate.} These integer weights implement a rounded Blahut--Arimoto iteration. In one step put $P_x=2^{u_x}/S$ and $d_x=D_{\rm KL}(W_n(\cdot\mid x)\Vert PW_n)$. Then $|g_x-d_x|\le1$. For the next distribution $P'$ write $Z=S'/S$. For any law $R$ on words,

\[
 \sum_x R_x d_x=I(R,W_n)+D_{\rm KL}(RW_n\Vert PW_n).
\]

Thus $\log Z=\sum_x P'_x g_x-D_{\rm KL}(P'\Vert P)\le M_n+1$ by data processing. For any maximizer $R$ we also have

\[
 D_{\rm KL}(R\Vert P)-D_{\rm KL}(R\Vert P')=
 \sum_x R_x g_x-\log Z\ge M_n-1-\log Z.
\]

The initial divergence is at most $n$. Summing over all steps and allowing the final floor gives $M_n/n-3/n\le a_i\le M_n/n+1/n$. Since $\log(n+1)\le2j+1$, \eqref{Sphericaleq1} yields $|a_i-C(i/M)|\le3/m$. Taking running maxima and clamping preserves this error by monotonicity of capacity.

Moreover $d_x\le-\log P_x$ and $g_x\le\lceil d_x\rceil$, so $u'_x\le\lceil\log S\rceil\le n+\max u_x$. The exponents are at most $n^2$. All integers have polynomial bit length in $n$ and the word tables and direct enumeration of masks take $2^{O(n)}$ bit operations.

\section{Monotone polynomial conversion}\label{Spherical3}

Write $T_m(\cos t)=\cos(mt)$ and form two polynomials

\[
 H(u)=\left(\frac{1-T_m(u)}{1-u}\right)^4,\qquad
 K(u)=\int_{-1}^u H(v)\,dv.
\]

Use removable values at 1. On the unit sphere in three dimensions let $e$ be the north pole and $a$ any unit vector with $e\cdot a=1-2p$. Write $\sigma$ for uniform probability measure and $V(z)=v_{\lfloor M(1-z)/2\rfloor}$. Define

\[
 A_m(p)=\frac{\int V(e\cdot x) K(a\cdot x)\,d\sigma(x)}
 {\int K(a\cdot x)\,d\sigma(x)}.
\]

This is a finite rational polynomial instruction. The denominator is $\tfrac12\int_{-1}^1 K(u)\,du$. For each monomial $u^h$ in the numerator set $t=1-2p$ and substitute

\[
 \sum_{b=0}^{\lfloor h/2\rfloor}\binom{h}{2b}
 (tz)^{h-2b}[(1-t^2)(1-z^2)]^b\binom{2b}b 4^{-b}.
\]

Multiply by $V(z)$ and integrate in $dz/2$ on the rational grid intervals. This follows by averaging the azimuthal angle at height $z$, whose cosine has even moments $4^{-b}\binom{2b}b$ and odd moments zero. The degree is at most $4m-3$. Polynomial arithmetic costs polynomially many bits and operations in $m$, for instance by using the Chebyshev recurrence, common factorial denominators for integration and powers of $M$ for endpoint evaluation.

The denominator is independent of $a$. If $e\cdot a>e\cdot b$, reflect across the plane bisecting $a$ and $b$ to swap them. On the hemisphere $(a-b)\cdot x>0$, $K(a\cdot x)\ge K(b\cdot x)$, and $e\cdot x$ is no smaller than at the reflected point. Hence $V(e\cdot x)$ is no greater there. Pairing reflected points in the integral proves that $A_m$ is nondecreasing in $p$.

For the approximation estimate put $w=1-u$. The sine quotient gives

\[
 H(1-w)\le\min(m^8,16/w^4).
\]

When $0\le w\le4/m^2$, write $u=\cos\theta$, $0\le\theta\le\pi$. Then $\theta^2\le\pi^2 w/2$, and $\sin z/z\ge1-z^2/6$ at $z=m\theta/2$. Thus $H(1-w)\ge m^8(1-m^2 w/4)^8$ in this range. Integrating the latter, and splitting the preceding upper bound at $2/m^2$, gives

\[
 \int_0^2 wH(1-w)\,dw\ge (8/45)m^4,\qquad
 \int_0^2 w^2H(1-w)\,dw\le(32/3)m^2.
\]

Under the probability measure proportional to $K(a\cdot x)d\sigma(x)$, the mean squared chord distance to $a$ is exactly the second integral divided by the first, by exchanging integrations. Hence the expected angle from $a$ is at most $\pi\sqrt{60}/(2m)<13/m$. By the spherical triangle inequality and the angular Lipschitz estimate this contributes at most $39/m$ to the error. Rounding a parameter to its left grid point changes angle by at most $\pi/m$, since $|\cos\theta-\cos\phi|/2\ge\sin^2((\theta-\phi)/2)$ on $[0,\pi]$. Together with the sample error the total is at most $(39+3\pi+3)/m<52/m$.

Now $|A_{2m}-A_m|\le78/m$. The offsets in $L_m,U_m$ therefore give the stated nested bounds, and telescoping proves both formulas.

For example, at $m=2$ the five samples after clamping and taking running maxima are $0,1/4,1/4,1/2,1$. The spherical average is

\[
 A_2(p)=\frac{365+3690p-630p^2-720p^3+1710p^4-684p^5}{8192}.
\]

This first polynomial illustrates the coefficient rule. At this scale the general error estimate gives no useful digits.

\section{A second expansion with absolute coefficient convergence}\label{Spherical4}

Expand $A_2$ and each $A_{2m}-A_m$ in the basis $T_k(1-2p)$ by ordinary polynomial arithmetic. Each difference has at most $8m$ coefficients and their squared sum is at most $2(78/m)^2$ by cosine orthogonality. Hence the absolute sum at that scale is at most $312/\sqrt m$. This is summable over dyadic scales. Summing the resulting rational array in either order gives

\[
 C(p)=\sum_{k\ge0} c_k T_k(1-2p).
\]

In particular the $c_k$ are the canonical Chebyshev coefficients, determined without sampling $C$. Integration by parts for the Lipschitz angular function and Bessel's inequality for the sines give $\sum_{k\ge1} k^2 c_k^2\le18$. Thus even the ungrouped frequency tail after $N\ge1$ has absolute sum at most $\sqrt{18/N}$. For the sharper uniform error by polynomial degree use the grouped construction of Section~\ref{Spherical3}.

\chapter{What the words of a code can look like}\label{oper}

\section{A strong converse on sets of empirical laws}

Chapter~\ref{RareBlocks} concerns the probability that a word sampled from a stationary law has certain properties. A codebook may use a distribution very different from that stationary marginal. We now ask how large a code can be if its words meet a given test. The answer at the exponential scale is governed by the same function $J_p$. Here $p$ is fixed in $(0,1)$.

For a set $E\subseteq\{0,1\}^n$ define
\[
 B(E)=\max_{P:P(E)=1} I_n(P),\qquad B(\varnothing)=-\infty.
\]
For $\mathcal F\subseteq\mathcal M$ define
\[
 E_n(\mathcal F)=\{x\in\{0,1\}^n:\widehat\nu_x\in\mathcal F\},\qquad
 R(\mathcal F)=\sup_{\nu\in\mathcal F}J_p(\nu).
\]
We again use the uniform law of the shifts of a periodic continuation. Its $k$-word law differs from the internal $k$-word frequencies by at most $(k-1)/n$ in total variation for $k\le n$. The periodic convention ensures membership in the space of stationary laws even at finite $n$.

\begin{theorem}[Empirical restrictions]\label{th:empirical}
If $\mathcal F$ is closed and $\mathcal G$ is open in $\mathcal M$, then
\begin{align}
 \limsup_n \frac1n B(E_n(\mathcal F))&\le R(\mathcal F), \label{empclosed}\\
 \liminf_n \frac1n B(E_n(\mathcal G))&\ge R(\mathcal G).\label{empopen}
\end{align}
For each $R>R(\mathcal F)$ there are $c>0$ and $n_0$ such that every code of size $M\ge 2^{nR}$, at $n\ge n_0$, satisfies
\[
 \Pr\{\widehat\nu_X\in\mathcal F,\ \text{correct decoding}\}\le 2^{-cn}.
\]
For each $0<R<R(\mathcal G)$ one can use $M\ge 2^{nR}$ messages at all sufficiently large lengths, with all words in $E_n(\mathcal G)$ and exponentially small maximal error.
\end{theorem}

\begin{proof}
The empty cases being immediate, start with a nonempty closed set. Fix $\eta>0$. For every $\nu\in\mathcal F$ take $k$ with $I_k(\nu_k)/k\le R(\mathcal F)+\eta$. Choose an open ball of positive radius centered at $\nu_k$ in the $k$-word simplex, small enough that the ball of twice that radius has normalized information at most $R(\mathcal F)+2\eta$. Take a finite subcover of $\mathcal F$ by inverse images of the first balls under their respective coordinate projections. Call the number of balls $b$.

For every law $P$ supported by $E_n(\mathcal F)$ assign each word the first covering index of its empirical law. Conditional on index $i$, its average internal marginal of the corresponding size $k_i$ lies in the doubled ball for all sufficiently large $n$, uniformly in $P$. By the offset estimate of Section~\ref{RareBlocks2}, the conditional information is at most $n(R(\mathcal F)+2\eta)+2\max_i k_i$. Revealing the index costs at most $\log b$. The bound holds for every $P$, and passage to the limit proves \eqref{empclosed}. Partitioning before averaging is essential. For a set with separated components a single averaged empirical marginal may lie outside every relevant neighborhood.

Next fix $\nu\in\mathcal G$. There are a length $k$ and $\epsilon>0$ such that $\|\rho_k-\nu_k\|_{\rm TV}<\epsilon$ implies $\rho\in\mathcal G$. Indeed finitely many tests in the marginal topology can all be pulled up to their largest length. Choose an integer $l\ge k$ large enough that $(k-1)/l<\epsilon/4$. Use $b=\lfloor n/l\rfloor$ independent words of law $\nu_l$ and complete the last fragment with fixed symbols. For each $k$-word the fraction among internal windows of one complete block is a random variable in $[0,1]$ of mean its $\nu_k$ probability. A union bound and the independent bounded differences inequality give
\[
 \Pr\{\text{the averaged internal law has TV error}\ge\epsilon/2\}
 \le 2^{k+1}\exp[-2b(\epsilon/2^k)^2].
\]
The omitted fraction of cyclic starts is at most $(k-1)/l+l/n$, so for large $n$ the probability $\alpha_n$ of missing $\mathcal G$ is exponentially small. The information of the unconditioned law is at least $b l J_p(\nu)-(b+1)\log(l+1)$ by revealing the cuts. Split on success of the empirical test. The information is at most
\[
 1+(1-\alpha_n)B(E_n(\mathcal G))+\alpha_n n.
\]
Taking first $n$ and then $l$ to infinity gives \eqref{empopen}.

We record the finite coding estimates in a form that makes both operational conclusions immediate. For a nonempty class $E$, let $P$ maximize its information, $Q=PW_n$, and $U_x=W_x^+$ as in Section~\ref{Capacity4}. The reference inequality there, or the one-sided derivative argument of Section~\ref{Capacity6}, gives $D(W_x\Vert Q)\le B(E)$ for every $x\in E$. With
\[
 a=n\log((1+2^{-\lambda})(1+2^{1-\lambda})),\qquad \lambda\ge1,
\]
smoothing by $Q^+$ and summing only over the indicated messages gives
\begin{equation}\label{econv}
 \Pr\{X\in E,\ \text{correct}\}
 \le \exp(-t^2/(2n\lambda^2))+2^{B(E)+2a+t}/M .
\end{equation}
The denominator here is the original message count. Even when the chosen messages form only a small part of the code, their decoding regions still have total reference probability at most one before smoothing.

For achievability use $V=\sum_x P(x)U_x$ and the score $\log(U_x/V)$. Its mean over the joint law is at least $B(E)-a$ by the same Jensen estimate. With $D=2n\lambda+n$ every conditional mean is at most $D$. When $T=B(E)-a-1>0$, restricting $P$ to conditional means at least $T$ costs a factor at most $D+1$ in the competitor estimate. The resulting independent random code has expected error at most
\begin{equation}\label{each}
 \exp(-t^2/(2n\lambda^2))+(M-1)(D+1)2^{-B(E)+a+1+t}.
\end{equation}
This calculation only draws words in $E$. One can use twice the desired number of messages and expurgate the worse half. When all retained individual error probabilities are below $1/2$ no word can occur twice, since two messages with the same word have success probabilities summing to at most one.

For either strict gap in the theorem, choose $\lambda$ fixed so that $2a/n$ is less than one quarter of the gap, and take $t$ equal to $n$ times one quarter of the gap. Equations \eqref{empclosed} and \eqref{empopen} absorb another quarter for large $n$. The remaining quarter dominates the expurgation, rounding and polynomial factors in \eqref{econv} and \eqref{each}. This proves both exponential estimates.
\end{proof}

\section{Shrinking constraints and nonvanishing success}

\begin{corollary}
For any $\nu\in\mathcal M$, the supremal asymptotic rate of codes whose empirical laws converge uniformly over their messages to $\nu$ is $J_p(\nu)$. The answer is the same for vanishing maximal error and for average success bounded below by any fixed number in $(0,1)$.
\end{corollary}

\begin{proof}
Take decreasing closed neighborhoods $\mathcal F_j=\{\rho:\|\rho_j-\nu_j\|_{\rm TV}\le1/j\}$. Upper semicontinuity and compactness give $R(\mathcal F_j)\downarrow J_p(\nu)$. Indeed a subsequence of maximizers has a limit in every neighborhood, hence equal to $\nu$. For any rate above $J_p(\nu)$ a fixed such neighborhood suffices for the strong converse. For every positive rate below $J_p(\nu)$ apply the open-set conclusion to the interiors of the neighborhoods in succession, passing to the next one only after the new code sizes work and the maximal error is at most $1/j$ at all subsequent lengths. A single word in each shrinking neighborhood suffices when $J_p(\nu)=0$, using the independent block sampling argument of the proof.
\end{proof}

The same proof works with closed neighborhoods of the fiber $\{\nu:\nu_k=v\}$ and open neighborhoods of one maximizing member. Thus the capacity $V_p(v)$ of Chapter~\ref{Constrained} holds at every fixed error in $(0,1)$ under the uniform vanishing tolerance convention. The rate of decrease of that tolerance is selected as part of the construction. An externally specified tolerance can change the conclusion. At length $n$ even the empirical one-density is a multiple of $1/n$.

\begin{corollary}[Which messages can be correct?]
Consider codes with $\log M_n=nC(p)+o(n)$ and average success bounded away from zero. Conditional on correct decoding, the empirical input law converges in probability to $\mu_p$. Every fixed closed set excluding $\mu_p$ has exponentially small conditional probability.
\end{corollary}

\begin{proof}
For a nonempty closed set excluding $\mu_p$, compactness, upper semicontinuity and uniqueness imply $R(\mathcal F)<C(p)$. Apply Theorem~\ref{th:empirical} at any intermediate rate and divide by the lower bound on success.
\end{proof}

This distinction persists at fixed error. For example, take a sequence of reliable codes at rates tending to capacity and add a fixed fraction of duplicate messages encoded as the all-zero word. Keep the original decoder. The rate changes by $O(1/n)$, and the success is reduced by a fixed factor, while a positive fraction of words exhibit an extreme bias. This example uses a noninjective encoder. An injective example is also available whenever $p<1$. Since $C(p)\le p$ by revealing the entire mask, one may choose $0<u<1/2$ with $h_2(u)>C(p)$. There are $2^{nh_2(u)+o(n)}$ words of weight $\lfloor nu\rfloor$ by the binomial estimate, more than enough to assign distinct unused words to the added messages. This explains why the joint event in \eqref{econv} is the natural one.

\section{Selecting several local statistics at once}

Consider continuous functions $g_1,\ldots,g_b$ on the two-sided binary shift and a target $z\in\mathbb R^b$ attained by a stationary law. For a word $x$ test $z_i$ by integrating $g_i$ against $\widehat\nu_x$. This includes interactions with arbitrarily long finite or summable tails. Write $G(\rho)=(\rho(g_i))_i$ and
\[
 R_z=\max\{J_p(\rho):G(\rho)=z\}.
\]
By the same two neighborhood arguments the fixed-error rate with all tests converging uniformly to $z$ is $R_z$. Importantly, no uniqueness for the constrained optimizer is needed for this assertion. At rates tending to $R_z$ and success bounded away from zero, the empirical law conditional on success concentrates on the compact set of constrained optimizers. In fact a fixed closed set disjoint from that set, intersected with a sufficiently small closed tube about the fiber, has supremum strictly below $R_z$ or is empty. Otherwise take a convergent subsequence of near-maximizers in tubes shrinking to the fiber. This would give an optimizer in the disjoint closed set.

The value has the dual representation
\begin{equation}\label{dual}
 R_z=\inf_{t\in\mathbb R^b}
 \left[A_p\left(\sum_i t_i g_i\right)-t\cdot z\right].
\end{equation}
Here $A_p$ is defined by the variational formula even for continuous rewards outside the uniqueness theorem. To prove the nontrivial inequality, separate $(z,R_z+\eta)$ from the closed convex hypograph of $R$ on the compact range of $G$. Closedness follows by upper semicontinuity and compactness, convexity by affinity. The coefficient on the height in a separating linear functional is nonnegative since the hypograph is unbounded below. It must be positive since the hypograph contains $(z,R_z)$. Divide by that coefficient and let $\eta$ decrease to zero. This proves \eqref{dual}. At a relative interior point a finite supporting slope exists, as in Section~\ref{Constrained3}. If all $g_i$ are local, or if every linear combination has sublogarithmic variation of sums in the sense of Chapter~\ref{Inverse}, the unique optimizer for that slope gives a unique constrained optimizer there.

\begin{example}[A transition count]
Take $g(x)=\mathbf1_{\{x_0\ne x_1\}}$. At an interior transition density $u\in(0,1)$ the preceding argument gives uniqueness. Since bit interchange preserves the constraint, each one-site mass is $1/2$. The two-site distribution is then forced to be
\[
 \mu_{00}=\mu_{11}=(1-u)/2,\qquad
 \mu_{01}=\mu_{10}=u/2.
\]
Consequently $R_u$ agrees with the value for this full two-site vector. At $u=1$ the only stationary law is the uniform phase of the alternating string, and its rate is zero. At $u=0$ every mixture of the two constant strings works, also with rate zero. The full vector at $u=0$ displayed above selects just the equal mixture. This is a case where a reduced list of local tests loses uniqueness at a boundary. The rate function for the single transition statistic remains strictly concave on the closed interval. Indeed the value at each endpoint equals the value at the corresponding displayed vector, and the union of any two distinct supports in this family is strongly connected.
\end{example}

\chapter{When the number of survivors is fixed}\label{fixed}

\section{Two nearby experiments}

Suppose that a sample of exactly $k$ positions is taken uniformly from $n$ input sites, with the sampled symbols returned in order. We refer to this as the fixed-count channel and denote its information under $P$ by $I_{n,k}(P)$. It occurs both as a channel in its own right and as a conditional channel in a computation of the independent deletion capacity. Dalai \cite{Dalai} treats the asymptotic relation of the values. For the distinct reconstruction problem with repeated samples of the same input see Graham \cite{Graham}. Zhang and Yang \cite{ZY} give quantitative comparisons between counts. Here we transfer the stationary selection result and the finite coding estimates to this experiment.

There are two cautions. A random choice of $k$ followed by use of a different optimal input for each realized count is generally not available to the transmitter on the independent deletion channel. Also, a fixed-count experiment across a word need not factor across its subwords. Accordingly we transfer the information objective uniformly over input distributions, and work directly with a uniform subset in the one-shot coding proof.

Write $I_n^p(P)$ for independent retention at $p$ and define
\[
 b_n=1+\log(n+1),\qquad
 E_{n,k}(p)=b_n\left(|k-np|+\sqrt{np(1-p)}\right).
\]

\begin{lemma}[Uniform change of experiment]\label{count}
For every input distribution on $n$ bits,
\[
 |I_{n,k}(P)-I_n^p(P)|\le E_{n,k}(p).
\]
For $k=\lfloor np\rfloor$ at fixed $p<1$, the right hand side can be replaced by $O_p(\sqrt n)$.
\end{lemma}

\begin{proof}
From a uniform sample of $j$ positions discard a uniform rank. The remaining subset is uniform of size $j-1$, so $I_{n,j}(P)\ge I_{n,j-1}(P)$. Given the shorter trace, the discarded symbol and its rank determine the longer one. Their entropy is at most $1+\log j$. Thus the $j$ to $j-1$ increment is bounded by $b_n$. Average the telescoping comparison with $K\sim\operatorname{Bin}(n,p)$. Independence of this count from the input gives $I_n^p(P)=\mathbb E I_{n,K}(P)$ and Cauchy--Schwarz bounds $\mathbb E|K-np|$.

For the refinement set $u=(1+p)/2$. On $K\le un$ every increment traversed is at most $1+\log(1+1/(1-u))$ by the one-survivor estimate in Section~\ref{Spherical1}. The complementary event costs at most $n\Pr(K>un)=O_p(1)$ by Chebyshev's inequality. This proves the claim.
\end{proof}

In particular, for $k_n/n\to p\in(0,1)$ the difference is uniformly $o(n)$. To see this for arbitrarily slow convergence of the proportions, apply the same argument with $k_n\le un$ eventually. A bound of order $O_p(\sqrt n+|k_n-np|+1)$ results. The comparison holds without change after maximizing over any common nonempty set of input laws or after adding the same reward to both objectives.

\section{Recovery from a fixed number of survivors}

\begin{theorem}
Let $k_n/n\to p\in(0,1)$ and take a fixed reward $f$ on $s$ bits. For each $n\ge s$ suppose $P_n$ has fixed-count rewarded information within $o(n)$ of the maximum over all input distributions. Let $X\sim P_n$. For every fixed $r$,
\[
 \left\|(\widehat\nu_X)_r-(\mu_f)_r\right\|_{\rm TV}
 \longrightarrow 0\quad\text{in probability},
\]
where $\mu_f$ is the stationary optimizer for independent survival at $p$. The internal frequencies converge in mean as well.
\end{theorem}

\begin{proof}
Use the preceding comparison twice to conclude that for independent retention,
\[
 I_n^p(P_n)+\mathbb E_{P_n}s_n(X)\ge nA_p(f)-o(n).
\]
Here $s_n$ sums the rewards internal to the block. A random phase concatenation of $P_n$ has rewarded value approaching $A_p(f)$, but this observation alone gives only convergence of the averaged marginal. We must rule out cancellations among messages.

Condition on the exact cyclic count vector $U=(\widehat\nu_X)_r$. It takes at most $(n+1)^{2^r}$ values. For each possible value $w$ construct a stationary process $\rho_w$ from independent concatenation of blocks of law $P_n(\cdot\mid U=w)$ and uniform phase. The usual comparison, with $B=(s-1)\|f\|_\infty$, gives
\[
\begin{aligned}
 n\mathbb E[J_p(\rho_U)+\rho_U(f)]
 &\ge I_n^p(P_n)-H(U)+\mathbb E s_n(X)\\
 &\hspace{12mm}-H(\operatorname{Bin}(n,p))-B.
\end{aligned}
\]
The right side is $nA_p(f)-o(n)$. Thus the nonnegative deficits tend to zero in mean. Chapter~\ref{Uniform} gives convergence in probability of the marginal of $\rho_U$ to $(\mu_f)_r$. The first $n-r+1$ starts agree between the conditional cyclic average and the concatenated experiment, so $\|(\rho_w)_r-w\|_{\rm TV}\le(r-1)/n$. This proves the assertion, including convergence in mean by boundedness.
\end{proof}

The argument gives a finite inequality. For $P$ at fixed-count objective loss $\ell$, a coordinate tolerance $\epsilon\in(0,1)$ with $(r-1)/n\le\epsilon/2$, and $L_*$ from Chapter~\ref{Uniform} at tolerance $\epsilon/2$, we have
\[
\begin{aligned}
 &\Pr_{P}\left\{\max_{|w|=r}
 |\widehat\nu_X([w])-\mu_f([w])|\ge\epsilon\right\}\\
 &\qquad\le\frac{L_*}{n}
 \left(\ell+2E_{n,k}(p)+(1+2^r)\log(n+1)+2B\right).
\end{aligned}
\]
Use the refined count comparison when appropriate. This is a bound on a random input word, independent of any chosen decoder. In particular the same conclusion holds for $P$ induced by uniform messages of an asymptotically reliable capacity-achieving code in the fixed-count experiment, by Fano's inequality with $f=0$.

\section{A finite code bound without conditioning on a rare count}

Let $E\subseteq\{0,1\}^n$ be nonempty. Put $B_k(E)=\max_{P:P(E)=1}I_{n,k}(P)$. For fixed count, restrict the edit envelope to the $k$-letter strings. Its log mass bound $a$ from Section~\ref{Capacity4} still holds by restriction. In every row some output has probability at least $\binom nk^{-1}\ge2^{-n}$, so the smoothed score remains bounded above by $D=2n\lambda+n$ for the mixture denominator used there.

\begin{proposition}
The bounds \eqref{econv} and \eqref{each} hold for the fixed-count experiment with $B_k(E)$ in place of $B(E)$ and the exponential term replaced in each by
\[
 \exp[-t^2/(8n\lambda^2)] .
\]
\end{proposition}

\begin{proof}
It suffices to prove the conditional score bound at a fixed input word. Choose a uniform random permutation, take the first $k$ sites, and then sort those sites into chronological order. Replacing one selected site by an unselected one changes the trace by at most a deletion and an insertion. Both smoothed log terms therefore change by at most $2\lambda$ each.

Expose the selected sites in permutation order. Given a partial history, compare two possible next choices $i,j$. Couple all remaining choices by the transposition of $i$ and $j$. This bijection preserves the conditional uniform distributions. Either both sites are selected in the two experiments or their final subsets differ by a single exchange. Thus the possible next conditional means of the score lie in an interval of length at most $4\lambda$. Applying the conditional exponential moment bound of Hoeffding \cite{Hoeff} to the martingale increments yields each one-sided tail at most $\exp[-2t^2/(16k\lambda^2)]$ when $k>0$. For $k=0$ the score is deterministic. The stated bound follows from $k\le n$.

The dual output inequality and the lower bound on the mean score in the random coding argument use only finite channel identities. The rest of the proof of Theorem~\ref{th:empirical} applies verbatim to the present alphabets.
\end{proof}

\begin{corollary}
For $0<\epsilon<1$ fixed, the unrestricted maximal message count at error at most $\epsilon$ for the fixed-count experiment satisfies
\[
 \log M^*(n,k,\epsilon)=nC(k/n)+O_\epsilon(\sqrt n\log(2n))
\]
uniformly over all counts. If $k_n/n\to p\in(0,1)$, the two operational conclusions of Theorem~\ref{th:empirical} hold with $J_p$ for codes through the $k_n$-survivor experiment.
\end{corollary}

\begin{proof}
With $p=k/n$, Lemma~\ref{count} and the finite block estimate of Section~\ref{Source1} compare $B_k(\{0,1\}^n)$ to $nC(k/n)$ within $\tfrac12 b_n\sqrt n+\log(n+1)$. This includes $k=0,n$ by direct evaluation. Taking $\lambda=\log(2n)$ and $t=c_\epsilon\sqrt n\,\lambda$ makes the failure term smaller than half of $\min(\epsilon,1-\epsilon)$ for a suitable constant. As before, adjusting the log message count by $O_\epsilon(\log(2n))$ absorbs rounding and the polynomial factors. For the second conclusion use the uniform $o(n)$ comparison of constrained block optima with the independently thinned ones, then the fixed-count estimates with $\lambda$ constant and $t$ linear in $n$.
\end{proof}

This comparison is consistent with the discontinuity at zero survival. The estimate on log message counts is uniform all the way to $k=0$, while identification of the input is stated only when the limiting fraction is strictly positive. With one survivor the information of an $n$-bit word is at most one bit. In this experiment the law giving equal weight to the two constant words attains that bit for every $n$. Its limiting empirical behavior differs from the positive-survival theorem.

\chapter{Dependence on channel and reward}\label{ch:stability}

\section{A modulus uniform over all input laws}

The one-survivor comparison also gives a continuity statement for the rate of a fixed input. This is useful when both the channel and the source change. Set
\[
 \omega(t)=\int_0^t [1+\log(1+1/u)]\,du,\qquad 0\le t\le1.
\]
At zero the improper integral is defined by continuity. In particular
\[
 \omega(t)= t+(1+t)\log(1+t)-t\log t,\qquad 0\log0=0.
\]

\begin{proposition}\label{omegamod}
For $0\le p\le q\le1$ and every stationary input $\rho$ one has
\[
 0\le J_q(\rho)-J_p(\rho)
 \le\int_p^q[1+\log(1+1/(1-z))]\,dz\le\omega(q-p).
\]
The same inequalities hold for $A_q(f)-A_p(f)$ with a fixed continuous reward and for $V_q(v)-V_p(v)$ with a fixed feasible marginal.
\end{proposition}

\begin{proof}
Apply the derivative estimate in Section~\ref{Spherical1} before maximizing, at the fixed law $\rho_n$. Integrate and pass to the limit of normalized informations. The integrand is increasing, so the last interval of a given length is the most expensive one. Taking suprema on the same set of laws and adding the same reward preserve the bounds.
\end{proof}

For a local reward $f$ let $\mu_{p,f}$ denote the unique optimizer. If $p,q>0$ and $f,g$ are rewards on a common window, then
\begin{equation}\label{deficitchange}
 A_p(f)-J_p(\mu_{q,g})-\mu_{q,g}(f)
 \le \omega(|p-q|)+\operatorname{osc}(f-g),
\end{equation}
where $\operatorname{osc}(u)=\max u-\min u$. Indeed subtract the objective at $(q,g)$ from that at $(p,f)$ as functions of the source. The resulting difference has oscillation at most the stated right hand side by the common sign of all rate increments. Compare it at the two maximizing laws. The oscillation term is natural because a constant shift of all prices does not change the optimizer.

\begin{corollary}[Joint stability]
Suppose $0<p<1$. Use $L_*$ from Chapter~\ref{Uniform} for $p,f,r,\epsilon$. If $\omega(|p-q|)+\operatorname{osc}(f-g)\le 1/L_*$ and $q>0$, then every $r$-word has probabilities under $\mu_{p,f}$ and $\mu_{q,g}$ differing by less than $\epsilon$. If the source at $(q,g)$ is only optimal within $\eta$, the same conclusion holds with $\eta$ added to the left hand side of the hypothesis.
\end{corollary}

\begin{proof}
For an approximate optimizer the comparison in \eqref{deficitchange} loses at most $\eta$. Apply the finite stability theorem at the reference parameters.
\end{proof}

This also gives a computable remainder for the first order expansion in reward coordinates. For $s$ the common window length, choose the stability parameter with $r=s$. If $\operatorname{osc}(h)\le 1/L_*$, the supporting inequalities give
\[
 0\le A_p(f+h)-A_p(f)-\mu_{p,f}(h)
 \le\epsilon\sum_{|w|=s}|h(w)|.
\]
The estimate does not assert a bounded second derivative.

\section{Finite parameter approximations of the source}

The stationary input is an infinite object. Nevertheless, there are several natural finite-dimensional approximations. We describe one whose entries are polynomials in the channel parameter on a compact interval and which preserves exact marginal consistency at each truncation.

\begin{theorem}
Fix a rational $0<a<b<1$, a reward $f$ on a finite window given by computable reals, an integer $r$ and a rational $\epsilon>0$. One can compute a family of stationary laws $(\rho_p)_{a\le p\le b}$ with the following properties.
\begin{enumerate}
\item Each $\rho_p$ is a mixture on a fixed finite list of uniform periodic orbits. The weights are rational polynomials in $p$.
\item For every $j\le r$ and $p\in[a,b]$ the distance between $(\rho_p)_j$ and $(\mu_{p,f})_j$ in total variation is less than $\epsilon$.
\end{enumerate}
\end{theorem}

\begin{proof}
Reduce the tolerance if necessary to have $\epsilon<1$. Obtain $L_*$ uniformly on the interval at length $r$ and coordinate tolerance $\epsilon\,2^{-r-1}$ by using conservative estimates in Chapter~\ref{Uniform}. Choose rational $\eta>0$ with $\omega(\eta)<1/L_*$. Thus $\|(\mu_{p,f})_r-(\mu_{q,f})_r\|_{\rm TV}<\epsilon/4$ whenever $|p-q|\le\eta$.

Take $m$ with $(b-a)^2/(4m\eta^2)<\epsilon/4$. At each $p_i=a+(b-a)i/m$, $0\le i\le m$, compute a feasible rational $r$-word flow $v_i$ within $\epsilon/4$ in total variation of the true marginal. To do this, determine coordinate enclosures by Section~\ref{Source5}, then approximate inside the rational flow polytope. More explicitly, every feasible flow is a convex combination of normalized directed cycle flows as in Chapter~\ref{Constrained}. Enumerate rational combinations with increasing denominator and refine the true coordinate enclosures in parallel. Strict inequality at the requested tolerance will eventually be certified for one combination. Use the corresponding mixture $\rho^i$ of periodic laws. A directed cycle gives a periodic binary sequence by reading the first bit of each edge.

For $t=(p-a)/(b-a)$ define
\[
 \rho_p=\sum_{i=0}^m\binom mi t^i(1-t)^{m-i}\rho^i.
\]
The weights are nonnegative on the interval and sum to one. With $I\sim\operatorname{Bin}(m,t)$ the random grid point $p_I$ has mean $p$ and variance at most $(b-a)^2/(4m)$. Chebyshev bounds the probability of $|p_I-p|>\eta$ by $\epsilon/4$. Convexity gives an error of at most $\epsilon/4$ for replacing grid laws by the corresponding true marginals, at most $\epsilon/4$ for variation within distance $\eta$, and at most $\epsilon/4$ for the exceptional grid points. Marginalization contracts total variation.
\end{proof}

\begin{remark}
Every finite mixture of periodic laws in this theorem has information rate zero. At a fixed parameter its entire sample is determined by a finite-valued orbit and phase label. Thus effective local approximation even on very long windows cannot on its own furnish a good code. It is essential that the recovery in Section~\ref{Capacity5} starts from inputs with a certified information lower bound.
\end{remark}

\section{A different approximation that preserves information}

A second family uses exact finite marginals of a maximizing law. Fix $N\ge s$ and let $\rho^{(N)}$ be the stationary process obtained by concatenating independent $N$-blocks of law $(\mu_{p,f})_N$ and taking uniform phase. Then
\begin{align*}
 \|(\rho^{(N)})_r-(\mu_{p,f})_r\|_{\rm TV}&\le (r-1)/N,\quad r\le N,\\
 J_p(\rho^{(N)})+\rho^{(N)}(f)&\ge A_p(f)-[H_N+2B]/N.
\end{align*}
Here $H_N$ and $B$ are as in Section~\ref{Source1}, with $s$ the reward length. The first inequality counts starts crossing the boundary. The second is the comparison proved there. Moreover $\rho^{(N)}$ admits a finite hidden Markov representation. Store the present block and the position within it, advance deterministically until the end of the block and sample a new block independently. The number of states is at most $N2^N$.

One can choose rational polynomial block probabilities simultaneously on $[a,b]$ while keeping both guarantees to within any prescribed additive error. Use the preceding theorem with $r=N$ to generate the block probability vector, then draw fresh independent blocks from that vector rather than using the periodic process directly. Suppose the uniform error of the $N$-block law is $\tau\le1/2$ in total variation. Coupling inputs and using the same mask bounds the information discrepancy by
\[
 h_2(\tau)+2\tau(N+1).
\]
In fact the output entropy changes by at most $h_2(\tau)+\tau(N+1)$ and the conditional noise entropy is a linear functional with values between $0$ and $N+1$. The expected internal reward changes by at most $2N\tau\|f\|_\infty$. After division by $N$ this adds at most
\[
 \frac{h_2(\tau)}N+2\tau(1+1/N+\|f\|_\infty)
\]
to the rewarded deficit, and the local total variation guarantee loses at most $\tau$. Each finite cylinder probability of the resulting stationary source is again polynomial on the interval, by averaging over phases and multiplying finitely many block marginals. The hidden state bound is unchanged.

\section{An effective entropy rate on the output side}

For $Y$ the survivor-indexed output of the rewarded optimizer at survival $p$, write $h_Y=\lim_k H(Y_1^k)/k$. Section~\ref{Prediction6} bounds the difference between $h_Y$ and an observable finite entropy. We explain how to evaluate that finite entropy from the input calculations while controlling the arbitrary input length spanned by the $k$ surviving symbols.

Conditional on a retained site at the origin, start with an $M$-bit input block there and read the origin plus the next $k-1$ survivors. On failure to find enough survivors within that block, fill the missing symbols with zeros. The error of the resulting $k$-word law in total variation is at most
\[
 \Pr\{\operatorname{Bin}(M-1,p)<k-1\},
\]
by coupling to the same infinite sample. If the input block law is approximated within $\tau$, the two errors add. Thus with total error at most $\eta\le1/2$, the change in entropy divided by $k$ is at most $h_2(\eta)/k+\eta$. The finite padded law is a linear transformation of the input marginal with entries polynomial in $p$. This also avoids an infinite sum of geometric gap probabilities in the actual calculation.

Given a desired precision, take $k$ large enough to control the bound in Section~\ref{Prediction6} after division by $k$, then choose a small $\eta$ for the finite entropy approximation. Take $M$ large using a positive lower bound on $p$. Finally use Section~\ref{Source5} to obtain the block law and outward rounding for the finitely many remaining arithmetic operations. In particular $h_Y$ is computable from $p$ and the reward coefficients. The construction works uniformly over compact subintervals of $(0,1)$ and bounded coefficients at fixed window size. We have used a bound on the \emph{output} excess entropy. The same deduction for input entropy would need its own estimate.

\chapter{Worked examples and finite checks}\label{checks}

\section{Two input sites solved explicitly}

The first nontrivial finite optimum illustrates the distinction between maximizing a block and maximizing a stationary rate. Fix $0<p<1$. For length two the map from the input distribution to the output distribution is one-to-one, since on two-letter traces the output probability equals $p^2$ times the corresponding input probability. Output entropy is strictly concave on the image and conditional entropy is linear. Hence the unique finite optimizer must be invariant under reversal and bit interchange. Write
\[
 P(00)=P(11)=u/2,\qquad P(01)=P(10)=(1-u)/2 .
\]
Given two survivors the information is $1+h_2(u)$. Given one survivor the output is fair. Its conditional entropy given the input is $1-u$, so the information is $u$. The unconditional objective therefore equals
\[
 I_2(P)=p^2(1+h_2(u))+2p(1-p)u .
\]
Differentiating and using strict concavity gives
\[
 u_*=\frac{2^{2(1-p)/p}}{1+2^{2(1-p)/p}},\qquad
 M_2=p^2\left(1+\log(1+2^{2(1-p)/p})\right).
\]
Thus $u_*=4/5$ at $p=1/2$. This is not an evaluation of the stationary probability of repeating the preceding bit. In particular, extending this marginal as a first-order Markov law introduces an independent assumption.

The two-site calculation gives a direct check on the last iterate in Chapter~\ref{Capacity}. Starting with a symmetric distribution, let $u_j$ now denote the total mass on equal pairs after $j$ updates. Within each of the two classes the divergence is constant. Their difference equals
\[
 D_{\rm equal}-D_{\rm unequal}
 =p^2\log((1-u_j)/u_j)+2p(1-p).
\]
Indeed at a single survivor the equal pairs determine that symbol, whereas unequal pairs yield a fair output. At two survivors the conditional trace is a point mass. Setting $z_j=\log(u_j/(1-u_j))$, one obtains
\[
 z_{j+1}=(1-p^2)z_j+2p(1-p),\qquad
 z_j=\frac{2(1-p)}p(1-(1-p^2)^j)
\]
from uniform initialization. In particular $z_2=7/8$ at $p=1/2$, still some way below the optimal log odds of two. The finite theorem only requires a one-bit accuracy budget on the information, even though the procedure uses the final input to recover local statistics in the large-block limit.

For the one-survivor channel alone the optimum is reached at $u=1$, while the two-survivor channel alone has optimum $u=1/2$. Maximizing them separately would give the upper bound $2p(1-p)+2p^2=2p$ instead of $M_2$. The inequality is strict throughout the open interval because the two experiments have no common optimizer. This is the finite distinction underlying the count comparison of Chapter~\ref{fixed}.

\section{Exact enclosures by integer arithmetic}

Here is one way to implement the product rule for rational $p=a/q$. Keep $D=q^n$ and $S=2^{72}$, and bound each weight $u_j(x)$ of Section~\ref{Capacity1} by $l_x/S$ and $h_x/S$. The letters $l,h$ here denote nonnegative integers. For a vector $v$ write $R_v(y)=\sum_x e(x,y)v_x$. For a fixed row put
\[
 d_y=e(x,y)a^{|y|}(q-a)^{n-|y|},\qquad
 G(t,v)=t^D\prod_{y:d_y>0}
 \left(\frac{S e(x,y)}{R_v(y)}\right)^{d_y}.
\]
The new lower integer is the floor of the $D$th root of $\lfloor G(l_x,h)\rfloor$. The upper one is one plus the corresponding integer using $G(h_x,l)$. In fact $\sum_y d_y=D$, and monotonicity of each factor gives exactly the required directions. Flooring the rational radicand first is harmless because the test $z^D\le G$ for an integer $z$ is unchanged. Each integer root can be checked by comparing consecutive powers. Use simultaneous updates. If any lower weight rounds to zero, restart with a larger binary precision. At fixed length all exact weights are positive and the finite recurrence is continuous on the positive orthant, so this rule eventually succeeds.

At the last step put $L=\sum l_x$ and $H=\sum h_x$. For an integer $t>0$ define $b(t)$ as its binary length minus one. At resolution $R=4096$ an enclosure for the \emph{unnormalized} log total weight is
\[
 \frac{b(L^R)}R-\log S\ \le\ L_n(p)\ \le\
 \frac{1+b(H^R)}R-\log S .
\]
Table~\ref{tab:weights} uses this calculation. At $n=4,p=1/2$, for instance, the magnitude of the approximation uncertainty to $nC(p)$ from the hidden length alone is much greater than the small rounding interval. The truncation and rounding errors have different sources.

\begin{table}[htb]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $p$ & Lower bound on $4096L_n$ & Upper bound on $4096L_n$\\\midrule
1 & $1/3$ & 1365 & 1366\\
2 & $1/2$ & 3273 & 3274\\
3 & $1/3$ & 2622 & 2623\\
4 & $2/3$ & 7878 & 7879\\
4 & $1/2$ & 5353 & 5354\\
6 & $1/2$ & 7106 & 7107\\
\bottomrule
\end{tabular}
\caption{Integer bounds on the last normalizer in logarithmic units. The last two columns have been multiplied by the displayed resolution.}\label{tab:weights}
\end{table}

A separate finite test evaluates the edit envelope for $p=1/2$ and penalties $\lambda=1,3$. For each $1\le n\le5$ and every input row, multiply the row entries by $2^n$, compute the maximum over the finitely many traces, and check domination, the mass bound and both directions of the ratio inequality on every neighboring pair of strings. All operations are rational. There are $2(2+4+8+16+32)=124$ envelopes in this test.

\section{A switch experiment with seven input symbols}

The large-scale contradiction requires typicality of the two sides, but its underlying information inequality is finite. To isolate that inequality, choose each of $L_1,L_2,L_3$ uniformly from $\{1,2\}$ and take $L_4=7-L_1-L_2-L_3$. Use independent symbols with zero probabilities $3/4,1/4,3/4,1/4$ in the four respective segments. Given the lengths, draw seven input symbols and seven independent mask bits. Every elementary outcome has denominator $8(4q)^7$ at $p=a/q$. Explicitly its numerator is
\[
 a^{|Y|}(q-a)^{7-|Y|}\prod_{i=1}^7 c_i ,
\]
where $c_i=3$ if the input bit is the more probable bit of its segment and $c_i=1$ otherwise.

Group elementary outcomes by $(L,X,Z)$ with $Z$ the list of separated traces. This gives 84,160 occupied cells at each of the three parameters below. To check the Markov condition, let $N$ denote unnormalized integer counts on the corresponding projections. The identity
\[
 N(l,x,y)N(x)=N(l,x)N(x,y)
\]
holds cell by cell, and the table for $Z$ agrees after relabeling with that for $(K,Y)$. Evaluate entropy numerically as $\log D-D^{-1}\sum_i n_i\log n_i$ for counts summing to $D$. The results for the slack of Section~\ref{Source4} are
\[
\begin{array}{c|rrr}
 p &1/3&1/2&3/4\\\hline
 \Delta\text{ in bits} &1.44617196&1.36922060&0.78202451
\end{array}
\]
to the displayed rounding. The two evaluations of $\Delta$ agree within $10^{-10}$ bits. These numerical values illustrate the possible strictness of the inequality. The general sign follows from the exact conditional information identity.

\section{Selection and matching of endpoints}

For a replacement experiment use four input symbols. Mix the uniform law on the sixteen words with point masses on $0101$ and $1010$, giving each of the three laws weight $1/3$. This is a stationary marginal with substantial dependence. Partition the input into $m$ blocks of length $n$, with $(n,m)=(2,2)$ or $(1,4)$. Select a constant block with probability $2/3$ and any other block with probability $1/3$. Replace selected blocks by independent uniform ones and apply a common deletion mask to the two inputs.

Use the description $D$ from Section~\ref{RareBlocks1} and call the full selection vector $S_0$. Exact enumeration of the weighted outcomes followed by numerical entropy evaluation gives
\[
\begin{array}{c|rrr}
 &p=1/4&p=1/2&p=2/3\\\hline
 H(S_0\mid D),\quad n=2&0.26042&0.11574&0.05144\\
 H(S_0\mid D),\quad n=1&1.34636&0.91987&0.62372
\end{array}
\]
in bits to five decimal places. In particular the description leaves the locations ambiguous. In all six cases the numerical comparison of old and new conditional information terms obeys the bound in Section~\ref{RareBlocks1}. Uniform replacement here tests the intermediate inequality with the information of that replacement law. The step obtaining $A_n$ in the proof uses a maximizing replacement law.

For an endpoint example on the graph of two-letter words let the path law be uniform over all phases of the periodic word $0011$ and use path length two. The four paths are $001,011,110,100$. The first and last bits are each fair. To join two paths, choose the first uniformly and choose the second uniformly among the two starting at the last bit of the first. Thus there are eight possible ordered pairs of mass $1/8$. If the first path is $001$, for instance, the second can be $110$ or $100$. The first four emitted labels are then $0011$ or $0010$. The edge frequencies averaged over the choices remain exactly uniform even though the boundary letters match with probability one. With separated traces the mutual information between the traces of the two paths is bounded by the one bit in the shared vertex.

The corresponding calculation for mixtures of cycles uses $P(x)P(y)/u(v)$ for a matched pair, where $u(v)$ is the common endpoint probability. Terms with zero $u(v)$ are omitted. Tests for $k=1,2,3$, $k\le n\le4$ and the four lists of cyclic seeds
\[
 (0,1),\quad(01,0011),\quad(0001,101),\quad(01011,000,11)
\]
give 36 cases and 610 matched path pairs. The endpoint laws and expected edge counts agree exactly by rational arithmetic. The two-block entropy comparison is evaluated numerically at survival $1/2$.

\section{Additional checks and limits}

The following checks concern individual identities in the proofs. The finite examples require no assumptions about the memory of the optimizer.

\headword{Inverse deletion.}
For the gap kernel
\[
 G_q(j,i)=\binom{j-1}{i-1}q^i(1-q)^{j-i},\qquad 1\le i\le j,
\]
the identity $\sum_hG_q(j,h)G_r(h,i)=G_{qr}(j,i)$ is polynomial. It continues to hold when $r>1$, with signed entries. For $j\le12$, $q\in\{1/4,2/3,4/5,1\}$ and $r\in\{1/2,4/3,5/4\}$ this gives 936 exact tests. To test the inverse with an infinite stationary source one can take uniform phase on a periodic word of length $b$. The probability of a geometric gap congruent to $i$ modulo $b$, $1\le i\le b$, is $q(1-q)^{i-1}/(1-(1-q)^b)$. Convolution on the cyclic group gives exact probabilities for sums of gaps. In this way the inverse truncation error for three-site distributions can be compared against its bound using only rational numbers.

\headword{Variable copies.}
Use the periodic input $00101$ with random phase, independent copy counts uniform on $\{0,1,2\}$, and weights $z_1=1/2,z_2=2/3$. Restrict the three distinct generating input sites to the first eight positions, with the first at the origin. Enumerate all $3^8$ count strings and all eligible triples. The eight resulting pattern weights agree exactly with the product in Section~\ref{Source6} summed over the same input spans, using $\phi(z)=(1+z+z^2)/3$ and $B(x,y)=(1+x+y)/3$. Restricting by input span in both evaluations is important, since restriction by output span in just one evaluation would test a different identity.

\headword{The two polynomial constructions.}
In Chapter~\ref{Spherical} the first spherical average can be calculated entirely in the rational polynomial ring. The samples and the polynomial $A_2$ there agree with direct expansion of the kernel. The two integral bounds on its moments can also be evaluated symbolically at the dyadic parameters from two through 32. For comparison the distinct recurrence in \cite{ZY} gives the coefficients $192,172$ at $(n,k)=(4,2),(4,3)$ and $7288,4336$ at $(8,2),(8,7)$ in that paper's convention. The latter checks use integer roots with the bounding consecutive powers compared at each step. These numbers belong to the fixed-count expansion of \cite{ZY} and are not coefficients of $A_m$.

\headword{Remaining questions.}
The timing of surviving sites is a source of averaging in Chapter~\ref{Prediction}. Understanding the input at deterministic lags remains a separate problem. A quantitative improvement in Chapter~\ref{Uniform} would be particularly valuable if it gave a useful stopping rule for two- and three-site marginals at moderate deletion probabilities. For coding, a matching scale for the fixed-error correction and a sharp exponent for the exceptional local statistics are both open in the present argument. For the value, the integer construction controls approximation as a function of polynomial degree. Reducing the cost of producing those coefficients would address a different limitation.

\chapter[Exact pattern counts]{Coding with exact pattern counts}
\label{exacttype}

The tolerance in Chapter~\ref{oper} can be chosen as part of the construction. Here the entire list of target counts is fixed in advance and every word must realize it exactly. A target can even require just one occurrence of a transition linking two large parts of a word. We show that the only obstruction at the level of the limiting rate is whether the requested counts can be realized at all.

\section{Cyclic words and integer flows}

Fix a positive integer $k$. For a binary word of length $n\ge k$ count the occurrences of each $k$-word with starts taken modulo $n$. These counts sum to $n$. Write $\mathcal T(c)$ for the set of words with count vector $c$. The directed graph has vertices the $(k-1)$-words and an edge from the prefix to the suffix of each $k$-word. For $k=1$ there is one vertex and two distinct loops. A tour spells a word by writing the first bit of each edge. Indeed the overlap rule identifies the next $k-1$ bits, including across the closing cut.

Call $c$ admissible if it is nonnegative integral, has equal inflow and outflow at every vertex, and has connected undirected support after isolated vertices are removed. The Euler circuit criterion gives $\mathcal T(c)\ne\varnothing$ exactly in this case. Necessity follows by reading the word around the circle. For sufficiency start a walk using unused copies of edges until blocked. Flow balance forces the walk to end where it started. If edges remain, some vertex of the walk meets unused edges by connectedness. Start a new closed walk there and splice it in. Continue until no edges remain. The relation between types and Euler tours is classical, see Jacquet, Knessl and Szpankowski \cite{types:jk}. We will reserve one such tour as a means of concatenating many random pieces.

Let $B_p(E)$ denote the maximum mutual information for the length-$n$ channel with survival probability $p$ on input laws supported by $E$, as in Chapter~\ref{oper}. For stationary laws with $k$-word marginal $v$ write $V_p(v)=\max_{\nu_k=v}J_p(\nu)$.

\begin{theorem}\label{type:limit}
Let the lengths tend to infinity along any sequence. Suppose $c^{(n)}$ is admissible of sum $n$, and $c^{(n)}/n\to v$. Then
\[
 \lim_n\frac1n B_p(\mathcal T(c^{(n)}))=V_p(v)
 \qquad(0<p<1).
\]
For every fixed error in $(0,1)$ the same limit holds for the normalized logarithm of the largest number of messages under either average or maximal error with all words in the specified type. Below the limiting rate one can attain exponentially small maximal error. Above it average success tends to zero exponentially.
\end{theorem}

Here $v$ need not have connected support. Each individual $c^{(n)}$ must. The distinction matters because the transitions joining the components can have frequency tending to zero.

\section{Building closed pieces of nearly optimal information}

\begin{lemma}\label{type:loops}
Let $\rho$ be a stationary law on the paths of a strongly connected component of the positive edges of $v$. Fix a base vertex in that component. For every sufficiently large $l$ one can generate a random closed walk based there with the following properties.
\begin{enumerate}
\item Its length is between $l$ and $l+2D$, where $D$ depends only on the graph.
\item It contains a marked path of $l$ edges whose first bits have law $\rho_l$. Its expected number of traversals of edge $e$ on the marked path is $l\rho_k(e)$.
\item All added edges lie in the component.
\end{enumerate}
\end{lemma}
\begin{proof}
Read $l+k-1$ consecutive bits and form the $l$ overlapping edges. Fix in advance a directed path between every ordered pair of vertices within the component. Prepend the path from the base to the initial vertex and append the path from the final vertex back to the base. Use the largest chosen path length as $D$. For $k=1$ the added paths are empty. Stationarity gives the expected counts.
\end{proof}

Choose a maximizing law $\nu$ at $v$. The positive support is a disjoint union of strongly connected components, since a balanced flow cannot have a positive edge between components of its condensation graph. Almost every path uses only positive edges, hence stays in one component. Write
\[
 \nu=\sum_{i=1}^s w_i\rho^i,\qquad
 J_p(\nu)=\sum_{i=1}^s w_i J_p(\rho^i).
\]
Here $w_i>0$ is the mass of the component and conditioning on this invariant component preserves stationarity. The second identity follows from affinity. No estimate for convergence to ergodic averages is needed.

Fix $0<\theta<1/2$. Take $l$ large, independent of $n$, and generate
\[
 b_i=\left\lfloor\frac{(1-\theta)n w_i}{l}\right\rfloor
\]
independent closed walks of type $i$ from Lemma~\ref{type:loops}, with independence also between components. Use a common $D$ and denote the total number of walks by $b$. Let $R_e$ be the random count spent on edge $e$. If $e$ is positive, then
\[
 \mathbb E R_e\le (1-\theta)n v_e+2Db.
\]
Take $2D/l<\theta\min_{v_e>0}v_e/4$. For all sufficiently large $n$, the difference $c^{(n)}_e-\mathbb E R_e$ is at least $\theta n v_e/2$. Each summand in $R_e$ is bounded by $l+2D$. Therefore, by Hoeffding's inequality \cite{Hoeff}, except on an event of probability $\alpha_n$ exponentially small in $n$,
\[
 R_e\le c^{(n)}_e-1\qquad\text{for every }e\text{ with }v_e>0.
\]
For edges of zero limiting mass no random walk spends even one copy. The concentration constants here may depend on $v,\theta,l$.

\section{Completing the counts and recovering the traces}

On the good event, the residual counts $c^{(n)}-R$ are balanced and have exactly the original positive support of $c^{(n)}$. Choose deterministically an Euler tour of the residual counts. At the first visit to each base vertex insert the corresponding closed walks consecutively in their sampling order. Each such vertex is visited because at least one copy of every edge of positive limiting mass remains. The resulting word has exactly the required counts.

The order of first visits may depend on all the sampled pieces. The unobserved cuts of the trace must therefore be accounted for. Define $U$ to consist of all sampled walks with their marked paths. Under the unconditioned experiment let $Z$ consist of the independent traces of just the marked paths in the prescribed component and sampling order. Thus
\[
 I(U;Z)=\sum_i b_i I_l(\rho^i_l)\ge\sum_i b_i l J_p(\rho^i).
\]
This identity holds because, given the walks, the distribution of each marked trace uses just the corresponding marked word. We can sample the deletion decisions on these paths before joining the pieces, and use independent decisions on all remaining positions.

Write $G$ for the indicator of the good event. By the chain rule,
\[
 (1-\alpha_n)I(U;Z\mid G=1)
 \ge I(U;Z)-1-\alpha_n b(l+k-1).
\]
Indeed the conditional entropy of $U$ on the bad event is bounded by the logarithm of its alphabet size. This conditioning argument is needed because the good event can introduce dependencies between pieces.

Given $G=1$, let $X$ be the completed word and $Y$ its trace. Supply the order of the components in the tour, the trace lengths of the at most $s+1$ intervening parts of the residual tour, and for each walk the three trace lengths of the two connectors and the marked path. With these data $Z$ is determined by $Y$. The additional information costs at most
\[
 d_n=\log(s!)+(s+1)\log(n+1)
       +b\bigl(2\log(D+1)+\log(l+1)\bigr)
\]
bits. The price per random walk depends on $l$ instead of $n$. The word $X$ is a function of $U$ on this event and the joined mask is conditionally independent Bernoulli given $U$, because the insertion rule uses no mask information. Consequently
\begin{align*}
 B_p(\mathcal T(c^{(n)}))
 &\ge I(X;Y\mid G=1)=I(U;Y\mid G=1)\\
 &\ge I(U;Z\mid G=1)-d_n.
\end{align*}

\begin{proof}[Completion of Theorem~\ref{type:limit}]
Divide by $n$ and take the lower limit to obtain
\[
 (1-\theta)V_p(v)-
 \frac{2\log(D+1)+\log(l+1)}{l}
\]
as a lower bound. Let $l$ tend to infinity and then $\theta$ decrease to zero. For the upper bound take any closed neighborhood of the fiber $\{\rho:\rho_k=v\}$ given by a closed ball in the marginal coordinates. All the specified words eventually belong to its empirical test. Apply \eqref{empclosed} and shrink the radius to zero. Upper semicontinuity and compactness give the claimed upper bound. Equations \eqref{econv} and \eqref{each} apply to these nonempty classes at every length. With a fixed positive rate margin they give the stated exponential bounds exactly as in Theorem~\ref{th:empirical}. When the limiting rate is zero the lower bound for a fixed error uses the one-message code.
\end{proof}

\section{Uniformity and the optimizing input}

\begin{corollary}
At fixed $k$ and $p$,
\[
 \max_{\substack{c\ {\rm admissible}\\\sum_e c_e=n}}
 \left|B_p(\mathcal T(c))/n-V_p(c/n)\right|\longrightarrow0 .
\]
The same conclusion holds with the normalized logarithm of the maximal code size at fixed positive error below one.
\end{corollary}
\begin{proof}
If a discrepancy bounded away from zero persisted, compactness would give a subsequence along which the normalized counts converge. Use Theorem~\ref{type:limit} and continuity from Chapter~\ref{Constrained} at its limit. This argument is uniform even over types that contain a single word. It gives no effective rate of convergence as $k$ grows.
\end{proof}

\begin{corollary}
In Theorem~\ref{type:limit}, consider codes of rate tending to $V_p(v)$ with average success bounded below. Conditional on successful decoding the periodic empirical law converges in probability to the unique optimizer at $v$.
\end{corollary}
\begin{proof}
Let $K$ be the complement of a neighborhood of this law. On its intersection with the fiber, upper semicontinuity and uniqueness give a strict gap below $V_p(v)$, with the empty intersection allowed. By compactness the same strict gap with a possibly smaller margin holds on $K$ intersected with some closed thickening of the fiber in the $k$-word coordinates. Apply the strong converse of Theorem~\ref{th:empirical} and divide by the positive lower bound on success.
\end{proof}

\section{Examples at the boundary}

For $k=1$ each weight from zero to $n$ is admissible. A prescribed weight $\lfloor un\rfloor$ gives the constrained rate at density $u$. At $u=1/2$ this gives the ordinary capacity, since the unique unconstrained maximizer is invariant under bit interchange. Thus even at odd lengths one can require that every word have precisely $\lfloor n/2\rfloor$ ones without losing asymptotic rate.

For $k=2$ consider the counts
\[
 c_{00}=a,\qquad c_{01}=c_{10}=1,\qquad c_{11}=b,
 \qquad a+b=n-2 .
\]
There is exactly one run of each symbol around the circle. All words are rotations of the same word. There are at most $n$ messages with distinct words and the rate tends to zero. If $a/n$ tends to $u$ in $(0,1)$ the limiting stationary law is the mixture of the all-zero and all-one laws with masses $u$ and $1-u$. Its rate is indeed zero. Setting both transition counts to zero while keeping both loop counts positive would give an empty type. Balanced counts alone are insufficient.

For a different boundary phenomenon, take the positive edges $00,01,10$ with counts $n-2b,b,b$, where $0<b<n/2$. Admissibility is immediate. In this case runs of ones have length one and the mean number of zeros per one is $(n-b)/b$. If $b/n\to u$ in $(0,1/2)$ the theorem identifies the rate with the best stationary information rate at precisely that density and with consecutive ones forbidden. The construction leaves the distribution of zero run lengths and their dependence free to be optimized.

\chapter[Unknown survival probability]{One code for a range of survival probabilities}
\label{unknown}

We now allow the survival probability to be chosen once for the whole word. The transmitter knows an allowed range or a prior distribution. The receiver sees only the trace. There is no training sequence and no external estimate of the survival probability. The length of the trace itself will let us use one family of decoders.

Two choices of input constraint will be considered. In the first, $E_n$ consists of all binary words of length $n$. In the second, $E_n=\mathcal T(c^{(n)})$ is any sequence of admissible types as in Theorem~\ref{type:limit}. Put
\[
 F(q)=\begin{cases}
 C(q)&\text{for the unrestricted choice},\\
 V_q(v)&\text{for the specified types}.
 \end{cases}
\]
This notation is local to this chapter. The function is nondecreasing and continuous on $[0,1]$ by degradation and Chapter~\ref{ch:stability}, with $F(0)=0$. At $q=1$ the information functional on stationary laws is their entropy rate. The variational definition at this endpoint agrees with the continuous limit. Indeed the uniform bound on the change of normalized information holds up to one. The same comparison shows that $B_1(E_n)/n$ tends to $F(1)$ by comparison with any fixed $q<1$ followed by $q\uparrow1$.

\section{A code for all sufficiently large counts}

For a fixed word length let $W_{n,j}$ in this chapter denote uniform sampling of $j$ sites, with the induced order on the symbols. If $j\ge m$, taking a uniform ordered subsample of $m$ of the $j$ received symbols gives exactly $W_{n,m}$. In particular the required subsampling uses just the trace, even when a given trace is compatible with many sets of original positions.

\begin{theorem}\label{mix:uniform}
For $0<a\le1$ and $0<R<F(a)$ there are deterministic codes with words in $E_n$ and at least $2^{nR}$ messages whose maximal error is exponentially small simultaneously for every fixed count $j\ge\lceil an\rceil$. The decoder is a single function of the received word. The codes may also be chosen with exponentially small maximal error for independent retention simultaneously at every $p\ge a$.
\end{theorem}
\begin{proof}
Choose $0<q<a$ and $R'>R$ with $R'<F(q)$ by continuity. Put $m=\lfloor nq\rfloor$. Lemma~\ref{count}, uniformly over inputs in $E_n$, implies
\[
 \frac1n\max_{P:P(E_n)=1}I_{n,m}(P)\ \longrightarrow\ F(q).
\]
Use the fixed-count coding bound of Chapter~\ref{fixed} with the class $E_n$. For a strict positive margin choose the smoothing parameter large and fixed and the deviation parameter a small positive multiple of $n$. The coding bound gives a code of rate at least $R'$ with average error at most $\exp(-cn)$ for some $c>0$ and all sufficiently large $n$. One can start at a slightly larger rate below $F(q)$ and expurgate to ensure distinct words.

For each $j\ge m$, subsampling and applying this decoder is a randomized rule with the same average error at $j$. Replace that rule by a deterministic maximum likelihood decision for the uniform messages at $j$, breaking ties in a fixed order. Its average error is no larger. This replacement alone need not control each individual message. If $e_{ij}$ is the resulting error for message $i$ at count $j$, then
\[
 \frac1M\sum_i\sum_{j=m}^n e_{ij}\le(n+1)\exp(-cn).
\]
Keep the half of the messages with smallest sums, reassigning any decisions outside the kept set to a kept message. For each remaining message every one of the errors is at most $2(n+1)\exp(-cn)$. The rate loss is absorbed by $R'-R$. These decoders operate on disjoint input lengths and together define a deterministic function. For shorter lengths make an arbitrary decision.

Finally, for independent survival probability $p\ge a$ the probability that the trace has length less than $m$ is at most $\exp(-2n(a-q)^2)$ by Hoeffding's inequality. Given its length the sample is uniform. Adding this tail bound proves the last assertion.
\end{proof}

The argument applies also to a mask drawn independently of the codeword by first choosing a random count and then a uniform subset. For any such count distribution it bounds maximal error by the probability of a count below $m$ plus the fixed exponential term. The independence and uniformity hypotheses are significant. A mask that chooses positions using the transmitted bits need not give the same conditional experiment.

For a small finite check one can count nested pairs of subsets. Every fixed set of $m$ indices lies in $\binom{n-m}{j-m}$ sets of size $j$. Division by $\binom nj\binom jm$ gives $1/\binom nm$, independently of the chosen set. We checked all $219$ triples $1\le n\le9$, $0\le m\le j\le n$ by enumeration. At the same lengths, for $1\le k\le\min(3,n)$, a direct enumeration of all binary words and all $25029$ candidate count vectors in total agreed with the Euler circuit criterion of Chapter~\ref{exacttype}. These tests concern the finite counting steps. The asymptotic arguments above use their general proofs.

\section{A compound channel}

Suppose $p$ can be any member of a nonempty set $S\subseteq[0,1]$ and is unknown to both parties. Require average error tending uniformly to zero on $S$. Write $a=\inf S$. Then the supremal rate is $F(a)$. This is unchanged if maximal error is used or if only a fixed uniform upper bound strictly less than one is imposed on average error in the limit.

For $a>0$ achievability follows from Theorem~\ref{mix:uniform}. The zero rate is always available. For a rate strictly greater than $F(a)$, continuity supplies a fixed $p\in S$ with the rate greater than $F(p)$ even if the infimum is excluded. At this $p$ the strong converse gives average success tending to zero. At $p=0$ this follows from the empty output and at $p=1$ from the number of available words. At an interior $p$ use \eqref{econv} with the limit of $B_p(E_n)/n$. Neither the topology of $S$ away from its lower endpoint nor a code designed separately for each of its members affects this value.

For $0<a<1$ a rate approaching $F(a)$ under uniformly positive success also determines what the successfully decoded words look like at the boundary channel. To see this when $a$ is absent from $S$, for each fixed $n$ the success probability is a polynomial in $p$, since the decoder is fixed. The same lower bound passes to $p=a$ by continuity at each length. Apply the empirical converse of Chapter~\ref{oper}, or the conditional conclusion in Chapter~\ref{exacttype}, at $a$. This conclusion concerns the words conditioned on success at $a$. A code need not be rate optimal for a larger parameter.

\section{A parameter sampled once per word}

Let $\Pi$ be any probability measure on $[0,1]$. Draw $P$ from $\Pi$ independently of the message and use survival probability $P$ for the whole word, with independent decisions conditional on $P$. For $0\le\epsilon<1$ define the allowable rate using a lower limit of normalized log message counts and an upper limit of error at most $\epsilon$, with the error averaged over the parameter. One may average over equiprobable messages as well or take the largest of their parameter-averaged errors.

\begin{theorem}\label{mix:quantile}
For both error conventions the supremum of allowable rates equals
\[
 R_\epsilon=\sup\{r\ge0:\Pi\{p:F(p)<r\}\le\epsilon\}.
\]
The strict inequality inside the probability applies also to a measure with atoms.
\end{theorem}
\begin{proof}
If a sequence has lower rate at least $r$, its conditional average error tends to one for each fixed $p$ with $F(p)<r$ by the preceding converse. Fatou's lemma gives lower limit of average error at least the mass of this set. The maximum over messages of the integrated error is at least its message average.

Conversely take $0<R<R_\epsilon$ and choose $r>R$ with $\Pi\{F<r\}\le\epsilon$. The set $\{F\ge r\}$ is a nonempty closed terminal interval $[a,1]$ with $a>0$. Apply Theorem~\ref{mix:uniform} at $a$. For each message its integrated error is bounded by the mass of $[0,a)$ plus an exponentially small term. This proves the assertion by taking the supremum. For $R_\epsilon=0$ use one message. We have imposed no test at a point where $F(p)$ equals the limiting rate of a particular code sequence.
\end{proof}

The probability formula is related to the coding theory of mixed channels, for example the results of Yagi, Han and Nomura \cite{mix:yhn} for mixtures of memoryless channels. Here the conditional word channel has synchronization errors. A feature that makes the formula particularly simple is the total ordering of the fixed-count experiments by random subsampling. Different channel parameters can have different maximizing stationary sources. The proof needs a code working above one threshold, so it does not require a source maximizing simultaneously at all parameters.

\begin{example}
Take a prior of mass $\beta$ at $p_1$ and $1-\beta$ at $p_2$, with $0<p_1<p_2<1$ and $0<\beta<1$. For $\epsilon<\beta$ the rate is $F(p_1)$. For $\beta\le\epsilon<1$ it is $F(p_2)$. When the two values differ, equality at $\epsilon=\beta$ permits the larger rate as a supremum because the excess error above $\beta$ may vanish with length. A requirement that the error never exceed $\beta$ at any finite length would be a different question.
\end{example}

\section{Which law is selected at the limiting parameter?}

\begin{proposition}
Suppose $R=F(a)>0$ with $0<a<1$, $\Pi\{F<R\}=\epsilon$ and $\Pi([a,a+\eta])>0$ for every $\eta>0$. Consider any sequence of codes in the prescribed classes with lower rate at least $R$ and limiting upper average error at most $\epsilon$. For a uniformly chosen message the empirical law of its word converges in probability to the maximizing stationary law at $a$, with the given marginal constraint if present. No conditioning on success is required.
\end{proposition}
\begin{proof}
On $\{F<R\}$ the conditional error tends pointwise to one by the strong converse. This uses the full error allowance by bounded convergence. The integral of the conditional error over $\{F\ge R\}$ must therefore tend to zero.

Fix a closed set $K$ excluding the maximizing law at $a$. If types are prescribed intersect $K$ with a sufficiently small closed neighborhood of the marginal fiber, as in Chapter~\ref{exacttype}. Every word in $K$ under consideration eventually lies in the intersection. The supremum of $J_a$ on the resulting compact set is strictly below $R$ by uniqueness. By the uniform modulus in Chapter~\ref{ch:stability}, this strict gap persists on $[a,a+\eta]$ for some small $\eta>0$. For each such parameter, Theorem~\ref{th:empirical} makes the probability of correct decoding jointly with membership in $K$ tend to zero. Integrate by bounded convergence. Adding the integrated error on the interval bounds the probability of membership in $K$ times $\Pi([a,a+\eta])$ by a quantity tending to zero. Here the message distribution is independent of the channel parameter. Division by the positive mass finishes the proof.
\end{proof}

This argument uses only a neighborhood of the parameter that determines the rate. There is no requirement that the same source optimize for the other parameters in the support. In particular the role of uniqueness persists even when the receiver never learns the actual survival probability.

\clearpage
\phantomsection
\addcontentsline{toc}{chapter}{References}
\renewcommand{\bibname}{References}

\end{document}